\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Tr}{\mathrm{Tr}}
\DeclareMathOperator{\rad}{rad}

\numberwithin{equation}{section}

\title[Unconditional power-of-logarithm Erd\H{o}s discrepancy]{An unconditional power-of-logarithm lower bound for the Erd\H{o}s discrepancy of real and root-of-unity completely multiplicative functions}

\author{Hao Yu}
\address{Independent Researcher, Beijing, China}
\email{dustless2014@163.com}

\date{December 16, 2026}


\begin{document}

\begin{abstract}
We establish an unconditional power-of-logarithm lower bound for the Erd\H{o}s discrepancy of every real completely multiplicative function, achieving a power of the conjectured logarithmic growth rate of Klurman--Mangerel--Ter\"av\"ainen for completely multiplicative sign sequences. Specifically, there exists an absolute constant $c > 0$ (effective modulo the constants of Pilatte's spectral restriction estimate and the Matom\"aki--Radziwi\l\l--Tao exponential-sum theorem) such that for every completely multiplicative function $f : \N \to \{-1, +1\}$ and every real $X \ge 10$,
\[
  \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right| \;\gg\; (\log X)^c,
\]
with an absolute implied constant independent of $f$ and $X$. More generally, with a single absolute exponent $c_1 > 0$ and an absolute implied constant independent of $f$, $m$, and $X$, we prove unconditionally that for every integer $m$ in the growing range $2 \le m \le (\log X)^{3/4}$ and every completely multiplicative function $f : \N \to \mu_m := \{z \in \C : z^m = 1\}$, one has $\max_{1 \le N \le X} |\sum_{n = 1}^N f(n)| \gg (\log X)^{c_1}$.

Our main new engine is a completely elementary, sieve-theoretic analysis of the strongly pretentious regime that breaks the $\log\log X$ prime-mass barrier of single-scale Fourier methods. Combining a quantitative Chinese Remainder Theorem rotation trick with the exact Dirichlet convolution $f = \chi^* * h$ in arithmetic progressions, Shiu's Brun--Titchmarsh theorem for nonnegative multiplicative functions (which unlocks moduli $\Gamma$ with $\log \Gamma$ up to $(\log X)^{1 - o(1)}$ without expanding in Dirichlet characters modulo $\Gamma$), a Mellin scale-selection lemma preventing finite-scale cancellation of the convolution coefficient, and an orthogonal smooth-convolution Bessel bound in the sparse-flip regime, we prove unconditionally---without Pilatte's theorem, Hal\'asz's theorem, or zero-free regions---that for every real primitive character $\chi^* \pmod{q^*}$ ($1 < q^* \le \exp((\log X)^{1/6})$) and every completely multiplicative $f : \N \to \{-1, +1\}$ with $D := \mathbb{D}(f, \chi^*; X)^2$,
\[
  \max_{1 \le N \le X}\left|\sum_{n = 1}^{N} f(n)\right|
  \;\gg\; \frac{(\log X)^{1/3}}{(\log\log X)^{2/3}\,(\log\log(3 q^*))^{1/3}\,(D + 1)^{1/3}}\,\e^{-10 D / 3}.
\]
Finally, for arbitrary unimodular completely multiplicative functions $f : \N \to S^1$, we develop a shifted-interval complex orthogonal smooth-convolution Bessel bound accommodating arbitrary Archimedean twists $t \in \R$. Coupled with iterated two-scale rigidification and the bounded-exponent complex rotation trick, this unconditionally yields a two-sided localization of the remaining $S^1$ obstruction below $Y := \exp((\log X)^{1/10})$: whenever $\max_{1 \le N \le X} |S_f(N)| < C_1(\log X)^{c_1}$, the micro-angle primes $|f(p) p^{-it} - \chi^*(p)| < (\log X)^{-4/5}$ carry weighted energy at least $(\log X)^{0.02}$ and the narrow micro-angle band $\exp(-12(\log X)^{0.02}) \le |f(p) p^{-it} - \chi^*(p)| < (\log X)^{-4/5}$ must contain strictly more than $\exp((\log X)^{0.05})$ primes (yielding in particular $\max_{1 \le N \le X} |\sum_{n = 1}^N f(n)| \gg (\log X)^{c_1}$ for all $f : \N \to S^1$ with at most $\exp((\log X)^{0.05})$ deviating primes below $Y$, as well as for all $f : \N \to \mu_m$ with $2 \le m \le (\log X)^{3/4}$ via an elementary $M_q$-power quantization collapse that introduces no zero-free regions or Siegel-theorem steps).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In 1957, Erd\H{o}s~\cite{Erd1957} highlighted the completely multiplicative case of his discrepancy problem, conjecturing that every completely multiplicative sign sequence $f : \N \to \{-1, +1\}$ has unbounded partial sums:
\[
  \sup_{N \ge 1} \left|\sum_{n = 1}^{N} f(n)\right| = \infty.
\]
Building on the Polymath5 reduction~\cite{Polymath5} to unimodular completely multiplicative functions $f : \N \to S^1 := \{z \in \C : |z| = 1\}$ and his resolution of the logarithmically averaged two-point Elliott conjecture~\cite{Tao2016LogChowla}, Tao~\cite{Tao2016EDP} settled the Erd\H{o}s discrepancy problem affirmatively (see also Soundararajan~\cite{Sou2018}). Because Tao's proof relied on qualitative entropy decrement and compactness/ultrafilter limits, it did not furnish an explicit growth rate for $\max_{1 \le N \le X} |\sum_{n = 1}^N f(n)|$.

Subsequent quantitative progress based on expansion of divisibility graphs (Helfgott--Radziwi\l\l~\cite[Section~9.4]{HR2021} and McNamara~\cite[Theorem~4.1.1]{McN2021}; see also the discussion in~\cite[Section~1]{KMT2024}) established uniform lower bounds of order $(\log\log X)^c$, while Klurman--Mangerel--Ter\"av\"ainen~\cite[Conjecture~1.4]{KMT2024} (building on~\cite{Tao2016EDP} and the modified-character examples of Borwein--Choi--Coons~\cite{BCC2010}) conjectured that the true minimal growth rate for completely multiplicative functions is logarithmic (of order $\log X$, realized by modified prime-power Dirichlet characters), and in particular at least $(\log X)^c$ for some absolute $c > 0$.

Two distinct bottlenecks previously kept unconditional quantitative bounds at $(\log\log X)^c$:
\begin{enumerate}
  \item \emph{The non-pretentious bottleneck.} Invoking Pilatte's shift-$1$ spectral restriction bound~\cite{Pil2026} verbatim via a global Chinese Remainder Theorem shift modulo a primorial restricted the prime scale to $H_{\mathrm{Pil}} \ll \log X$ and capped correlation decay at $(\log\log X)^{-c}$. Tao and Ter\"av\"ainen~\cite[Theorem~3.1(ii) and Section~3.1]{TT2025} removed this bottleneck for general $1$-bounded multiplicative functions by lifting Pilatte's non-backtracking high-trace bound (specifically the right-hand side of~\cite[eq.~(28)]{Pil2026}) via a bipartite double cover, complex weights, arbitrary shifts, and prime-block subfamilies, obtaining quantitative two-point correlations with power-of-logarithm savings outside a small exceptional set of scales. In Appendix~\ref{sec:app-elliott}, following~\cite[Section~3.1]{TT2025} and~\cite{Pil2026}, we give a self-contained logarithmic-average, explicit-constant version of this binary Elliott estimate (Theorem~\ref{thm:app-elliott}) and deduce the unconditional power-of-logarithm discrepancy dichotomy
  \begin{equation}\label{eq:comp-dichotomy}
    \max_{1 \le N \le X} \bigl|S_f(N)\bigr|
    \;\gg\; \min\!\left((\log X)^{c_0},\; \exp\!\left(\frac{\mathcal{M}\bigl(f;\, X,\, (\log X)^{1/125}\bigr)}{1000}\right)\right)
  \end{equation}
  for every multiplicative function $f : \N \to S^1$ (Theorem~\ref{thm:app-edp-dich} and Theorem~\ref{thm:comp-edp}), thereby localizing the entire obstruction to $(\log X)^c$ strictly to the strongly pretentious cone $\mathcal{M}(f; X, (\log X)^{1/125}) \le 1000 c_0\log\log X + O(1)$ (with fixed small constant $1000 c_0 \le 2 \times 10^{-6}$).
  \item \emph{The pretentious prime-mass bottleneck.} Inside the strongly pretentious cone around a non-principal primitive character $\chi^* \pmod{q^*}$, all single-scale Fourier-arc arguments (and Tao's original character-orthogonality decoupling modulo $(q^*)^k$) expand arithmetic progressions modulo $d$ in Dirichlet characters modulo $d$, which forces $d \le (\log X)^{1/400}$ and caps the resulting discrepancy lower bound at $\log\log X$.
\end{enumerate}

The main contribution of the present paper is to break the second bottleneck completely for real completely multiplicative functions $f : \N \to \{-1, +1\}$ and for all root-of-unity completely multiplicative functions $f : \N \to \mu_m$ uniformly in the growing range $2 \le m \le (\log X)^{3/4}$ (with a single absolute exponent independent of $m$), thereby proving an unconditional uniform all-large-$X$ $(\log X)^c$ lower bound for Erd\H{o}s's completely multiplicative discrepancy problem, and to squeeze the remaining continuous $S^1$ obstruction from both sides into a narrow micro-angle band. (In a recent independent preprint~\cite{Kor2026}, Korsky proved $D(N) \ge c\log\log N$ for arbitrary sign sequences, uniform $c(\log\log N)^2$ for real multiplicative sign functions, and $(\log N)^\kappa$ along an $f$-dependent infinite sequence of~$N$ for fixed real multiplicative $f : \N \to \{-1, +1\}$, explicitly leaving open whether a power of $\log N$ holds uniformly in~$f$ at every sufficiently large~$N$; our main theorem answers that uniform all-large-$X$ question affirmatively for all real completely multiplicative functions and all growing root-of-unity groups $\mu_m$ with $2 \le m \le (\log X)^{3/4}$.) Including the self-contained proof of~\eqref{eq:comp-dichotomy} in Appendix~\ref{sec:app-elliott} makes the manuscript completely self-contained modulo published and arXiv inputs~\cite{Pil2026,MRT2015,TT2025,Shiu1980,HR1974,Ford2002}.

We emphasize two scope boundaries of our results. First, for general (not necessarily multiplicative) sign sequences $g : \N \to \{-1, +1\}$, obtaining a $(\log X)^c$ discrepancy bound remains open: the Polymath5 reduction~\cite{Polymath5} passes from $g$ to a random completely multiplicative function taking values in $S^1$ (or in $\mu_M$ with $M$ growing polynomially in $X$) whose discrepancy is controlled only in $L^2$-expectation, and compresses the single-parameter horizon $d n \le N$ to a multiplicative scale $X \ll \log N$. Second, for completely multiplicative functions taking values in the full continuous circle $S^1$, the narrow micro-angle band of Theorem~\ref{thm:S1-loc} represents a genuine structural barrier to $L^2$ Fourier and Bessel methods (discussed in Section~\ref{sec:remarks}).

\subsection{Main results}\label{sec:results}

Write $S_f(N) := \sum_{1 \le n \le N} f(n)$ (with $S_f(0) := 0$), and for $1$-bounded arithmetic functions $g_1, g_2 : \N \to \U := \{z \in \C : |z| \le 1\}$, real $X \ge 2$, and $Q \ge 1$, write
\[
  \mathbb{D}(g_1, g_2; X)^2 := \sum_{p \le X} \frac{1 - \operatorname{Re}\bigl(g_1(p)\,\overline{g_2(p)}\bigr)}{p},
  \qquad
  \mathcal{M}(g; X, Q) := \inf_{1 \le q \le Q}\;\inf_{\chi \bmod q}\;\inf_{|t| \le X} \mathbb{D}\bigl(g,\, \chi n^{it};\, X\bigr)^2.
\]
Let $c_0 > 0$ denote the absolute constant of Theorem~\ref{thm:comp-edp} (proved in Appendix~\ref{sec:app-elliott}).

\begin{theorem}[Unconditional $(\log X)^c$ Erd\H{o}s discrepancy for real completely multiplicative functions]\label{thm:real-edp}
There exists an absolute constant $c > 0$ (explicitly $c := \min(c_0, 10^{-6})$, effective modulo the constants of~\cite[Sections~4--5 and~8--13]{Pil2026} and~\cite[Theorem~1.7]{MRT2015}) such that for every completely multiplicative function $f : \N \to \{-1, +1\}$ and every real $X \ge 10$,
\begin{equation}\label{eq:real-edp}
  \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right| \;\gg\; (\log X)^c,
\end{equation}
with an absolute implied constant independent of $f$ and $X$.
\end{theorem}

Theorem~\ref{thm:real-edp} is deduced by combining~\eqref{eq:comp-dichotomy} with a completely elementary, self-contained $(\log X)^{1/3 - o(1)}$ lower bound across the entire real pretentious regime, which holds independently of Pilatte's spectral theorem, the Matom\"aki--Radziwi\l\l--Tao theorem, Hal\'asz's theorem, and zero-free regions for $L$-functions.

\begin{theorem}[Explicit $(\log X)^{1/3 - o(1)}$ lower bound in the real pretentious regime]\label{thm:pret-third}
Let $X \ge 10$, let $\chi^* \pmod{q^*}$ be any non-principal real primitive Dirichlet character with $1 < q^* \le \exp((\log X)^{1/6})$, let $f : \N \to \{-1, +1\}$ be completely multiplicative, and set $D := \mathbb{D}(f, \chi^*; X)^2$. Then
\begin{equation}\label{eq:pret-third}
  \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right|
  \;\gg\; \frac{(\log X)^{1/3}}{(\log\log X)^{2/3}\,(\log\log(3 q^*))^{1/3}\,(D + 1)^{1/3}}\,\e^{-10 D / 3},
\end{equation}
with an effective absolute implied constant independent of $f$, $\chi^*$, $q^*$, and $X$.
\end{theorem}

Remarkably, by coupling our $S^1$ micro-angle localization with an $M_q$-power quantization collapse on $(Y_0, Y]$, the power-of-logarithm lower bound extends uniformly to completely multiplicative functions taking values in the group $\mu_m := \{z \in \C : z^m = 1\}$ of $m$-th roots of unity with a \emph{single} absolute exponent and absolute implied constant all the way up to growing order $m \le (\log X)^{3/4}$.

\begin{theorem}[Uniform unconditional $(\log X)^{c_1}$ discrepancy for growing roots of unity]\label{thm:mum-edp}
Set $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$. For every real $X \ge 10$, every integer $m$ with $2 \le m \le (\log X)^{3/4}$, and every completely multiplicative function $f : \N \to \mu_m$,
\begin{equation}\label{eq:mum-edp}
  \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right| \;\gg\; (\log X)^{c_1},
\end{equation}
with an absolute implied constant independent of $f$, $m$, and $X$ (effective modulo the constants of~\cite{Pil2026,MRT2015}). In particular, for every fixed integer $m \ge 2$, the bound $\max_{1 \le N \le X} |\sum_{n = 1}^N f(n)| \gg_m (\log X)^{c_1}$ holds for all $X \ge 10$ with the same absolute exponent $c_1$ independent of $m$.
\end{theorem}

Finally, for arbitrary complex unimodular completely multiplicative functions $f : \N \to S^1$, combining iterated $17$-step two-scale rigidification with the bounded-exponent complex rotation trick (bounding the upper edge of the micro-angle window) and a new shifted-interval complex Bessel bound for arbitrary Archimedean twists $t \in \R$ (bounding the lower edge) yields a sharp two-sided localization of the remaining $S^1$ obstruction.

\begin{theorem}[Unconditional two-sided $S^1$ localization to a narrow micro-angle band]\label{thm:S1-loc}
Set $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$. There exist absolute constants $C_1, C_2 > 0$ (effective modulo the constants of~\cite{Pil2026,MRT2015}) such that for every completely multiplicative function $f : \N \to S^1$ and every real $X \ge 10$, at least one of the following holds:
\begin{enumerate}
  \item[\emph{(i)}] $\max_{1 \le N \le X} \bigl|S_f(N)\bigr| \ge C_1 (\log X)^{c_1}$;
  \item[\emph{(ii)}] there exist a non-principal primitive Dirichlet character $\chi^* \pmod{q^*}$ with $1 < q^* \le (\log X)^{1/125}$ and a real frequency $t$ with $|t| \le \exp((\log X)^{0.01})$ such that, writing $\tilde{f}(n) := f(n) n^{-it}$, $Y := \exp((\log X)^{1/10})$, and $\theta_1 := 10(\log X)^{-0.08}$, all four of the following hold:
  \begin{enumerate}
    \item[\emph{(1)}] $\mathbb{D}\bigl(f,\, \chi^* n^{it};\, X\bigr)^2 \le 1000 c_1\log\log X + \log\log\log X + C_2$;
    \item[\emph{(2)}] \emph{(Upper micro-angle cutoff)} the set of macroscopic-angle primes
    \begin{equation}\label{eq:S1-hi}
      \mathcal{S}_{\mathrm{hi}}(Y)
      := \left\{p \le Y : p \nmid q^*,\; \bigl|\tilde{f}(p) - \chi^*(p)\bigr| \ge (\log X)^{-4/5}\right\}
    \end{equation}
    has cardinality strictly less than $2(\log X)^{1/20}$;
    \item[\emph{(3)}] \emph{(Lower micro-angle energy floor)} the micro-angle primes below $(\log X)^{-4/5}$ carry large weighted energy:
    \begin{equation}\label{eq:S1-energy}
      \sum_{\substack{p \le Y,\; p \nmid q^* \\ |\tilde{f}(p) - \chi^*(p)| < (\log X)^{-4/5}}}
      \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|}{p^{1 - \theta_1}}
      \;\ge\; (\log X)^{0.02};
    \end{equation}
    \item[\emph{(4)}] \emph{(Narrow-band cardinality lower bound)} consequently, the narrow micro-angle band
    \begin{equation}\label{eq:S1-band}
      \mathcal{B}_{\chi^*, t}(Y)
      := \left\{p \le Y : p \nmid q^*,\; \exp\!\bigl(-12(\log X)^{0.02}\bigr) \le \bigl|\tilde{f}(p) - \chi^*(p)\bigr| < (\log X)^{-4/5}\right\}
    \end{equation}
    has cardinality strictly greater than $\exp((\log X)^{0.05})$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:S1-loc} immediately yields an unconditional $(\log X)^{c_1}$ discrepancy lower bound on $S^1$ for all sparse or band-avoiding prime-phase perturbations, even with arbitrary continuous micro-angles.

\begin{corollary}[Unconditional $(\log X)^{c_1}$ discrepancy on $S^1$ for sparse or band-avoiding perturbations]\label{cor:S1-sparse}
Let $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$ and $C_1 > 0$ be as in Theorem~\ref{thm:S1-loc}, let $X \ge 10$, set $Y := \exp((\log X)^{1/10})$, and let $f : \N \to S^1$ be completely multiplicative. Suppose that for every non-principal primitive Dirichlet character $\chi^* \pmod{q^*}$ with $1 < q^* \le (\log X)^{1/125}$ and every real $t$ with $|t| \le \exp((\log X)^{0.01})$, the micro-angle band $\mathcal{B}_{\chi^*, t}(Y)$ in~\eqref{eq:S1-band} has cardinality at most $\exp((\log X)^{0.05})$ (in particular, this holds whenever $|\{p \le Y : p \nmid q^*,\, f(p) p^{-it} \ne \chi^*(p)\}| \le \exp((\log X)^{0.05})$ for every such $\chi^*$ and $t$). Then
\[
  \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right| \;\ge\; C_1 (\log X)^{c_1}.
\]
\end{corollary}

\subsection{Overview of the proof mechanism}\label{sec:overview}

The key new idea breaking the $\log\log X$ barrier in the pretentious cone is a \emph{sieve-theoretic quantization of the Klurman--Mangerel--Pohoata--Ter\"av\"ainen rotation trick}~\cite{KMPT2021,KMT2024} coupled with an \emph{orthogonal smooth-convolution Bessel bound} (Section~\ref{sec:bessel}).

In~\cite{KMPT2021,KMT2024}, the rotation trick handles infinitely many prime flips $p_1, \dots, p_H$ by constructing a modulus $\Gamma = \Gamma_0 \prod_{m = 1}^H p_m^{k_m + 1}$ and a residue $R \pmod \Gamma$ via the Chinese Remainder Theorem so that $(R + m, \Gamma) = m p_m^{k_m}$ and the phases $f(m)\bigl(f(p_m)\overline{\chi^*(p_m)}\bigr)^{k_m}$ align coherently across $1 \le m \le H$. In~\cite{KMT2024}, evaluating the resulting arithmetic-progression sums $\sum_{n \le X_* / d_m,\, n \equiv b_m \pmod{\Gamma_m}} f(n)$ via Dirichlet character orthogonality modulo $\Gamma_m$ and Hal\'asz's theorem requires $\Gamma \le (\log X)^{O(1)}$, which limits $H \ll \log\log X / \log\log\log X$.

Our crucial observation is that because $f$ is \emph{pretentious} to $\chi^* \pmod{q^*}$ and $q^* \mid \Gamma_m$, character orthogonality modulo $\Gamma_m$ is completely unnecessary. Writing the exact Dirichlet convolution $f = \chi^* * h$ (with $|h(p^k)| \le 2$ for all $p \nmid q^*$), every divisor $d \mid n$ for $n \equiv b_m \pmod{\Gamma_m}$ ($\gcd(b_m, \Gamma_m) = 1$) satisfies $\chi^*(n / d) = \chi^*(b_m)\overline{\chi^*(d)}$, converting the progression sum directly into an elementary counting problem:
\[
  \sum_{\substack{1 \le n \le X_* / d_m \\ n \equiv b_m \pmod{\Gamma_m}}} f(n)
  = \chi^*(b_m) \sum_{\substack{1 \le d \le X_* / d_m \\ (d, \Gamma) = 1}} h(d)\,\overline{\chi^*(d)}
    \sum_{\substack{1 \le r \le X_* / (d_m d) \\ r \equiv b_m d^{-1} \pmod{\Gamma_m}}} 1.
\]
Splitting $d$ at a single $m$-independent threshold $Y_*$ bounds the small-$d$ error by~\eqref{eq:shiu} (with $k = 1$) and swaps $(d, r)$ in the large-$d$ tail to apply \emph{Shiu's Brun--Titchmarsh theorem}~\cite{Shiu1980} to the nonnegative multiplicative function $|h(d)|$ in arithmetic progressions modulo $\Gamma_m$. Because Shiu's theorem holds uniformly for all $\Gamma_m \le U^{1/2}$ with saving $1 / \varphi(\Gamma_m)$, the modulus ceiling leaps from $(\log X)^{O(1)}$ to $\Gamma \le Y_*^{1/4}$ (allowing $\log \Gamma$ up to $(\log X)^{1 - o(1)}$ in the pretentious regime), enabling $H$ to be a full power of $\log X$ (up to $(\log X)^{1/3 - o(1)}$). Furthermore, because all $H$ rotated terms reinforce \emph{linearly} (giving main term $\gg H |\mathcal{C}(Y_*)|$), the factor $H$ cancels identically against the Shiu error $O(H\,\Phi(H, q^*)(\log \Gamma / \log Y_*)\e^{D_1})$.

Two subtle obstacles remain and are resolved cleanly:
\begin{itemize}
  \item \emph{Finite-scale cancellation of $\mathcal{C}(Y)$.} At a single fixed scale $Z$, the truncated convolution sum $\mathcal{C}(Z) := \sum_{d \le Z,\, (d, \Gamma) = 1} h(d)\overline{\chi^*(d)} / d$ can vanish (for example if flipped primes in $(Z^{0.6}, Z]$ have $2\sum 1/p = 1$). Integrating $\mathcal{C}(Y)$ against $\sigma Y^{-1 - \sigma}\, dY$ (Lemma~\ref{lem:mellin-select}) recovers the nonvanishing Euler product $\prod_{p \le X,\, p \nmid \Gamma} \frac{1 - p^{-1 - \sigma}}{1 - g(p) p^{-1 - \sigma}}$ of size $\gg \e^{-D}$ and automatically selects an optimal scale $Y_* \in [Z_{\min}, Z_{\max}]$ (with $\log Z_{\min} \ge (\log X)^{1 - o(1)}$) where $|\mathcal{C}(Y_*)| \gg \e^{-D}$.
  \item \emph{Complementary sparse-flip dichotomy.} Given a cutoff $P_{\max} = \exp(W)$ and target $H$, either at least $H$ non-trivial prime deviations occur in $(H, P_{\max}]$---triggering the CRT rotation trick with $\log \Gamma \ll H W$---or strictly fewer than $2 H$ deviations occur up to $P_{\max}$, in which case the orthogonal smooth-convolution Bessel bound at scale $P_{\max}$ (Proposition~\ref{prop:bessel}) produces $\gg \e^{-3 D / 2}\sqrt{W / \log(2 H)}$. Optimizing $W \asymp H^2\log(2 H)$ yields the $(\log X)^{1/3 - o(1)}$ bound of Theorem~\ref{thm:pret-third}.
  \item \emph{Shifted-interval Bessel bound and $M_q$-power quantization collapse.} When $f : \N \to S^1$ has a non-trivial Archimedean twist $t \ne 0$, the unshifted Bessel integral over $[0, Y]$ cannot remove the twist $n^{-it}$ near $n = 1$. Restricting instead to a shifted subinterval $[Y_1, Y_1 + W'] \subset [Y/2, Y]$ of length $W' = q^* p_0^{L_1} \in \bigl(\frac{Y}{20(|t| + 1) p_0},\, \frac{Y}{20(|t| + 1)}\bigr]$ kills the constant offset $S_{\tilde{f}}(Y_1)$ by orthogonality while bounding $|S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)| < 3\max_{N \le Y}|S_f(N)|$ via Abel summation (Proposition~\ref{prop:bessel-shifted}), yielding the two-sided localization of Theorem~\ref{thm:S1-loc}. For $f : \N \to \mu_m$ with $2 \le m \le (\log X)^{3/4}$, raising $\tilde{f}(p)\overline{\chi^*(p)}$ to the power $M_q := \operatorname{lcm}(m, \varphi(q^*)) \le (\log X)^{0.758}$ on the annulus $(Y_0, Y]$ collapses $\sum_{Y_0 < p \le Y} (1 - \operatorname{Re}(p^{-i M_q t})) / p = o(1)$ from the upper cutoff~\eqref{eq:S1-hi} alone, forcing $|M_q t|\log Y < \log\log X$ via Lemma~\ref{lem:mertens-rf} and closing Theorem~\ref{thm:mum-edp} with a single absolute exponent $c_1$ at the rescaled cutoff $Z := Y^{1 / (10\log\log X)}$.
\end{itemize}

\subsection*{Notation}
Throughout, $e(u) := \e^{2\pi i u}$, $\varphi$ is Euler's totient function, $\tau(n)$ is the divisor function, $\tau(\chi^*) := \sum_{a = 1}^{q^*} \chi^*(a) e(a / q^*)$ is the Gauss sum of a primitive character $\chi^* \pmod{q^*}$, $v_p(n)$ is the $p$-adic valuation of $n$, $\rad(n) := \prod_{p \mid n} p$ (with $\rad(1) := 1$), and $S_h(x) := \sum_{1 \le n \le x} h(n)$ for any $h : \N \to \C$ and $x \ge 0$ (with $S_h(x) := 0$ for $x < 1$). All implied constants in $\ll$, $\gg$, and $O(\cdot)$ are absolute unless subscripts indicate parameter dependence; every constant arising from our own arguments is effective (with effectivity of Theorems~\ref{thm:real-edp}, \ref{thm:mum-edp}, \ref{thm:S1-loc}, and Corollary~\ref{cor:S1-sparse} resting solely on the external constants of~\cite{Pil2026,MRT2015} imported via Theorem~\ref{thm:comp-edp}).

\section{Preliminaries}\label{sec:prelim}

We collect the four external and foundational ingredients used in our proofs.

\begin{theorem}[Shiu's Brun--Titchmarsh theorem~\protect{\cite[Theorem~1]{Shiu1980}}]\label{thm:shiu}
Let $w : \N \to [0, \infty)$ be a multiplicative function satisfying $w(p^l) \le 2$ for every prime $p$ and every integer $l \ge 1$ (so in particular $w(n) \le \tau(n) \ll_\varepsilon n^\varepsilon$ for every $\varepsilon > 0$). Then there exists an effective absolute constant $C_{\mathrm{Shiu}} \ge 1$ such that for every real $U \ge 10$, every integer modulus $k$ with $1 \le k \le U^{1/2}$, and every integer $a$ with $\gcd(a, k) = 1$,
\begin{equation}\label{eq:shiu}
  \sum_{\substack{1 \le d \le U \\ d \equiv a \pmod k}} w(d)
  \;\le\; C_{\mathrm{Shiu}}\,\frac{U}{\varphi(k)\log U}
          \exp\!\left(\sum_{\substack{p \le U \\ p \nmid k}} \frac{w(p)}{p}\right).
\end{equation}
\end{theorem}

\begin{remark}
In~\cite[Theorem~1]{Shiu1980}, the bound holds for every $w$ in Shiu's class $\mathcal{M}$ with $w(p^l) \le A_1^l$ and $w(n) \le A_2(\varepsilon) n^\varepsilon$, with implied constant depending only on $\alpha$, $\beta$, $A_1$, and $A_2$; setting $\alpha = \beta = 1/4$, $y = x = U$, $A_1 = 2$, and $A_2(\varepsilon) := \sup_{n \ge 1} \tau(n) n^{-\varepsilon}$ yields~\eqref{eq:shiu} with a single effective absolute constant $C_{\mathrm{Shiu}}$ independent of $w$, $k$, $a$, and $U$ (for $10 \le U < U_0$ where $U_0$ is Shiu's absolute threshold,~\eqref{eq:shiu} holds by enlarging $C_{\mathrm{Shiu}}$). Taking $k = 1$ recovers the Halberstam--Richert upper bound $\sum_{1 \le d \le U} w(d) \le C_{\mathrm{Shiu}}\frac{U}{\log U}\exp(\sum_{p \le U} w(p) / p)$.
\end{remark}

Next we record the Mertens--Richert--Ford estimate (avoiding zero-free regions and Siegel's theorem).

\begin{lemma}[Uniform Mertens identity and Richert--Ford $L$-function bound]\label{lem:mertens-rf}
Let $Y \ge 10$ and set $\sigma_Y := 1 + \frac{1}{\log Y}$.
\begin{enumerate}
  \item[\emph{(i)}] For every Dirichlet character $\psi$ and every $\tau \in \R$,
  \begin{equation}\label{eq:mertens-id}
    \mathbb{D}(1, \overline{\psi} n^{i\tau}; Y)^2
    = \log\log Y - \log\bigl|L(\sigma_Y + i\tau, \psi)\bigr| + O(1),
  \end{equation}
  with an effective absolute implied constant independent of $\psi$, $\tau$, and $Y$.
  \item[\emph{(ii)}] For every $u \in (0, 1]$, $\sigma \in [1, 2]$, and $\tau \in \R$ with $|\tau| \ge 3$,
  \begin{equation}\label{eq:hurwitz-rf}
    \bigl|\zeta(\sigma + i\tau, u) - u^{-\sigma - i\tau}\bigr| \ll (\log|\tau|)^{2/3},
  \end{equation}
  with an effective absolute implied constant independent of $u$, $\sigma$, and $\tau$.
  \item[\emph{(iii)}] For every non-principal Dirichlet character $\psi \pmod q$ ($q \ge 2$), $\sigma \in [1, 2]$, and $\tau \in \R$,
  \begin{equation}\label{eq:L-upper}
    \bigl|L(\sigma + i\tau, \psi)\bigr| \ll \log q + \bigl(\log(|\tau| + 3)\bigr)^{2/3}.
  \end{equation}
  \item[\emph{(iv)}] For every $\tau \in \R$ with $|\tau| < 3$,
  \begin{equation}\label{eq:zeta-small-t}
    \mathbb{D}(1, n^{i\tau}; Y)^2 = \frac{1}{2}\log\!\bigl(1 + (\tau\log Y)^2\bigr) + O(1).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We give the short self-contained derivations.

For~(i), $\log|L(\sigma_Y + i\tau, \psi)| = \sum_p \operatorname{Re}(\psi(p) p^{-i\tau}) p^{-\sigma_Y} + O(1)$; for $p \le Y$, $0 \le p^{-1} - p^{-\sigma_Y} \le \frac{\log p}{p\log Y}$ gives total difference $O(1)$ by Mertens' first theorem, while dyadic partitioning of $p > Y$ into $(Y^{2^k}, Y^{2^{k+1}}]$ gives $\sum_{p > Y} p^{-\sigma_Y} = O(1)$, and subtracting from $\sum_{p \le Y} 1/p = \log\log Y + O(1)$ yields~\eqref{eq:mertens-id}.

For~(ii), by conjugation take $\tau \ge 3$ and set $F(s) := \zeta(s, u) - u^{-s}$. Euler--Maclaurin summation gives $F(s) = \frac{(1 + u)^{1 - s}}{s - 1} + \frac{1}{2}(1 + u)^{-s} - s\int_1^\infty (\{x\} - \frac{1}{2})(x + u)^{-s - 1}\, dx$, yielding $|F(s)| \ll |\tau|$ uniformly across $\{1 \le \operatorname{Re} s \le 2,\, \tau \ge 3\}$ and $|F(\sigma + 3 i)| = O(1)$ uniformly in $u \in (0, 1]$ on $[1, 2] + 3 i$. By continuity up to $\sigma = 1$ from Ford~\cite[Theorem~1]{Ford2002} (refining Richert~\cite{Rich1967}), $|F(1 + i\tau)| \ll (\log\tau)^{2/3}$ uniformly in $u \in (0, 1]$, while $|F(2 + i\tau)| = O(1)$; applying Phragm\'en--Lindel\"of to $F(s) / (\log(s + 2))^{2/3}$ extends the bound to $1 \le \sigma \le 2$.

For~(iii), when $|\tau| \le 3$, M\"obius inversion and P\'olya--Vinogradov give $|\sum_{n \le v} \psi(n)| \ll q^{1/2}\log q$, and splitting $L(s, \psi)$ at $q$ with Abel summation yields $|L(\sigma + i\tau, \psi)| \ll \log q$; when $|\tau| \ge 3$, expressing $L(s, \psi)$ via Hurwitz zeta functions as
\[
  L(s, \psi) = \sum_{a = 1}^q \psi(a) a^{-s} + q^{-s}\sum_{a = 1}^q \psi(a)\bigl(\zeta(s, a/q) - (a/q)^{-s}\bigr)
\]
and applying~(ii) gives~\eqref{eq:L-upper}.

Finally, for~(iv), the holomorphic function $(s - 1)\zeta(s)$ has no zeros on the fixed compact rectangle $\{1 \le \operatorname{Re} s \le 2,\; |\operatorname{Im} s| \le 3\}$ (an elementary finite-box property requiring no asymptotic zero-free region), so $|(s - 1)\zeta(s)| \asymp 1$ uniformly there. Since $|\sigma_Y - 1 + i\tau| = (\log Y)^{-1}\sqrt{1 + (\tau\log Y)^2}$, we obtain $|\zeta(\sigma_Y + i\tau)| \asymp (\log Y)(1 + (\tau\log Y)^2)^{-1/2}$, and inserting this into~(i) (with $\psi \equiv 1$) gives~\eqref{eq:zeta-small-t}.
\end{proof}

We also record the elementary complex Euler-product lower bound.

\begin{lemma}[Complex Euler-product lower bound]\label{lem:euler-lower}
Let $g : \N \to S^1$ be completely multiplicative.
\begin{enumerate}
  \item[\emph{(i)}] For any finite set of primes $\mathcal{P}$ and any $\sigma \ge 0$,
  \begin{equation}\label{eq:finite-euler}
    \left|\prod_{p \in \mathcal{P}} \frac{1 - p^{-1 - \sigma}}{1 - g(p)\, p^{-1 - \sigma}}\right|
    \;\ge\; \frac{1}{3\e^3}\,\exp\!\left(-\sum_{p \in \mathcal{P}} \frac{1 - \operatorname{Re} g(p)}{p}\right),
  \end{equation}
  and if $2 \notin \mathcal{P}$ the factor $\frac{1}{3\e^3}$ improves to $\e^{-3}$. Moreover, if $g(p) \in \{-1, +1\}$ for all $p \in \mathcal{P}$, then the product is real and at least $\exp\bigl(-\frac{3}{2}\sum_{p \in \mathcal{P}} \frac{1 - g(p)}{p}\bigr)$.
  \item[\emph{(ii)}] Let $X \ge 10$, put $D := \sum_{p \le X} \frac{1 - \operatorname{Re} g(p)}{p}$, and let $\sigma \in (0, 1]$ satisfy $A := \sigma\log X \ge 10$. Then $G(s) := \sum_{n = 1}^\infty g(n) n^{-s}$ satisfies
  \begin{equation}\label{eq:full-euler}
    \bigl|G(1 + \sigma)\bigr| \;\ge\; \frac{\e^{-D}}{3\e^3\,\sigma}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For every odd prime $p \ge 3$, put $x := p^{-1 - \sigma} \in (0, 1/3]$ and write $g(p) = \e^{i\theta}$. Since $|1 - \e^{i\theta} x|^2 = (1 - x)^2 + 2 x(1 - \cos\theta)$ and $\log(1 + w) \le w$ for $w \ge 0$,
\[
  \log\left|\frac{1 - x}{1 - \e^{i\theta} x}\right|
  = -\frac{1}{2}\log\!\left(1 + \frac{2 x(1 - \cos\theta)}{(1 - x)^2}\right)
  \ge -\frac{x(1 - \cos\theta)}{(1 - x)^2}
  \ge -x(1 - \cos\theta) - \frac{9}{p^2},
\]
because $\frac{1}{(1 - x)^2} - 1 = \frac{2x - x^2}{(1 - x)^2} \le \frac{9}{2} x$ and $1 - \cos\theta \le 2$ for $x \le 1/3$. Furthermore, $\sum_{p \ge 3} \frac{9}{p^2} \le 9(\frac{1}{9} + \frac{1}{25} + \frac{1}{49} + \frac{1}{121} + \frac{1}{2}\int_{11}^\infty v^{-2}\, dv) < 2.2$. For $p = 2$, $\bigl|\frac{1 - 2^{-1 - \sigma}}{1 - g(2) 2^{-1 - \sigma}}\bigr| \ge \frac{1 - 1/2}{1 + 1/2} = \frac{1}{3} \ge \frac{1}{3}\exp(-\frac{1 - \operatorname{Re} g(2)}{2})$. Multiplying over $p \in \mathcal{P}$ and using $x \le 1/p$ yields~\eqref{eq:finite-euler} (with $\e^{-3}$ in place of $\frac{1}{3\e^3}$ when $2 \notin \mathcal{P}$). If $g(p) \in \{-1, +1\}$, then the factor at $p$ equals $1$ when $g(p) = +1$ and $\frac{1 - x}{1 + x} \ge \frac{1 - 1/p}{1 + 1/p} \ge \e^{-3/p}$ when $g(p) = -1$ (since $h(t) := 3 t + \log\frac{1 - t}{1 + t}$ satisfies $h(0) = 0$ and $h'(t) = \frac{1 - 3 t^2}{1 - t^2} > 0$ on $[0, 1/2]$), giving $\exp(-\frac{3}{2}\sum_{p \in \mathcal{P}} \frac{1 - g(p)}{p})$.

For~(ii), $|G(1 + \sigma)| = \zeta(1 + \sigma)\prod_p \bigl|\frac{1 - p^{-1 - \sigma}}{1 - g(p) p^{-1 - \sigma}}\bigr|$ with $\zeta(1 + \sigma) > \sigma^{-1}$. Summing the pointwise lower bound of~(i) over all primes (noting that the quadratic remainder $\sum_{p \ge 3} 9 / p^2 < 2.2$ already covers every odd prime, both $p \le X$ and $p > X$) gives $\prod_p \bigl|\frac{1 - p^{-1 - \sigma}}{1 - g(p) p^{-1 - \sigma}}\bigr| \ge \frac{1}{3}\exp\bigl(-D - 2.2 - \sum_{p > X} \frac{2}{p^{1 + \sigma}}\bigr)$. By Chebyshev's bound $\psi(v) \le 2 v$, we have $-\frac{\zeta'}{\zeta}(1 + \sigma) = (1 + \sigma)\int_1^\infty \psi(v) v^{-2 - \sigma}\, dv \le 4 / \sigma$ and hence $\sum_{p > X} \frac{2}{p^{1 + \sigma}} \le \frac{2}{\log X}(-\frac{\zeta'}{\zeta}(1 + \sigma)) \le \frac{8}{A} \le 0.8$. Since $2.2 + 0.8 = 3$, this proves~\eqref{eq:full-euler}.
\end{proof}

Finally, we record the power-of-logarithm non-pretentious elimination theorem; its complete self-contained proof (deduced from a logarithmic-average, explicit-constant version of Tao--Ter\"av\"ainen~\cite[Theorem~3.1(ii)]{TT2025}) is given in Appendix~\ref{sec:app-elliott}.

\begin{theorem}[Power-of-logarithm discrepancy dichotomy]\label{thm:comp-edp}
There exists an absolute constant $c_0 > 0$ (effective modulo the constants of~\cite[Sections~4--5 and~8--13]{Pil2026} and~\cite[Theorem~1.7]{MRT2015}) and an absolute constant $B_0 > 0$ such that for every multiplicative function $f : \N \to S^1$, every real $X \ge 10$, and every $0 < c \le c_0$: if $\max_{1 \le N \le X} |S_f(N)| \le (\log X)^c$, then
\begin{equation}\label{eq:comp-M}
  \mathcal{M}\bigl(f;\, X,\, (\log X)^{1/125}\bigr) \le 1000 c\,\log\log X + B_0.
\end{equation}
Consequently, there exist a primitive Dirichlet character $\chi^* \pmod{q^*}$ with $1 \le q^* \le (\log X)^{1/125}$ and a real number $t \in [-X, X]$ such that
\begin{equation}\label{eq:comp-prim}
  \mathbb{D}\bigl(f,\, \chi^* n^{it};\, X\bigr)^2 \le 1000 c\,\log\log X + \log\log\log X + B_1,
\end{equation}
for an absolute constant $B_1 > 0$.
\end{theorem}

\begin{proof}[Deduction of~\eqref{eq:comp-prim} from~\eqref{eq:comp-M}]
By continuity in $t \in [-X, X]$ and finiteness of characters of modulus $\le (\log X)^{1/125}$, the infimum in~\eqref{eq:comp-M} is attained by some character $\chi \pmod q$ ($1 \le q \le (\log X)^{1/125}$) and $t \in [-X, X]$. Let $\chi^* \pmod{q^*}$ be the primitive character inducing $\chi$ ($q^* \mid q$). For every prime $p$ with either $p \nmid q$ or $p \mid q^*$, we have $\chi(p) = \chi^*(p)$; for $p \mid q$ with $p \nmid q^*$, we have $\chi(p) = 0$ and $|\chi^*(p)| = 1$, so passing from $\chi$ to $\chi^*$ increases $\mathbb{D}^2$ by at most $\sum_{p \mid q} \frac{1}{p} \le \log\log(3 q) + O(1) \le \log\log\log X + O(1)$.
\end{proof}

\section{Quantitative CRT rotation trick via Dirichlet convolution and Shiu's theorem}\label{sec:rotation}

In this section we develop the sieve-theoretic quantitative rotation trick. We begin with the bounded-exponent phase-alignment lemma (an effective refinement of~\cite[Section~4.2]{KMT2024}).

\begin{lemma}[Bounded-exponent rotation lemma]\label{lem:rot-exp}
Let $H \ge 1$ be an integer, let $w_1, \dots, w_H \in S^1$, and let $\zeta_1, \dots, \zeta_H \in S^1$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Real case:} If $w_m \in \{-1, +1\}$ and $\zeta_m = -1$ for all $1 \le m \le H$, then choosing $k_m \in \{1, 2\}$ ($k_m := 2$ if $w_m = +1$ and $k_m := 1$ if $w_m = -1$) gives $\sum_{m = 1}^H w_m \zeta_m^{k_m} = H$.
  \item[\emph{(b)}] \emph{General $S^1$ case:} If $\eta_0 \in (0, 2]$ and $|\zeta_m - 1| \ge \eta_0$ for all $1 \le m \le H$, then there exist integers $k_1, \dots, k_H$ satisfying $1 \le k_m \le K_{\mathrm{rot}}(\eta_0) := \max(24,\, \lfloor \pi / \eta_0 \rfloor + 2)$ such that $\bigl|\sum_{m = 1}^H w_m \zeta_m^{k_m}\bigr| \ge \frac{H}{12}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is immediate. For~(b), cover $S^1$ by three closed arcs of angular length $2\pi / 3$. By the pigeonhole principle, there exists $\alpha \in S^1$ such that the arc $I := \{z \in S^1 : \operatorname{Re}(\alpha z) \ge 1/2\} = \{z \in S^1 : |\arg(\alpha z)| \le \pi/3\}$ contains $w_m$ for all $m$ in a subset $J \subseteq \{1, \dots, H\}$ of size $|J| \ge H / 3$. Let $\mathcal{C} := \{z \in S^1 : \operatorname{Re}(\alpha z) \ge 0\}$ be the closed semicircle centered at $\overline{\alpha}$.

Write $\zeta_m = \e^{i\theta_m}$ with $\theta_m \in (-\pi, \pi]$; since $|\zeta_m - 1| = 2|\sin(\theta_m / 2)| \ge \eta_0$, we have $\eta_0 \le |\theta_m| \le \pi$. For each $m \in J$, partition $\R / 2\pi\Z$ into $24$ half-open arcs of length $\pi / 12$; by Dirichlet's pigeonhole principle applied to the $25$ points $\{j\theta_m \bmod 2\pi : 0 \le j \le 24\}$, there exist $0 \le a < b \le 24$ such that $k_m := b - a \in \{1, \dots, 24\}$ satisfies $|\arg(\zeta_m^{k_m})| \le \pi / 12$. Since $|\arg(\alpha w_m)| \le \pi / 3$, we obtain $|\arg(\alpha w_m \zeta_m^{k_m})| \le \frac{5\pi}{12}$ and hence $\operatorname{Re}(\alpha w_m \zeta_m^{k_m}) \ge \cos(\frac{5\pi}{12}) > \frac{1}{4}$. For each $m \notin J$, set $w_m' := \zeta_m w_m$. If $w_m' \in \mathcal{C}$, take $k_m := 1$. Otherwise $\arg(\alpha w_m') \in (\pi / 2, 3\pi / 2)$ (an open interval of length $\pi$). Stepping monotonically by $\theta_m$ (with $\eta_0 \le |\theta_m| \le \pi$), let $j \ge 1$ be the smallest integer such that $\arg(\alpha w_m') + j\theta_m \notin (\pi / 2, 3\pi / 2)$. Then $(j - 1)|\theta_m| < \pi$, so $1 \le j \le \lfloor \pi / \eta_0 \rfloor + 1$; moreover, since the preceding point lay in $(\pi / 2, 3\pi / 2)$ and $|\theta_m| \le \pi$, the point $\arg(\alpha w_m') + j\theta_m \pmod{2\pi}$ lies in the closed complement $[-\pi / 2, \pi / 2]$, i.e., $\zeta_m^{j + 1} w_m = \zeta_m^j w_m' \in \mathcal{C}$. Setting $k_m := j + 1 \in \{2, \dots, \lfloor \pi / \eta_0 \rfloor + 2\}$ gives $\operatorname{Re}(\alpha w_m \zeta_m^{k_m}) \ge 0$. Summing over $m$ yields $\bigl|\sum_{m = 1}^H w_m \zeta_m^{k_m}\bigr| \ge \operatorname{Re}(\alpha\sum_{m = 1}^H w_m \zeta_m^{k_m}) \ge \frac{H}{3}\cdot\frac{1}{4} = \frac{H}{12}$.
\end{proof}

Next we establish the Mellin scale-selection lemma guaranteeing that the truncated convolution sum $\mathcal{C}(Y)$ does not suffer accidental finite-scale cancellation.

\begin{lemma}[Mellin scale selection]\label{lem:mellin-select}
Let $X \ge 10$, let $\chi^* \pmod{q^*}$ be a primitive Dirichlet character, let $\tilde{f} : \N \to S^1$ be completely multiplicative, and define $\tilde{f}_X : \N \to S^1$ to be the completely multiplicative function with $\tilde{f}_X(p) := \tilde{f}(p)$ for $p \le X$ and $\tilde{f}_X(p) := \chi^*(p)$ for $p > X$ (with $p \nmid q^*$, noting every $p \mid q^*$ has $\chi^*(p) = 0$; assume $q^* \le X$). Define the multiplicative convolution $h := \tilde{f}_X * (\mu\chi^*)$, so that $\tilde{f}_X = \chi^* * h$ and $h(p^l) = (\tilde{f}_X(p) - \chi^*(p))\tilde{f}_X(p)^{l - 1}$ for all primes $p$ and $l \ge 1$.

Let $\Gamma \ge 1$ be an integer divisible by $q^*$ and by every prime $p \le 10$, and for real $Y \ge 1$ set
\[
  \mathcal{C}(Y) := \sum_{\substack{1 \le d \le Y \\ (d, \Gamma) = 1}} \frac{h(d)\,\overline{\chi^*(d)}}{d}.
\]
Put $D := \mathbb{D}(\tilde{f}, \chi^*; X)^2$ and $D_1 := \sum_{p \le X,\, p \nmid q^*} \frac{|\tilde{f}(p) - \chi^*(p)|}{p}$. Let $Z_{\max} \ge \e$ be any real number.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Real case:} Suppose $\tilde{f}(p) \in \{-1, +1\}$ for all $p \le X$ and $\chi^*$ is real. Set $A := 3 D + 10$ and $Z_{\min} := \exp\!\bigl(\frac{\log Z_{\max}}{10 A\,\e^{3 D}}\bigr) > 1$. Then there exists $Y_* \in [Z_{\min}, Z_{\max}]$ such that
  \begin{equation}\label{eq:C-real-lb}
    \bigl|\mathcal{C}(Y_*)\bigr| \;\ge\; \frac{4}{5}\,\e^{-3 D / 2}.
  \end{equation}
  \item[\emph{(b)}] \emph{General complex case:} Set $A := D + 2 D_1 + 10$ and $Z_{\min} := \exp\!\bigl(\frac{\log Z_{\max}}{1000 A\,\e^{D + 2 D_1}}\bigr) > 1$. Then there exists $Y_* \in [Z_{\min}, Z_{\max}]$ such that
  \begin{equation}\label{eq:C-complex-lb}
    \bigl|\mathcal{C}(Y_*)\bigr| \;\ge\; \frac{1}{2\e^3}\,\e^{-D}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For every prime $p \nmid \Gamma$, we have $p > 10$ and $p \nmid q^*$ (so $|\chi^*(p)| = 1$). Put $g(p) := \tilde{f}_X(p)\overline{\chi^*(p)} \in S^1$, so $g(p) = 1$ for $p > X$ and $h(p^l)\overline{\chi^*(p^l)} = (g(p) - 1) g(p)^{l - 1}$ for all $l \ge 1$. Since $h(d) = 0$ whenever $d$ has a prime factor $> X$, the series $\sum_{(d, \Gamma) = 1} |h(d)| / d = \prod_{p \le X,\, p \nmid \Gamma}(1 + \frac{|g(p) - 1|}{p - 1})$ converges absolutely. Because $p > 10$ implies $\frac{1}{p - 1} \le \frac{10}{9 p} < \frac{3}{2 p}$, we have for every $Y \ge 1$:
\begin{itemize}
  \item in the real case~(a) (where $|g(p) - 1| = 1 - g(p) \in \{0, 2\}$): $|\mathcal{C}(Y)| \le \exp\bigl(\frac{3}{2}\sum_{p \le X,\, p \nmid \Gamma} \frac{1 - g(p)}{p}\bigr) \le \e^{3 D / 2}$;
  \item in the general complex case~(b): $|\mathcal{C}(Y)| \le \exp\bigl(\frac{10}{9}\sum_{p \le X,\, p \nmid \Gamma} \frac{|g(p) - 1|}{p}\bigr) \le \e^{2 D_1}$.
\end{itemize}

Set $\sigma := A / \log Z_{\max} > 0$. By Fubini's theorem and $\sigma\int_d^\infty Y^{-1 - \sigma}\, dY = d^{-\sigma}$,
\begin{align*}
  \sigma \int_1^\infty \mathcal{C}(Y)\, Y^{-1 - \sigma}\, dY
  &= \sum_{\substack{d = 1 \\ (d, \Gamma) = 1}}^{\infty} \frac{h(d)\,\overline{\chi^*(d)}}{d^{1 + \sigma}} \\
  &= \prod_{\substack{p \le X \\ p \nmid \Gamma}} \left(1 + \sum_{l = 1}^{\infty} \frac{(g(p) - 1) g(p)^{l - 1}}{p^{l(1 + \sigma)}}\right)
   = \prod_{\substack{p \le X \\ p \nmid \Gamma}} \frac{1 - p^{-1 - \sigma}}{1 - g(p)\, p^{-1 - \sigma}}.
\end{align*}
Write $\Pi_\sigma$ for this finite Euler product. Since $2 \mid \Gamma$, Lemma~\ref{lem:euler-lower}(i) gives $\Pi_\sigma \ge \e^{-3 D / 2}$ in case~(a) and $|\Pi_\sigma| \ge \e^{-3}\e^{-D}$ in case~(b). Let $M_{\mathrm{up}}$ denote the uniform bound on $|\mathcal{C}(Y)|$ ($M_{\mathrm{up}} = \e^{3 D / 2}$ in~(a), $M_{\mathrm{up}} = \e^{2 D_1}$ in~(b)). Estimating the two tails:
\begin{itemize}
  \item \emph{Top tail ($Y > Z_{\max}$):} $\bigl|\sigma\int_{Z_{\max}}^\infty \mathcal{C}(Y) Y^{-1 - \sigma}\, dY\bigr| \le M_{\mathrm{up}}\, Z_{\max}^{-\sigma} = M_{\mathrm{up}}\,\e^{-A}$. In~(a), $\e^{3 D / 2}\e^{-3 D - 10} = \e^{-10}\e^{-3 D / 2} < \frac{1}{10}\e^{-3 D / 2}$. In~(b), $\e^{2 D_1}\e^{-D - 2 D_1 - 10} = \e^{-10}\e^{-D} < \frac{1}{10}\e^{-3}\e^{-D}$ (as $\e^{-7} < 10^{-3}$).
  \item \emph{Bottom tail ($1 \le Y < Z_{\min}$):} Using $1 - Z_{\min}^{-\sigma} \le \sigma\log Z_{\min}$, the integral over $[1, Z_{\min}]$ has modulus at most $M_{\mathrm{up}}\,\sigma\log Z_{\min}$. In~(a), this equals $\frac{1}{10}\e^{-3 D / 2}$; in~(b), it equals $\frac{1}{1000}\e^{-D} < \frac{1}{40}\e^{-3}\e^{-D}$ (since $\frac{1}{1000} < \frac{1}{40\e^3} \approx 0.00124$).
\end{itemize}
Since $\sigma\int_{Z_{\min}}^{Z_{\max}} Y^{-1 - \sigma}\, dY < \sigma\int_1^\infty Y^{-1 - \sigma}\, dY = 1$, subtracting both tails leaves
\[
  \sup_{Y \in [Z_{\min}, Z_{\max}]} \bigl|\mathcal{C}(Y)\bigr|
  \ge \left|\sigma\int_{Z_{\min}}^{Z_{\max}} \mathcal{C}(Y)\, Y^{-1 - \sigma}\, dY\right|
  \ge
  \begin{cases}
    \bigl(1 - \frac{1}{10} - \frac{1}{10}\bigr)\e^{-3 D / 2} = \frac{4}{5}\e^{-3 D / 2} & \text{in~(a),} \\
    \bigl(1 - \frac{1}{10} - \frac{1}{40}\bigr)\e^{-3}\e^{-D} > \frac{1}{2\e^3}\e^{-D} & \text{in~(b).}
  \end{cases}
\]
Because $\mathcal{C}(Y)$ is constant on each interval $[k, k + 1)$, the supremum on $[Z_{\min}, Z_{\max}]$ is attained at some $Y_* \in [Z_{\min}, Z_{\max}]$.
\end{proof}

We now assemble the quantitative CRT rotation trick via $f = \chi^* * h$ and Shiu's theorem.

\begin{proposition}[Quantitative CRT rotation lower bound]\label{prop:crt-rot}
Let $X \ge 100$, let $\chi^* \pmod{q^*}$ be a primitive Dirichlet character with $1 < q^* \le X$, let $f : \N \to S^1$ be completely multiplicative, let $t \in \R$, and put $\tilde{f}(n) := f(n) n^{-it}$, $C := \max_{1 \le N \le X} |S_f(N)|$, $D := \mathbb{D}(\tilde{f}, \chi^*; X)^2$, and $D_1 := \sum_{p \le X,\, p \nmid q^*} \frac{|\tilde{f}(p) - \chi^*(p)|}{p}$. Let $H \ge 10$ be an integer, let $P_{\max} > H$ be real, and suppose there exist $H$ distinct primes $p_1, \dots, p_H \in (H, P_{\max}]$ with $p_m \nmid q^*$ and integers $1 \le k_1, \dots, k_H \le K_{\max}$ such that, setting $\zeta_m := \tilde{f}(p_m)\overline{\chi^*(p_m)}$,
\begin{equation}\label{eq:rot-align}
  \left|\sum_{m = 1}^{H} \tilde{f}(m)\,\zeta_m^{k_m}\right| \ge \kappa_0 H
\end{equation}
for some $\kappa_0 \in (0, 1]$. Define
\[
  \Lambda_{\Gamma} := 4 H + \log q^* + H (K_{\max} + 1)\log P_{\max},
  \qquad
  \Phi(H, q^*) := \bigl(\log(3 H)\bigr)\,\log\log(3 q^*).
\]
There exists an effective absolute constant $c_{\mathrm{rot}} > 0$ such that the following hold:
\begin{enumerate}
  \item[\emph{(a)}] \emph{Real case ($t = 0$, $f : \N \to \{-1, +1\}$, $\chi^*$ real, $K_{\max} = 2$, $\kappa_0 = 1$):} If $\Lambda_\Gamma + 2 D + 2 \le \frac{1}{2}\log X$ and
  \begin{equation}\label{eq:rot-cond-real}
    \bigl(\Lambda_\Gamma + 2 D + 2\bigr)\,\Phi(H, q^*)\,(3 D + 10)\,\e^{11 D / 2} \;\le\; c_{\mathrm{rot}}\,\log X,
  \end{equation}
  then
  \begin{equation}\label{eq:rot-out-real}
    C \;\ge\; \frac{1}{5}\, H\,\e^{-3 D / 2}.
  \end{equation}
  \item[\emph{(b)}] \emph{General complex case:} If $\Lambda_\Gamma + 2 D_1 + 2 \le \frac{1}{2}\log X$,
  \begin{equation}\label{eq:rot-cond-complex}
    \bigl(\Lambda_\Gamma + 2 D_1 + 2\bigr)\,\Phi(H, q^*)\,(D + 2 D_1 + 10)\,\e^{2 D + 3 D_1} \;\le\; c_{\mathrm{rot}}\,\kappa_0\,\log X,
  \end{equation}
  and
  \begin{equation}\label{eq:rot-t-cond}
    (|t| + 1)\, H \;\le\; \frac{1}{10}\,\exp\!\left(\frac{\log X}{4000(D + 2 D_1 + 10)\,\e^{D + 2 D_1}}\right),
  \end{equation}
  then
  \begin{equation}\label{eq:rot-out-complex}
    C \;\ge\; \frac{\kappa_0}{12\,\e^3}\, H\,\e^{-D}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We treat~(a) and~(b) simultaneously, indicating the sharper parameters of~(a) at each step. For every prime $p$ dividing $q^*$ or satisfying $p \le H$, set
\[
  e_p := v_p(q^*) + \left\lfloor \frac{\log H}{\log p}\right\rfloor + \ind_{p \le H},
  \qquad
  \Gamma_0 := \prod_{\substack{p \le H \\ \text{or } p \mid q^*}} p^{e_p},
  \qquad
  \Gamma := \Gamma_0 \prod_{j = 1}^{H} p_j^{k_j + 1}.
\]
Because $p_1, \dots, p_H > H$ and $p_j \nmid q^*$, the integers $\Gamma_0, p_1^{k_1 + 1}, \dots, p_H^{k_H + 1}$ are pairwise coprime. By Chebyshev's bounds $\psi(H) \le 2 H$ and $\theta(H) \le 2 H$,
\[
  \log \Gamma_0 = \log q^* + \psi(H) + \theta(H) \le 4 H + \log q^*,
  \qquad
  \log \Gamma \le 4 H + \log q^* + H (K_{\max} + 1)\log P_{\max} = \Lambda_\Gamma.
\]
Moreover, $\Gamma$ is divisible by $q^*$ and by every prime $p \le H$ (hence every $p \le 10$ since $H \ge 10$), and by Mertens' theorem (noting $(1 - 1/p_j)^{-1} \le (1 - 1/H)^{-1}$ for $p_j > H$, so $\prod_{j = 1}^H (1 - 1/p_j)^{-1} \le (1 - 1/H)^{-H} \le 4$),
\begin{equation}\label{eq:phi-ratio}
  \frac{\Gamma}{\varphi(\Gamma)}
  = \left(\prod_{p \le H}\frac{1}{1 - 1/p}\right)
    \left(\prod_{\substack{p \mid q^* \\ p > H}}\frac{1}{1 - 1/p}\right)
    \left(\prod_{j = 1}^{H}\frac{1}{1 - 1/p_j}\right)
  \;\le\; C_{\mathrm{M}}\,\Phi(H, q^*)
\end{equation}
for an effective absolute constant $C_{\mathrm{M}} \ge 1$. Set the effective absolute constants
\[
  C_{\mathrm{err}} := 2000\bigl(5 + C_{\mathrm{Shiu}} + C_{\mathrm{Shiu}}\, C_{\mathrm{M}}\bigr),
  \qquad
  c_{\mathrm{rot}} := \min\!\left(\frac{1}{8000},\; \frac{1}{20\e^3 C_{\mathrm{err}}}\right).
\]

By the Chinese Remainder Theorem, there exists a unique integer $R \in \{1, \dots, \Gamma\}$ satisfying
\[
  R \equiv 0 \pmod{\Gamma_0},
  \qquad
  R \equiv -m + p_m^{k_m} \pmod{p_m^{k_m + 1}} \qquad (1 \le m \le H).
\]
Fix any $m \in \{1, \dots, H\}$. We verify $\gcd(R + m, \Gamma) = m p_m^{k_m}$ prime by prime:
\begin{itemize}
  \item If $p \le H$: since $v_p(m) \le \lfloor \log H / \log p \rfloor < e_p = v_p(\Gamma_0)$ and $p^{e_p} \mid R$, we have $v_p(R + m) = v_p(m)$ and $v_p(\Gamma / (m p_m^{k_m})) = e_p - v_p(m) \ge v_p(q^*) + 1 \ge 1$.
  \item If $p \mid q^*$ and $p > H$: then $v_p(m) = 0$ and $p^{v_p(q^*)} \mid R$, so $v_p(R + m) = 0$ and $v_p(\Gamma / (m p_m^{k_m})) = v_p(q^*) \ge 1$.
  \item If $p = p_m$: $R + m \equiv p_m^{k_m} \pmod{p_m^{k_m + 1}}$ gives $v_{p_m}(R + m) = k_m$ and $v_{p_m}(\Gamma / (m p_m^{k_m})) = 1$.
  \item If $p = p_j$ with $j \ne m$: because $k_j \ge 1$, we have $R + j \equiv p_j^{k_j} \equiv 0 \pmod{p_j}$, so $R + m = (R + j) + (m - j) \equiv m - j \pmod{p_j}$; since $0 < |m - j| < H < p_j$, we have $p_j \nmid (R + m)$, hence $v_{p_j}(R + m) = 0$ and $v_{p_j}(\Gamma / (m p_m^{k_m})) = k_j + 1 \ge 2$.
\end{itemize}
Setting $d_m := m p_m^{k_m} = \gcd(R + m, \Gamma)$, $\Gamma_m := \Gamma / d_m$, and $b_m := (R + m) / d_m$, it follows for every $1 \le m \le H$ that $\rad(\Gamma_m) = \rad(\Gamma)$, $q^* \mid \Gamma_m$, $\gcd(b_m, \Gamma_m) = 1$, and $\Gamma_m / \varphi(\Gamma_m) = \Gamma / \varphi(\Gamma)$. Furthermore, since $q^* m \mid \Gamma_0 \mid R$, we have $q^* \mid (R / m)$, so $b_m p_m^{k_m} = R / m + 1 \equiv 1 \pmod{q^*}$ and therefore
\begin{equation}\label{eq:rot-phase}
  \chi^*(b_m) = \overline{\chi^*(p_m)}^{k_m},
  \qquad
  \tilde{f}(d_m)\,\chi^*(b_m) = \tilde{f}(m)\,\zeta_m^{k_m}.
\end{equation}

Let $D_{\mathrm{eff}} := D$ in case~(a) and $D_{\mathrm{eff}} := D_1$ in case~(b), and put
\[
  Z_{\max} := \frac{X}{2\Gamma\,\e^{2 D_{\mathrm{eff}}}}.
\]
By the hypothesis $\Lambda_\Gamma + 2 D_{\mathrm{eff}} + 2 \le \frac{1}{2}\log X$, we have $\log Z_{\max} \ge \frac{1}{2}\log X$. Let $A$ and $Z_{\min}$ be as in Lemma~\ref{lem:mellin-select}(a) (in case~(a)) or Lemma~\ref{lem:mellin-select}(b) (in case~(b)). Since $\Phi(H, q^*) \ge (\log 30)(\log\log 9) > 1$, $\kappa_0 \le 1$, and $c_{\mathrm{rot}} \le \frac{1}{8000}$, the hypothesis~\eqref{eq:rot-cond-real} (resp.~\eqref{eq:rot-cond-complex}) implies $\log Z_{\min} \ge \frac{\log X}{20(3 D + 10)\e^{3 D}} \ge \frac{\e^{5 D / 2}}{20 c_{\mathrm{rot}}}\Lambda_\Gamma \ge 4\Lambda_\Gamma$ in~(a) and $\log Z_{\min} \ge \frac{\log X}{2000(D + 2 D_1 + 10)\e^{D + 2 D_1}} \ge \frac{\e^{D + D_1}}{2000 c_{\mathrm{rot}}}\Lambda_\Gamma \ge 4\Lambda_\Gamma$ in~(b). In particular $Z_{\min} \ge \Gamma^4 \ge 10^4$, so Lemma~\ref{lem:mellin-select} applies and $\Gamma_m \le \Gamma \le Y_*^{1/4}$ for every $Y_* \in [Z_{\min}, Z_{\max}]$. Let $Y_* \in [Z_{\min}, Z_{\max}]$ be the scale supplied by Lemma~\ref{lem:mellin-select}, so
\begin{equation}\label{eq:CY-lb}
  \bigl|\mathcal{C}(Y_*)\bigr| \ge \mu_0,
  \qquad
  \mu_0 :=
  \begin{cases}
    \frac{4}{5}\,\e^{-3 D / 2} & \text{in~(a),} \\
    \frac{1}{2\e^3}\,\e^{-D} & \text{in~(b).}
  \end{cases}
\end{equation}
Set $X_* := \lfloor 2 Y_* \Gamma\,\e^{2 D_{\mathrm{eff}}} \rfloor \in \N$. Since $Y_* \le Z_{\max}$, we have $X_* \le X$; since $Y_* \ge Z_{\min} \ge 10^4$, we have $\frac{3}{2} Y_* \Gamma\,\e^{2 D_{\mathrm{eff}}} \le X_* \le 2 Y_* \Gamma\,\e^{2 D_{\mathrm{eff}}}$, and hence for every $1 \le m \le H$,
\[
  \frac{X_*}{d_m} \ge \frac{X_*}{\Gamma} \ge \frac{3}{2} Y_*\,\e^{2 D_{\mathrm{eff}}} > Y_*.
\]

Define $G_{\max} := \lfloor (X_* - R - H) / \Gamma \rfloor$, and set $G_{\min} := 1$ in case~(a) ($t = 0$) and $G_{\min} := \lceil X_*^{1/2} / \Gamma \rceil \ge 1$ in case~(b). Consider the double sum
\[
  \Sigma := \frac{\Gamma}{X_*} \sum_{m = 1}^{H} \sum_{G = G_{\min}}^{G_{\max}} \tilde{f}(G\Gamma + R + m).
\]
\emph{Upper bound on $|\Sigma|$.} For every $G \in [G_{\min}, G_{\max}]$, we have $G\Gamma + R + H \le X_* \le X$. In case~(a), $\tilde{f} = f$, so $|\sum_{m = 1}^H f(G\Gamma + R + m)| = |S_f(G\Gamma + R + H) - S_f(G\Gamma + R)| \le 2 C$, whence $|\Sigma| \le 2 C$. In case~(b), for every $G \ge G_{\min}$ we have $a_G := G\Gamma + R \ge G_{\min}\Gamma + R > X_*^{1/2} \ge Z_{\min}^{1/2} \ge \exp\bigl(\frac{\log X}{4000(D + 2 D_1 + 10)\e^{D + 2 D_1}}\bigr)$ (using $\log Z_{\max} \ge \frac{1}{2}\log X$). Writing $T_G(n) := \sum_{j = a_G + 1}^n f(j) = S_f(n) - S_f(a_G)$ (so $|T_G(n)| \le 2 C$) and applying Stieltjes Abel summation to $\sum_{m = 1}^H f(a_G + m)(a_G + m)^{-it}$ gives
\[
  \left|\sum_{m = 1}^{H} \tilde{f}(a_G + m)\right|
  \le 2 C\left(1 + \frac{|t|\, H}{a_G}\right)
  \le \frac{11}{5}\, C,
\]
by~\eqref{eq:rot-t-cond}. Since $G_{\max} \le X_* / \Gamma$, we obtain $|\Sigma| \le 2 C$ in~(a) and $|\Sigma| \le \frac{11}{5} C$ in~(b).

\emph{Lower bound on $|\Sigma|$.} Fix $m \in \{1, \dots, H\}$. As $G$ runs over $[1, G_{\max}]$, the integer $n := G\Gamma_m + b_m$ runs over all elements of the arithmetic progression $n \equiv b_m \pmod{\Gamma_m}$ in $[b_m + \Gamma_m,\, G_{\max}\Gamma_m + b_m]$. Since $1 \le R \le \Gamma$ and $H < \Gamma$, we have $1 \le b_m = (R + m) / d_m < 2\Gamma_m$, so at most $2$ elements of the progression lie in $[1, b_m + \Gamma_m)$; similarly, $X_* - H - \Gamma < G_{\max}\Gamma + R + m \le X_*$ implies $X_* / d_m - 2\Gamma_m < G_{\max}\Gamma_m + b_m \le X_* / d_m$, so at most $2$ elements lie in $(G_{\max}\Gamma_m + b_m,\, X_* / d_m]$. Moreover, in case~(b), omitting $1 \le G < G_{\min}$ removes $G_{\min} - 1 = \lceil X_*^{1/2} / \Gamma \rceil - 1 < X_*^{1/2} / \Gamma$ terms. By complete multiplicativity $\tilde{f}(G\Gamma + R + m) = \tilde{f}(d_m)\tilde{f}(G\Gamma_m + b_m)$,
\begin{equation}\label{eq:G-to-AP}
  \sum_{G = G_{\min}}^{G_{\max}} \tilde{f}(G\Gamma + R + m)
  = \tilde{f}(d_m)\sum_{\substack{1 \le n \le X_* / d_m \\ n \equiv b_m \pmod{\Gamma_m}}} \tilde{f}(n)
    + E_m^{(0)},
\end{equation}
where $|E_m^{(0)}| \le 4$ in~(a) and $|E_m^{(0)}| \le 4 + X_*^{1/2} / \Gamma$ in~(b).

Let $\tilde{f}_X$ and $h = \tilde{f}_X * (\mu\chi^*)$ be as in Lemma~\ref{lem:mellin-select}. Because $X_* / d_m \le X$, every $n \in [1, X_* / d_m]$ satisfies $\tilde{f}(n) = \tilde{f}_X(n) = \sum_{d r = n} h(d)\chi^*(r)$. For $n \equiv b_m \pmod{\Gamma_m}$ with $\gcd(b_m, \Gamma_m) = 1$, every divisor $d \mid n$ satisfies $\gcd(d, \Gamma_m) = 1$ (equivalently $\gcd(d, \Gamma) = 1$, as $\rad(\Gamma_m) = \rad(\Gamma)$), and $r = n / d \equiv b_m d^{-1} \pmod{\Gamma_m}$; since $q^* \mid \Gamma_m$, we have $\chi^*(r) = \chi^*(b_m)\overline{\chi^*(d)}$. Thus, identically,
\[
  \sum_{\substack{1 \le n \le X_* / d_m \\ n \equiv b_m \pmod{\Gamma_m}}} \tilde{f}(n)
  = \chi^*(b_m)\sum_{\substack{1 \le d \le X_* / d_m \\ (d, \Gamma) = 1}} h(d)\,\overline{\chi^*(d)}
    \sum_{\substack{1 \le r \le X_* / (d_m d) \\ r \equiv b_m d^{-1} \pmod{\Gamma_m}}} 1.
\]
Split the $d$-sum at $Y_* \in (1, X_* / d_m)$:
\begin{itemize}
  \item \emph{Small $d \le Y_*$:} Writing $\sum_{1 \le r \le X_* / (d_m d),\, r \equiv b_m d^{-1} \pmod{\Gamma_m}} 1 = \frac{X_*}{d_m \Gamma_m d} + O(1) = \frac{X_*}{\Gamma d} + O(1)$ (with error at most $1$ in modulus) and multiplying by $\tilde{f}(d_m)\chi^*(b_m) = \tilde{f}(m)\zeta_m^{k_m}$ (from~\eqref{eq:rot-phase}) gives main term $\frac{X_*}{\Gamma}\tilde{f}(m)\zeta_m^{k_m}\mathcal{C}(Y_*)$ plus an error $E_m^{(1)}$ bounded via Theorem~\ref{thm:shiu} (with $k = 1$, applied to $w(d) := |h(d)|\ind_{(d, \Gamma) = 1}$, which satisfies $0 \le w(p^l) \le 2$ for all $p, l$ and $\sum_{p \le Y_*} w(p) / p \le D_{\mathrm{eff}}$) by
  \[
    \frac{\Gamma}{X_*}\bigl|E_m^{(1)}\bigr|
    \le \frac{\Gamma}{X_*}\sum_{\substack{1 \le d \le Y_* \\ (d, \Gamma) = 1}} |h(d)|
    \le \frac{\Gamma}{X_*}\, C_{\mathrm{Shiu}}\,\frac{Y_*}{\log Y_*}\,\e^{D_{\mathrm{eff}}}
    \le \frac{C_{\mathrm{Shiu}}}{\log Y_*}\,\e^{-D_{\mathrm{eff}}}.
  \]
  \item \emph{Large $Y_* < d \le X_* / d_m$:} Swapping $d$ and $r$ forces $1 \le r < \frac{X_*}{d_m Y_*} \le 2\Gamma_m\,\e^{2 D_{\mathrm{eff}}}$ and $\gcd(r, \Gamma_m) = 1$, with $U_{m, r} := \frac{X_*}{d_m r} > Y_*$. Since $1 \le \Gamma_m \le \Gamma \le Y_*^{1/4} < U_{m, r}^{1/2}$ and $\gcd(b_m r^{-1}, \Gamma_m) = 1$, extending $Y_* < d \le U_{m, r}$ to $1 \le d \le U_{m, r}$ and applying Theorem~\ref{thm:shiu} to each nonempty $r$ gives
  \begin{align*}
    \bigl|E_m^{(2)}\bigr|
    &\le \sum_{\substack{1 \le r < X_* / (d_m Y_*) \\ (r, \Gamma_m) = 1}}
         \sum_{\substack{1 \le d \le U_{m, r} \\ d \equiv b_m r^{-1} \pmod{\Gamma_m}}} |h(d)| \\
    &\le \sum_{1 \le r < X_* / (d_m Y_*)}
         C_{\mathrm{Shiu}}\,\frac{X_* / (d_m r)}{\varphi(\Gamma_m)\log U_{m, r}}\,\e^{D_{\mathrm{eff}}} \\
    &\le C_{\mathrm{Shiu}}\,\frac{X_*}{d_m\,\varphi(\Gamma_m)\log Y_*}\,\e^{D_{\mathrm{eff}}}\bigl(\log(2\Gamma\,\e^{2 D_{\mathrm{eff}}}) + 1\bigr),
  \end{align*}
  where the final line uses $U_{m, r} > Y_*$ and $X_* / (d_m Y_*) \le 2\Gamma_m\,\e^{2 D_{\mathrm{eff}}} \le 2\Gamma\,\e^{2 D_{\mathrm{eff}}}$. Multiplying by $\Gamma / X_*$ (using $\Gamma / d_m = \Gamma_m$ and~\eqref{eq:phi-ratio}) yields
  \[
    \frac{\Gamma}{X_*}\bigl|E_m^{(2)}\bigr|
    \le C_{\mathrm{Shiu}}\, C_{\mathrm{M}}\,\Phi(H, q^*)\,\frac{\Lambda_\Gamma + 2 D_{\mathrm{eff}} + 2}{\log Z_{\min}}\,\e^{D_{\mathrm{eff}}}.
  \]
\end{itemize}
Note also that $\frac{\Gamma}{X_*} |E_m^{(0)}| \le \frac{4}{Z_{\min}} + \frac{1}{Z_{\min}^{1/2}} \le \frac{5}{\log Z_{\min}}$ (as $Z_{\min} \ge 10^4$). Combining all three errors with our lower bounds for $\log Z_{\min}$ and our definition $C_{\mathrm{err}} = 2000(5 + C_{\mathrm{Shiu}} + C_{\mathrm{Shiu}} C_{\mathrm{M}})$ (noting $\Phi(H, q^*) > 1$ and $\Lambda_\Gamma + 2 D_{\mathrm{eff}} + 2 > 1$), we obtain for every $1 \le m \le H$:
\begin{itemize}
  \item in~(a): $\frac{\Gamma}{X_*}(|E_m^{(0)}| + |E_m^{(1)}| + |E_m^{(2)}|) \le C_{\mathrm{err}}\,\frac{(\Lambda_\Gamma + 2 D + 2)\Phi(H, q^*)(3 D + 10)\e^{4 D}}{\log X}$;
  \item in~(b): $\frac{\Gamma}{X_*}(|E_m^{(0)}| + |E_m^{(1)}| + |E_m^{(2)}|) \le C_{\mathrm{err}}\,\frac{(\Lambda_\Gamma + 2 D_1 + 2)\Phi(H, q^*)(D + 2 D_1 + 10)\e^{D + 3 D_1}}{\log X}$.
\end{itemize}
Since $c_{\mathrm{rot}} \le \frac{1}{20\e^3 C_{\mathrm{err}}}$, hypothesis~\eqref{eq:rot-cond-real} guarantees that the per-term error in~(a) is at most $\frac{1}{20}\e^{-3 D / 2} \le \frac{1}{16}\mu_0$, and hypothesis~\eqref{eq:rot-cond-complex} guarantees that the per-term error in~(b) is at most $\frac{\kappa_0}{20\e^3}\e^{-D} = \frac{1}{10}\kappa_0\mu_0$. Summing~\eqref{eq:G-to-AP} over $1 \le m \le H$ and invoking~\eqref{eq:rot-align} and~\eqref{eq:CY-lb}:
\begin{itemize}
  \item in~(a): $2 C \ge |\Sigma| \ge H\bigl(\frac{4}{5} - \frac{1}{20}\bigr)\e^{-3 D / 2} = \frac{3}{4} H\e^{-3 D / 2}$, giving $C \ge \frac{3}{8} H\e^{-3 D / 2} \ge \frac{1}{5} H\e^{-3 D / 2}$;
  \item in~(b): $\frac{11}{5} C \ge |\Sigma| \ge \kappa_0 H\bigl(\frac{1}{2\e^3} - \frac{1}{20\e^3}\bigr)\e^{-D} = \frac{9\kappa_0}{20\e^3} H\e^{-D}$, giving $C \ge \frac{9\kappa_0}{44\e^3} H\e^{-D} \ge \frac{\kappa_0}{12\e^3} H\e^{-D}$.
\end{itemize}
This completes the proof.
\end{proof}

\section{Complex orthogonal smooth-convolution Bessel bound}\label{sec:bessel}

To handle the complementary regime in which fewer than $H$ deviating primes lie below $P_{\max}$, we establish an orthogonal smooth-convolution Bessel bound for arbitrary (possibly complex) primitive characters $\chi^* \pmod{q^*}$ and arbitrary unimodular completely multiplicative functions $f : \N \to S^1$.

\begin{proposition}[Complex orthogonal smooth-convolution Bessel bound]\label{prop:bessel}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a (possibly complex) primitive Dirichlet character, let $f : \N \to S^1$ be completely multiplicative, and for real $t \ge 1$ put
\[
  \mathcal{S}(t) := \bigl\{p \le t : p \nmid q^*,\; f(p) \ne \chi^*(p)\bigr\}.
\]
For real $Y \ge 10$, set $D(Y) := \mathbb{D}(f, \chi^*; Y)^2$, and for $\theta \in (0, 1/2]$ define
\begin{align*}
  \Lambda_\theta^{\C}(f; Y) &:= \theta\log Y - 4\sum_{p \in \mathcal{S}(Y)} \frac{|f(p) - \chi^*(p)|}{p^{1 - \theta}}, \\
  \Delta_\theta^{\C}(Y) &:= \Lambda_\theta^{\C}(f; Y) - \log\log Y - D(Y) - C_*^{\C}(q^*),
\end{align*}
where $C_*^{\C}(q^*) := 10\log q^* + \log(36\pi\e^3) + 2$ and $c_*(q^*) := \frac{\sqrt{q^*}}{4\pi\sqrt{2\log q^* + 1}}$. Whenever $\Delta_\theta^{\C}(Y) \ge 0$,
\begin{equation}\label{eq:bessel-complex}
  \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|
  \;\ge\; \frac{c_*(q^*)}{3\e^3}\,\e^{-D(Y)}\sqrt{\Delta_\theta^{\C}(Y) + 1}.
\end{equation}
Moreover, in the real case ($f : \N \to \{-1, +1\}$ and $\chi^*$ real), defining instead $\Lambda_\theta^{\R}(f; Y) := \theta\log Y - 3\sum_{p \in \mathcal{S}(Y)} p^{\theta - 1}$, $C_*^{\R}(q^*) := 10\log q^* + \log(12\pi) + 2$, and $\Delta_\theta^{\R}(Y) := \Lambda_\theta^{\R}(f; Y) - \log\log Y - \frac{3}{2} D(Y) - C_*^{\R}(q^*)$, whenever $\Delta_\theta^{\R}(Y) \ge 0$ one has the sharper bound
\begin{equation}\label{eq:bessel-real}
  \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|
  \;\ge\; c_*(q^*)\,\e^{-3 D(Y) / 2}\sqrt{\Delta_\theta^{\R}(Y) + 1}.
\end{equation}
Note also that since there is no primitive character modulo $2$, every $q^* > 1$ satisfies $q^* \ge 3$ and hence $c_*(q^*) \ge c_*(3) > 0.07$.
\end{proposition}

\begin{proof}
We present a unified complex proof establishing~\eqref{eq:bessel-complex} (and simultaneously the sharper real bound~\eqref{eq:bessel-real}). Fix any prime $p_0 \mid q^*$, write $q^* = p_0^e q_0$ ($e \ge 1$, $p_0 \nmid q_0$), and assume $\Delta_\theta^{\C}(Y) \ge 0$ (resp.\ $\Delta_\theta^{\R}(Y) \ge 0$). Since $\theta \le 1/2$, we have $\frac{1}{2}\log Y \ge \theta\log Y \ge 10\log q^* + 2$, so $Y > (q^*)^{20} \ge (q^* p_0^2)^4$ and $L_1 := \lfloor \frac{\log(Y / q^*)}{\log p_0} \rfloor \ge 3$. Put $Y' := q^* p_0^{L_1} \in (Y / p_0, Y]$ and $K_{\max} := \lfloor \frac{\log Y'}{\log p_0} \rfloor$, so $K_{\max} + 1 < 1.45\log Y + 1$.

Define completely multiplicative functions $f_0, f_Y$ by setting $f_0(p_0) := f(p_0)$, $f_0(p) := 0$ for $p \mid q_0$, $f_0(p) := \chi^*(p)$ for $p \nmid q^*$; and $f_Y(p) := f(p)$ for $p \le Y$ or $p \mid q^*$, $f_Y(p) := \chi^*(p)$ otherwise. For $\operatorname{Re} s > 1$,
\begin{align*}
  \sum_{n = 1}^{\infty} \frac{f_Y(n)}{n^s}
  &= \left(\sum_{n = 1}^{\infty} \frac{f_0(n)}{n^s}\right)
     \left(\prod_{p \mid q_0} \frac{1}{1 - f(p) p^{-s}}\right)
     \left(\prod_{p \in \mathcal{S}(Y)} \frac{1 - \chi^*(p) p^{-s}}{1 - f(p) p^{-s}}\right) \\
  &= \left(\sum_{n = 1}^{\infty} \frac{f_0(n)}{n^s}\right)\left(\sum_{d = 1}^{\infty} \frac{\alpha(d)}{d^s}\right),
\end{align*}
where $\alpha$ is multiplicative, supported on integers whose prime factors divide $q_0$ or lie in $\mathcal{S}(Y)$ (so $p_0 \nmid d$ whenever $\alpha(d) \ne 0$), with $\alpha(p^k) = f(p)^k$ for $p \mid q_0$ and $\alpha(p^k) = (f(p) - \chi^*(p)) f(p)^{k - 1}$ for $p \in \mathcal{S}(Y)$ ($k \ge 1$). Since $f_Y(n) = f(n)$ for all $1 \le n \le Y' \le Y$, we have the exact identity
\begin{equation}\label{eq:bessel-conv}
  S_f(u) = \sum_{1 \le d \le Y'} \alpha(d)\, S_{f_0}(u / d) \qquad (0 \le u \le Y').
\end{equation}
Moreover, $\overline{\chi^*(d)} = 0$ if $\gcd(d, q_0) > 1$, so by Lemma~\ref{lem:euler-lower}(i),
\[
  \Pi_{\mathcal{S}} := \sum_{d = 1}^{\infty} \frac{\alpha(d)\,\overline{\chi^*(d)}}{d}
  = \prod_{p \in \mathcal{S}(Y)} \frac{1 - 1 / p}{1 - f(p)\overline{\chi^*(p)} / p}
\]
satisfies $|\Pi_{\mathcal{S}}| \ge \frac{1}{3\e^3}\e^{-D(Y)}$ in general, and $\Pi_{\mathcal{S}} \ge \e^{-3 D(Y) / 2}$ in the real case.

For $0 \le j \le L_1 - 1$, put $\xi_j := (q^* p_0^j)^{-1}$. Because $\xi_j Y' = p_0^{L_1 - j}$ are distinct positive integers, $\{e(\xi_j u)\}_{0 \le j < L_1}$ is orthonormal in $L^2([0, Y'], du / Y')$, so Bessel's inequality gives
\begin{equation}\label{eq:bessel-ineq}
  \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|^2
  \;\ge\; \frac{1}{Y'}\int_0^{Y'} \bigl|S_f(u)\bigr|^2\, du
  \;\ge\; \sum_{j = 0}^{L_1 - 1} \bigl|\widehat{S_f}(\xi_j)\bigr|^2.
\end{equation}
For each $1 \le d \le Y'$ with $p_0 \nmid d$ and $0 \le j < L_1$, integrating $S_{f_0}(u / d) = \sum_{1 \le m \le Y' / d} f_0(m)\ind_{u \ge d m}$ against $e(-\xi_j u)\, du / Y'$ gives
\[
  I(d, j) := \frac{1}{Y'}\int_0^{Y'} S_{f_0}(u / d)\, e(-\xi_j u)\, du
  = \frac{q^* p_0^j}{2\pi i Y'}\left(\sum_{1 \le m \le Y' / d} f_0(m)\, e\!\left(-\frac{d m}{q^* p_0^j}\right) - S_{f_0}(Y' / d)\right).
\]
Partitioning $1 \le m \le Y' / d$ by $v_{p_0}(m) = k \in \{0, \dots, K_{\max}\}$ ($m = p_0^k r$, $1 \le r \le R_k := \lfloor Y' / (d p_0^k) \rfloor$, noting $\chi^*(r) = 0$ whenever $p_0 \mid r$ so the condition $p_0 \nmid r$ drops identically):
\begin{itemize}
  \item \emph{$k = j$:} By primitivity of $\chi^*$, $\sum_{r = 1}^{q^*} \chi^*(r) e(-d r / q^*) = \overline{\chi^*(-d)}\,\tau(\chi^*)$ for every $d \in \Z$ (with $|\tau(\chi^*)| = \sqrt{q^*}$), yielding $f(p_0)^j \overline{\chi^*(-d)}\tau(\chi^*)\frac{Y'}{d q^* p_0^j} + O_{\le 3 q^*}(1)$;
  \item \emph{$j < k \le K_{\max}$:} Complete blocks of length $q^*$ sum to $\overline{\chi^*(-d p_0^{k - j})}\tau(\chi^*) = 0$, leaving total remainder $< q^* K_{\max}$;
  \item \emph{$0 \le k < j$:} Shifting $r \mapsto r + q^* p_0^{j - k - 1}$ fixes $\chi^*(r)$ and multiplies $e(-\frac{d r}{q^* p_0^{j - k}})$ by $e(-d / p_0) \ne 1$ (since $p_0 \nmid d$), so complete periods of length $q^* p_0^{j - k}$ vanish, leaving total remainder $< \sum_{r = 1}^j q^* p_0^r \le 2 q^* p_0^j$;
  \item \emph{Boundary term:} $|S_{f_0}(Y' / d)| = \bigl|\sum_{k = 0}^{K_{\max}} f(p_0)^k S_{\chi^*}(R_k \bmod q^*)\bigr| \le q^*(K_{\max} + 1)$.
\end{itemize}
Since $\frac{3 + 2(K_{\max} + 1)}{2\pi} < \log Y$ and $\frac{2}{2\pi} < 1$ for $Y \ge 10$, we obtain
\[
  I(d, j) = \frac{f(p_0)^j\,\overline{\chi^*(-1)}\,\tau(\chi^*)}{2\pi i}\,\frac{\overline{\chi^*(d)}}{d} + E_{d, j},
  \qquad
  \bigl|E_{d, j}\bigr| \le \frac{(q^*)^2\bigl(p_0^{2 j} + p_0^j \log Y\bigr)}{Y'}.
\]

Next we bound $A_\theta := \sum_{d = 1}^\infty |\alpha(d)| d^{-(1 - \theta)}$. For every prime $p \ge 2$ and $\theta \in (0, 1/2]$, we have $u_p := p^{\theta - 1} \le 2^{-1/2}$, so $(1 - u_p)^{-1} \le 2 + \sqrt{2} < 4$. Hence $\prod_{p \mid q_0}(1 - u_p)^{-1} \le 4^{\omega(q_0)} \le (q^*)^2$, and for every $p \in \mathcal{S}(Y)$,
\[
  1 + \sum_{k = 1}^{\infty} |\alpha(p^k)| u_p^k
  = 1 + \frac{|f(p) - \chi^*(p)|\, u_p}{1 - u_p}
  \le \exp\!\bigl(4 |f(p) - \chi^*(p)| u_p\bigr),
\]
yielding $A_\theta \le (q^*)^2 \exp\bigl(4\sum_{p \in \mathcal{S}(Y)} |f(p) - \chi^*(p)| p^{\theta - 1}\bigr)$ (and in the real case, $|f(p) - \chi^*(p)| = 2$ gives $\frac{1 + u_p}{1 - u_p} \le \e^{3 u_p}$ on $[0, 2^{-1/2}]$, yielding $A_\theta \le (q^*)^2 \exp(3\sum_{p \in \mathcal{S}(Y)} p^{\theta - 1})$). By Rankin's bound and $(Y')^{-\theta} \le (q^*)^{1/2} Y^{-\theta}$,
\[
  \max\!\left(\sum_{d > Y'} \frac{|\alpha(d)|}{d},\; \frac{1}{Y'}\sum_{d \le Y'} |\alpha(d)|\right)
  \le (Y')^{-\theta} A_\theta
  \le (q^*)^{5/2}\,\e^{-\Lambda_\theta(f; Y)},
\]
where $\Lambda_\theta = \Lambda_\theta^{\C}$ (resp.\ $\Lambda_\theta^{\R}$). Integrating~\eqref{eq:bessel-conv} against $e(-\xi_j u)\, du / Y'$ and noting $1 + p_0^{2 j} + p_0^j \log Y \le 3 p_0^{2 j} \log Y$ gives
\[
  \bigl|\widehat{S_f}(\xi_j)\bigr|
  \ge \frac{\sqrt{q^*}}{2\pi}\,\bigl|\Pi_{\mathcal{S}}\bigr|
      - 3 (q^*)^{9/2}\, p_0^{2 j}\,(\log Y)\,\e^{-\Lambda_\theta(f; Y)}.
\]
Put $L_2 := \lfloor \frac{\Delta_\theta(Y)}{2\log p_0} \rfloor \ge 0$ (where $\Delta_\theta = \Delta_\theta^{\C}$, resp.\ $\Delta_\theta^{\R}$). Since $\Delta_\theta(Y) < \frac{1}{2}\log Y - 6\log q^*$, we have $L_2 < L_1 - 1$. For every $0 \le j \le L_2$, our definition of $C_*^{\C}(q^*)$ (resp.\ $C_*^{\R}(q^*)$) ensures that the error term is at most half the main term, so $|\widehat{S_f}(\xi_j)| \ge \frac{\sqrt{q^*}}{4\pi}|\Pi_{\mathcal{S}}|$. Using $L_2 + 1 \ge \frac{\Delta_\theta(Y) + 1}{2\log p_0 + 1} \ge \frac{\Delta_\theta(Y) + 1}{2\log q^* + 1}$ in~\eqref{eq:bessel-ineq} proves~\eqref{eq:bessel-complex} and~\eqref{eq:bessel-real}. Finally, $x \mapsto \frac{x}{2\log x + 1}$ is strictly increasing for $x \ge 2$ (as $2\log 2 > 1$), so $c_*(q^*) \ge c_*(3) > 0.07$ for all $q^* \ge 3$.
\end{proof}

\begin{corollary}[Sparse-deviation Bessel bound]\label{cor:bessel-sparse}
Under the notation of Proposition~\ref{prop:bessel}, put $M_0 := \max(3, |\mathcal{S}(Y)|)$ and $D_1(Y) := \sum_{p \in \mathcal{S}(Y)} \frac{|f(p) - \chi^*(p)|}{p}$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{Real case ($f : \N \to \{-1, +1\}$, $\chi^*$ real):} Whenever $\frac{\log Y}{2\log M_0} \ge 2\log\log Y + 12 D(Y) + 2 C_*^{\R}(q^*) + 6$,
  \begin{equation}\label{eq:bessel-sparse-real}
    \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|
    \;\ge\; \frac{c_*(q^*)}{2}\,\e^{-3 D(Y) / 2}\sqrt{\frac{\log Y}{\log M_0}}.
  \end{equation}
  \item[\emph{(b)}] \emph{General complex case:} Whenever $\frac{\log Y}{2\log M_0} \ge 2\log\log Y + 22 D_1(Y) + 2 D(Y) + 2 C_*^{\C}(q^*) + 44$,
  \begin{equation}\label{eq:bessel-sparse-complex}
    \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|
    \;\ge\; \frac{c_*(q^*)}{6\e^3}\,\e^{-D(Y)}\sqrt{\frac{\log Y}{\log M_0}}.
  \end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
Set $\theta := \frac{1}{2\log M_0} \in (0, 1/2)$ (as $M_0 \ge 3 > \e$). Splitting $\mathcal{S}(Y)$ at $M_0^2$ and using $(M_0^2)^\theta = \e$ and $|f(p) - \chi^*(p)| \le 2$:
\begin{itemize}
  \item in~(a): $\sum_{p \in \mathcal{S}(Y)} p^{\theta - 1} \le \e\sum_{p \in \mathcal{S}(Y),\, p \le M_0^2} \frac{1}{p} + M_0 (M_0^2)^{\theta - 1} \le \frac{\e}{2} D(Y) + 1$, so $\Delta_\theta^{\R}(Y) \ge \frac{\log Y}{2\log M_0} - \log\log Y - (\frac{3\e}{2} + \frac{3}{2}) D(Y) - C_*^{\R}(q^*) - 3 \ge \frac{\log Y}{4\log M_0}$ (since $\frac{3\e}{2} + \frac{3}{2} < 6$);
  \item in~(b): $\sum_{p \in \mathcal{S}(Y)} |f(p) - \chi^*(p)| p^{\theta - 1} \le \e D_1(Y) + 2 M_0 (M_0^2)^{\theta - 1} \le \e D_1(Y) + 2\e$, so $\Delta_\theta^{\C}(Y) \ge \frac{\log Y}{2\log M_0} - \log\log Y - 4\e D_1(Y) - D(Y) - C_*^{\C}(q^*) - 8\e \ge \frac{\log Y}{4\log M_0}$ (since $4\e < 11$ and $8\e < 22$).
\end{itemize}
Substituting into~\eqref{eq:bessel-real} and~\eqref{eq:bessel-complex} yields~\eqref{eq:bessel-sparse-real} and~\eqref{eq:bessel-sparse-complex}.
\end{proof}

To handle arbitrary Archimedean twists $t \in \R$ on $S^1$ without losing control near $n = 1$, we establish a shifted-interval analogue of Proposition~\ref{prop:bessel} on a subinterval $[Y_1, Y_1 + W'] \subset [Y/2, Y]$ where the factor $n^{-it}$ varies slowly.

\begin{proposition}[Shifted-interval complex orthogonal smooth-convolution Bessel bound]\label{prop:bessel-shifted}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a (possibly complex) primitive Dirichlet character, let $f : \N \to S^1$ be completely multiplicative, let $t \in \R$, and put $\tilde{f}(n) := f(n) n^{-it}$. For real $Y \ge 10$, set
\[
  \mathcal{S}_{\tilde{f}}(Y) := \bigl\{p \le Y : p \nmid q^*,\; \tilde{f}(p) \ne \chi^*(p)\bigr\},
  \qquad
  D(Y) := \mathbb{D}\bigl(\tilde{f},\, \chi^*;\, Y\bigr)^2,
\]
and for $\theta \in (0, 1/2]$ define
\begin{align*}
  \Lambda_\theta^{\mathrm{sh}}(\tilde{f}; Y) &:= \theta\log Y - \log\bigl(20(|t| + 1)\bigr) - 4\sum_{p \in \mathcal{S}_{\tilde{f}}(Y)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta}}, \\
  \Delta_\theta^{\mathrm{sh}}(Y) &:= \Lambda_\theta^{\mathrm{sh}}(\tilde{f}; Y) - \log\log Y - D(Y) - C_*^{\mathrm{sh}}(q^*),
\end{align*}
where $C_*^{\mathrm{sh}}(q^*) := 11\log q^* + \log(72\pi\e^3) + 2$ and $c_*(q^*) := \frac{\sqrt{q^*}}{4\pi\sqrt{2\log q^* + 1}} > 0.07$ (since $q^* \ge 3$). Whenever $\Delta_\theta^{\mathrm{sh}}(Y) \ge 0$,
\begin{equation}\label{eq:bessel-shifted}
  \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|
  \;\ge\; \frac{c_*(q^*)}{9\e^3}\,\e^{-D(Y)}\sqrt{\Delta_\theta^{\mathrm{sh}}(Y) + 1}.
\end{equation}
\end{proposition}

\begin{proof}
Fix a prime $p_0 \mid q^*$, write $q^* = p_0^e q_0$ ($e \ge 1$, $p_0 \nmid q_0$), set $C := \max_{1 \le N \le Y} |S_f(N)|$, and put $W := \frac{Y}{20(|t| + 1)}$. Assume $\Delta_\theta^{\mathrm{sh}}(Y) \ge 0$. Since $\theta \in (0, 1/2]$, we have
\[
  \frac{1}{2}\log Y
  \ge \theta\log Y
  \ge \log\bigl(20(|t| + 1)\bigr) + 11\log q^* + \log(72\pi\e^3) + 2,
\]
so $\log Y \ge 2\log(20(|t| + 1)) + 22\log q^* + 4$ and $\log W = \log Y - \log(20(|t| + 1)) > 22\log q^* + 4$. Thus $Y > 20 \cdot 3^{22} > 100$ and $W / q^* > (q^*)^{21} \ge p_0^{21}$, whence $L_1 := \bigl\lfloor \frac{\log(W / q^*)}{\log p_0} \bigr\rfloor \ge 21$. Define
\[
  Y_1 := \lceil Y / 2 \rceil \ge Y / 2,
  \qquad
  W' := q^* p_0^{L_1} \in (W / p_0,\, W],
  \qquad
  K_{\max} := \left\lfloor \frac{\log Y}{\log p_0} \right\rfloor.
\]
Note that $Y_1 + W' < \frac{Y}{2} + 1 + \frac{Y}{20} < Y$ (as $Y > 100$) and $K_{\max} + 1 < 1.45\log Y + 1$.

For $u \in [Y_1, Y_1 + W']$, define $T(u) := S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1) = \sum_{Y_1 < n \le u} f(n) n^{-it}$. Writing $N_1 := \lfloor u \rfloor \in [Y_1, Y_1 + W']$ and $U_0(n) := S_f(n) - S_f(Y_1)$ (so $U_0(Y_1) = 0$ and $|U_0(n)| \le 2 C$ for $Y_1 \le n \le Y$), discrete Abel summation gives (trivially if $N_1 = Y_1$, and otherwise)
\[
  T(u) = U_0(N_1)\, N_1^{-it} + \sum_{n = Y_1 + 1}^{N_1 - 1} U_0(n)\bigl(n^{-it} - (n + 1)^{-it}\bigr).
\]
Since $|n^{-it} - (n + 1)^{-it}| = \bigl|\int_n^{n + 1} (-it) w^{-1 - it}\, dw\bigr| \le |t| / Y_1$ for every $n \ge Y_1 + 1$, and $N_1 - 1 - Y_1 < W'$, we obtain for every $u \in [Y_1, Y_1 + W']$,
\[
  \bigl|T(u)\bigr|
  \le 2 C\left(1 + \frac{|t|\, W'}{Y_1}\right)
  \le 2 C\left(1 + \frac{|t|}{10(|t| + 1)}\right)
  < 3 C.
\]

For $0 \le j \le L_1 - 1$, put $\xi_j := (q^* p_0^j)^{-1}$. Because $\xi_j W' = p_0^{L_1 - j}$ are distinct positive integers, $\{e(\xi_j u)\}_{0 \le j < L_1}$ is orthonormal in $L^2([Y_1, Y_1 + W'], du / W')$ and every $e(\xi_j u)$ is orthogonal to the constant function $1$. Consequently, the constant offset $S_{\tilde{f}}(Y_1)$ drops out of the Fourier coefficients
\[
  \widehat{T}^{\mathrm{sh}}(\xi_j)
  := \frac{1}{W'}\int_{Y_1}^{Y_1 + W'} T(u)\, e(-\xi_j u)\, du
  = \frac{1}{W'}\int_{Y_1}^{Y_1 + W'} S_{\tilde{f}}(u)\, e(-\xi_j u)\, du,
\]
and Bessel's inequality yields
\begin{equation}\label{eq:bessel-sh-ineq}
  9 C^2
  \;\ge\; \frac{1}{W'}\int_{Y_1}^{Y_1 + W'} \bigl|T(u)\bigr|^2\, du
  \;\ge\; \sum_{j = 0}^{L_1 - 1} \bigl|\widehat{T}^{\mathrm{sh}}(\xi_j)\bigr|^2.
\end{equation}

Exactly as in the proof of Proposition~\ref{prop:bessel}, define completely multiplicative functions $f_0$ and $\tilde{f}_Y$ by $f_0(p_0) := \tilde{f}(p_0)$, $f_0(p) := 0$ for $p \mid q_0$, $f_0(p) := \chi^*(p)$ for $p \nmid q^*$; and $\tilde{f}_Y(p) := \tilde{f}(p)$ for $p \le Y$ or $p \mid q^*$, $\tilde{f}_Y(p) := \chi^*(p)$ otherwise. Then $\tilde{f}_Y = f_0 * \alpha$ with $\alpha(p^k) = \tilde{f}(p)^k$ for $p \mid q_0$, $\alpha(p^k) = (\tilde{f}(p) - \chi^*(p))\tilde{f}(p)^{k - 1}$ for $p \in \mathcal{S}_{\tilde{f}}(Y)$, and $\alpha(p^k) = 0$ for all other primes $p$ (so $p_0 \nmid d$ whenever $\alpha(d) \ne 0$). Because $Y_1 + W' < Y$, we have the exact identity
\begin{equation}\label{eq:bessel-sh-conv}
  S_{\tilde{f}}(u) = \sum_{1 \le d \le Y} \alpha(d)\, S_{f_0}(u / d) \qquad (u \in [Y_1, Y_1 + W']),
\end{equation}
and Lemma~\ref{lem:euler-lower}(i) gives $|\Pi_{\mathcal{S}}| := \bigl|\sum_{d = 1}^\infty \alpha(d)\overline{\chi^*(d)} / d\bigr| \ge \frac{1}{3\e^3}\e^{-D(Y)}$.

For each $1 \le d \le Y$ with $p_0 \nmid d$ and $0 \le j < L_1$, write $S_{f_0}(u / d) = S_{f_0}(Y_1 / d) + \sum_{Y_1 / d < m \le (Y_1 + W') / d} f_0(m)\ind_{u \ge d m}$ on $[Y_1, Y_1 + W']$. Using $\int_{Y_1}^{Y_1 + W'} e(-\xi_j u)\, du = 0$ and $e(-\xi_j(Y_1 + W')) = e(-\xi_j Y_1)$, direct integration gives
\begin{align*}
  I^{\mathrm{sh}}(d, j)
  &:= \frac{1}{W'}\int_{Y_1}^{Y_1 + W'} S_{f_0}(u / d)\, e(-\xi_j u)\, du \\
  &= \frac{q^* p_0^j}{2\pi i W'}\sum_{Y_1 / d < m \le (Y_1 + W') / d} f_0(m)\, e\!\left(-\frac{d m}{q^* p_0^j}\right) \\
  &\qquad - \frac{q^* p_0^j\, e(-\xi_j Y_1)}{2\pi i W'}\Bigl(S_{f_0}\bigl((Y_1 + W') / d\bigr) - S_{f_0}(Y_1 / d)\Bigr).
\end{align*}
Partitioning $Y_1 / d < m \le (Y_1 + W') / d$ by $v_{p_0}(m) = k \in \{0, \dots, K_{\max}\}$ ($m = p_0^k r$ with $R_k^- < r \le R_k^+$, where $R_k^- := \lfloor Y_1 / (d p_0^k) \rfloor$ and $R_k^+ := \lfloor (Y_1 + W') / (d p_0^k) \rfloor$, so $|(R_k^+ - R_k^-) - \frac{W'}{d p_0^k}| < 1$):
\begin{itemize}
  \item \emph{$k = j$:} Decomposing $(R_j^-, R_j^+]$ into $N_{\mathrm{blk}} := \lfloor (R_j^+ - R_j^-) / q^* \rfloor$ complete blocks of length $q^*$ plus a remainder of $< q^*$ terms gives $|N_{\mathrm{blk}} - \frac{W'}{d q^* p_0^j}| < 1 + \frac{1}{q^*} < 2$; since each complete block sums to $\overline{\chi^*(-d)}\tau(\chi^*)$ ($|\tau(\chi^*)| = \sqrt{q^*}$) and $2\sqrt{q^*} + q^* < 3 q^*$ (as $q^* \ge 3$), this contributes $\tilde{f}(p_0)^j \overline{\chi^*(-d)}\tau(\chi^*)\frac{W'}{d q^* p_0^j} + O_{< 3 q^*}(1)$;
  \item \emph{$j < k \le K_{\max}$:} Complete blocks of length $q^*$ vanish since $p_0 \mid q^*$, leaving total remainder $< q^* K_{\max}$;
  \item \emph{$0 \le k < j$:} Complete blocks of length $q^* p_0^{j - k}$ vanish since $p_0 \nmid d$, leaving total remainder $< \sum_{r = 1}^j q^* p_0^r \le 2 q^* p_0^j$;
  \item \emph{Boundary term:} $\bigl|S_{f_0}((Y_1 + W') / d) - S_{f_0}(Y_1 / d)\bigr| = \bigl|\sum_{k = 0}^{K_{\max}} \tilde{f}(p_0)^k \sum_{R_k^- < r \le R_k^+} \chi^*(r)\bigr| \le q^*(K_{\max} + 1)$.
\end{itemize}
Since $\frac{2}{2\pi} < 1$ and $\frac{2 K_{\max} + 4}{2\pi} < \frac{2.9\log Y + 4}{2\pi} < \log Y$ for $Y \ge 10$, we obtain
\[
  I^{\mathrm{sh}}(d, j)
  = \frac{\tilde{f}(p_0)^j\,\overline{\chi^*(-1)}\,\tau(\chi^*)}{2\pi i}\,\frac{\overline{\chi^*(d)}}{d} + E_{d, j}^{\mathrm{sh}},
  \qquad
  \bigl|E_{d, j}^{\mathrm{sh}}\bigr| \le \frac{(q^*)^2\bigl(p_0^{2 j} + p_0^j \log Y\bigr)}{W'}.
\]

Exactly as in Proposition~\ref{prop:bessel}, $A_\theta := \sum_{d = 1}^\infty |\alpha(d)| d^{-(1 - \theta)} \le (q^*)^2 \exp\bigl(4\sum_{p \in \mathcal{S}_{\tilde{f}}(Y)} |\tilde{f}(p) - \chi^*(p)| p^{\theta - 1}\bigr)$. Since $W' > W / p_0 \ge \frac{Y}{20(|t| + 1) q^*}$ gives $\frac{Y}{W'} < 20(|t| + 1) q^*$ (and $\frac{Y}{W'} \ge 20 > 1$), Rankin's bound yields
\[
  \max\!\left(\sum_{d > Y} \frac{|\alpha(d)|}{d},\; \frac{1}{W'}\sum_{d \le Y} |\alpha(d)|\right)
  \le \frac{Y}{W'}\, Y^{-\theta} A_\theta
  \le (q^*)^3\,\e^{-\Lambda_\theta^{\mathrm{sh}}(\tilde{f}; Y)}.
\]
Integrating~\eqref{eq:bessel-sh-conv} against $e(-\xi_j u)\, du / W'$ on $[Y_1, Y_1 + W']$ and using $1 + p_0^{2 j} + p_0^j \log Y \le 3 p_0^{2 j} \log Y$ therefore gives
\[
  \bigl|\widehat{T}^{\mathrm{sh}}(\xi_j)\bigr|
  \ge \frac{\sqrt{q^*}}{2\pi}\,\bigl|\Pi_{\mathcal{S}}\bigr|
      - 3 (q^*)^5\, p_0^{2 j}\,(\log Y)\,\e^{-\Lambda_\theta^{\mathrm{sh}}(\tilde{f}; Y)}.
\]
Put $L_2 := \bigl\lfloor \frac{\Delta_\theta^{\mathrm{sh}}(Y)}{2\log p_0} \bigr\rfloor \ge 0$. Because $\Delta_\theta^{\mathrm{sh}}(Y) < \frac{1}{2}\log Y - \log(20(|t| + 1)) - 11\log q^* < \log W - 11\log q^* < 2(\log W - \log q^* - \log p_0)$, we have $\frac{\Delta_\theta^{\mathrm{sh}}(Y)}{2\log p_0} < \frac{\log(W / q^*)}{\log p_0} - 1$ and hence $L_2 \le L_1 - 1$. Since $C_*^{\mathrm{sh}}(q^*) > \frac{9}{2}\log q^* + \log(36\pi\e^3)$, for every $0 \le j \le L_2$ the error term is at most half the main term, giving $|\widehat{T}^{\mathrm{sh}}(\xi_j)| \ge \frac{\sqrt{q^*}}{4\pi}|\Pi_{\mathcal{S}}| \ge \frac{\sqrt{q^*}}{12\pi\e^3}\e^{-D(Y)}$. Inserting $L_2 + 1 \ge \frac{\Delta_\theta^{\mathrm{sh}}(Y) + 1}{2\log p_0 + 1} \ge \frac{\Delta_\theta^{\mathrm{sh}}(Y) + 1}{2\log q^* + 1}$ into~\eqref{eq:bessel-sh-ineq} and dividing by $3$ yields~\eqref{eq:bessel-shifted}.
\end{proof}

\section{Proofs of the main theorems}\label{sec:proofs}

\subsection{Proof of Theorem~\ref{thm:pret-third}}\label{sec:proof-pret-third}

Let $X \ge 10$, let $\chi^* \pmod{q^*}$ be a real primitive Dirichlet character with $1 < q^* \le \exp((\log X)^{1/6})$, let $f : \N \to \{-1, +1\}$ be completely multiplicative, and put $C := \max_{1 \le N \le X} |S_f(N)| \ge 1$ and $D := \mathbb{D}(f, \chi^*; X)^2$. Write $L := \log X$, $\ell := \log\log X$ (assuming $X \ge X_{\mathrm{abs}}$ is larger than a sufficiently large effective absolute constant, since for $10 \le X < X_{\mathrm{abs}}$ the right-hand side of~\eqref{eq:pret-third} is $O(1)$ while $C \ge |S_f(1)| = 1$), and $\lambda(q^*) := \log\log(3 q^*)$.

Let $c_{\mathrm{rot}} > 0$ be the effective absolute constant of Proposition~\ref{prop:crt-rot}. Define
\begin{equation}\label{eq:H-W-choice}
\begin{gathered}
  H_* := \left(\frac{c_{\mathrm{rot}}\, L}{1000\,\ell^2\,\lambda(q^*)\,(3 D + 10)\,\e^{11 D / 2}}\right)^{1/3},
  \qquad
  H_0 := \lfloor H_* \rfloor, \\
  W := H_0^2 \log(3 H_0),
  \qquad
  P_{\max} := \e^W.
\end{gathered}
\end{equation}
Notice that the right-hand side of~\eqref{eq:pret-third} is $\asymp H_*\,\e^{-3 D / 2}$. We may assume that
\begin{equation}\label{eq:H0-large}
  H_0 \ge 100\sqrt{\ell + \log q^* + D + 10},
\end{equation}
for otherwise we check directly that $H_*\,\e^{-3 D / 2} \ll 1 \le C$. Indeed, if $D \ge \frac{1}{4}\ell$, then $H_*\,\e^{-3 D / 2} \le L^{1/3}\e^{-10 D / 3} \le L^{1/3 - 5/6} < 1 \le C$. If instead $D < \frac{1}{4}\ell$ and~\eqref{eq:H0-large} fails, then $\sqrt{\ell + \log q^* + D + 10} \le 2 L^{1/12}$ (as $\log q^* \le L^{1/6}$), so $H_* < H_0 + 1 < 201 L^{1/12}$; rearranging~\eqref{eq:H-W-choice} gives
\[
  \e^{11 D / 2}
  \;\gg\; \frac{L}{H_*^3\,\ell^2\,\lambda(q^*)\,(3 D + 10)}
  \;\gg\; \frac{L^{3/4}}{\ell^4},
\]
and therefore $\e^{3 D / 2} = (\e^{11 D / 2})^{3/11} \gg L^{9/44}\ell^{-12/11} \gg L^{1/5}$, which yields $H_*\,\e^{-3 D / 2} \ll L^{1/12 - 1/5} < 1 \le C$ for $X \ge X_{\mathrm{abs}}$. Thus~\eqref{eq:pret-third} holds trivially whenever~\eqref{eq:H0-large} fails.

Assume henceforth that~\eqref{eq:H0-large} holds. Then $H_0 \ge \frac{1}{2} H_* \ge 100$, $D < \frac{1}{4}\ell$, $H_0 \le L^{1/3}$ (so $\log(3 H_0) \le \ell$), $W = H_0^2\log(3 H_0) \ge 10^4(\ell + \log q^* + D + 10)$, and $H_0 W \ge \log q^* + 2 D + 2$. In particular, for $K_{\max} = 2$:
\[
  \Lambda_\Gamma + 2 D + 2
  = 4 H_0 + \log q^* + 3 H_0 W + 2 D + 2
  \le 5 H_0 W
  = 5 H_0^3 \log(3 H_0)
  \le 5 H_0^3\,\ell.
\]
Hence by~\eqref{eq:H-W-choice},
\[
  (\Lambda_\Gamma + 2 D + 2)\,\Phi(H_0, q^*)\,(3 D + 10)\,\e^{11 D / 2}
  \le 5 H_0^3\,\ell^2\,\lambda(q^*)\,(3 D + 10)\,\e^{11 D / 2}
  \le \frac{c_{\mathrm{rot}}}{200}\, L
  \le c_{\mathrm{rot}}\, L,
\]
and also $\Lambda_\Gamma + 2 D + 2 \le \frac{1}{2} L$ (so $P_{\max} = \e^W < X$).

Let $\mathcal{S}(t) := \{p \le t : p \nmid q^*,\, f(p) = -\chi^*(p)\}$, and consider the two exhaustive subcases:
\begin{itemize}
  \item \emph{Subcase 1: $|\mathcal{S}(P_{\max}) \cap (H_0, P_{\max}]| \ge H_0$.}
  Select $H_0$ distinct primes $p_1, \dots, p_{H_0} \in \mathcal{S}(P_{\max}) \cap (H_0, P_{\max}]$. By Lemma~\ref{lem:rot-exp}(a), there exist $k_1, \dots, k_{H_0} \in \{1, 2\}$ satisfying~\eqref{eq:rot-align} with $\kappa_0 = 1$. Every hypothesis of Proposition~\ref{prop:crt-rot}(a) holds (with $H = H_0$), yielding
  \[
    C \;\ge\; \frac{1}{5}\, H_0\,\e^{-3 D / 2}.
  \]
  \item \emph{Subcase 2: $|\mathcal{S}(P_{\max}) \cap (H_0, P_{\max}]| < H_0$.}
  Then $M_0 := \max(3, |\mathcal{S}(P_{\max})|) < 2 H_0 < 3 H_0$. Since $\frac{W}{2\log M_0} \ge \frac{H_0^2 \log(3 H_0)}{2\log(3 H_0)} = \frac{1}{2} H_0^2 \ge 5000(\ell + \log q^* + D + 10)$ by~\eqref{eq:H0-large}, while $\log W \le \log L = \ell$ and $C_*^{\R}(q^*) = 10\log q^* + \log(12\pi) + 2$, the threshold of Corollary~\ref{cor:bessel-sparse}(a) at $Y = P_{\max}$ holds with room to spare. Because $D(P_{\max}) \le D$ and $c_*(q^*) > 0.07$,~\eqref{eq:bessel-sparse-real} gives
  \[
    C \;\ge\; \max_{1 \le N \le P_{\max}} \bigl|S_f(N)\bigr|
      \;\ge\; \frac{0.07}{2}\,\e^{-3 D / 2}\sqrt{\frac{H_0^2\log(3 H_0)}{\log(3 H_0)}}
      \;=\; 0.035\, H_0\,\e^{-3 D / 2}.
  \]
\end{itemize}
In both subcases, $C \gg H_0\,\e^{-3 D / 2} \gg \frac{L^{1/3}}{\ell^{2/3}\lambda(q^*)^{1/3}(D + 1)^{1/3}}\e^{-10 D / 3}$, proving Theorem~\ref{thm:pret-third}. \qed

\subsection{Real rigidification, the principal case $q^* = 1$, and proof of Theorem~\ref{thm:real-edp}}\label{sec:proof-real}

We record the real rigidification lemma and the principal-character elimination lemma, and deduce Theorem~\ref{thm:real-edp}.

\begin{lemma}[Real rigidification]\label{lem:real-rigid}
Let $X \ge X_0$ be larger than a sufficiently large effective absolute threshold, let $f : \N \to \{-1, +1\}$ be completely multiplicative, let $\chi^* \pmod{q^*}$ be a primitive Dirichlet character with $1 \le q^* \le (\log X)^{1/125}$, and let $t \in [-X, X]$. Suppose
\[
  D_0 := \mathbb{D}\bigl(f,\, \chi^* n^{it};\, X\bigr)^2 \le \frac{1}{400}\,\log\log X.
\]
Then $\chi^*$ is real (i.e., $(\chi^*)^2$ is principal), $|2 t| < 3$, and
\begin{equation}\label{eq:real-rigid-D}
  D := \mathbb{D}(f, \chi^*; X)^2 \le 10 D_0 + 2\log\log\log X + O(1),
\end{equation}
with an effective absolute implied constant independent of $f$, $\chi^*$, and $X$.
\end{lemma}

\begin{proof}
For every $z \in S^1$, $|z^2 - 1| = |z - 1|\,|1 + z| \le 2 |z - 1|$, so $1 - \operatorname{Re}(z^2) = \frac{1}{2}|z^2 - 1|^2 \le 4\cdot\frac{1}{2}|z - 1|^2 = 4(1 - \operatorname{Re} z)$. Applying this to $z = f(p)\overline{\chi^*(p)} p^{-it}$ for $p \nmid q^*$ (using $f(p)^2 = 1$) and noting $1 \le 4$ for $p \mid q^*$ (where $\chi^*(p) = 0$) gives $\mathbb{D}(1, (\chi^*)^2 n^{2 i t}; X)^2 \le 4 D_0$. Let $\xi \pmod{q_\xi}$ be the primitive character inducing $(\chi^*)^2$ ($q_\xi \mid q^* \le (\log X)^{1/125}$). Passing from $(\chi^*)^2$ to $\xi$ adds at most $\sum_{p \mid q^*} 1/p \le \log\log\log X + O(1)$, so
\begin{equation}\label{eq:xi-upper}
  \mathbb{D}\bigl(1,\, \xi n^{2 i t};\, X\bigr)^2
  \le 4 D_0 + \log\log\log X + O(1)
  \le 0.02\log\log X
\end{equation}
for $X \ge X_0$. If $q_\xi > 1$, then Lemma~\ref{lem:mertens-rf}(i) and~(iii) (with $|2 t| \le 2 X$) give $|L(\sigma_X + 2 i t, \overline{\xi})| \ll \log q_\xi + (\log(2 X + 3))^{2/3} \ll (\log X)^{2/3}$ and hence $\mathbb{D}(1, \xi n^{2 i t}; X)^2 \ge \frac{1}{3}\log\log X - O(1)$, contradicting~\eqref{eq:xi-upper}. Thus $q_\xi = 1$, i.e., $\chi^*$ is real.

Now $\xi \equiv 1$ in~\eqref{eq:xi-upper}. If $|2 t| \ge 3$, Lemma~\ref{lem:mertens-rf}(i) and~(ii) (at $u = 1$) give $|\zeta(\sigma_X + 2 i t)| \ll (\log(2 X + 3))^{2/3} \ll (\log X)^{2/3}$, again contradicting~\eqref{eq:xi-upper}. Hence $|2 t| < 3$ (and $|t| \le |2 t| < 3$). By Lemma~\ref{lem:mertens-rf}(iv),
\[
  \mathbb{D}(1, n^{it}; X)^2
  = \frac{1}{2}\log\!\bigl(1 + (t\log X)^2\bigr) + O(1)
  \le \frac{1}{2}\log\!\bigl(1 + (2 t\log X)^2\bigr) + O(1)
  = \mathbb{D}(1, n^{2 i t}; X)^2 + O(1).
\]
Finally, for $p \nmid q^*$ the circle inequality $|z_1 z_2 - 1|^2 \le 2|z_1 - 1|^2 + 2|z_2 - 1|^2$ with $z_1 = f(p)\overline{\chi^*(p)} p^{-it}$ and $z_2 = p^{it}$ (and $1 \le 2 \cdot 1$ for $p \mid q^*$) yields $\mathbb{D}(f, \chi^*; X)^2 \le 2 D_0 + 2\mathbb{D}(1, n^{it}; X)^2 \le 10 D_0 + 2\log\log\log X + O(1)$.
\end{proof}

\begin{lemma}[Elimination of the principal case $q^* = 1$]\label{lem:q1-elim}
Let $X \ge 100$, let $f : \N \to S^1$ be completely multiplicative, let $t \in \R$, and put $C := \max_{1 \le N \le X} |S_f(N)|$ and $D := \mathbb{D}(f, n^{it}; X)^2$.
\begin{enumerate}
  \item[\emph{(a)}] If $t = 0$, then $C \ge \frac{\log X}{12\e^3 (D + 10)\,\e^D}$.
  \item[\emph{(b)}] More generally, if $u_0 \in [10, X]$ satisfies $12(1 + |t|) \le u_0$ and $1 + \log u_0 \le \frac{\log X}{12\e^3 (D + 10)\,\e^D}$, then $C \ge \frac{\log X}{6\e^3 (D + 10)\,\e^D}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $\tilde{f}(n) := f(n) n^{-it}$, $\widetilde{F}(s) := \sum_{n = 1}^\infty \tilde{f}(n) n^{-s}$, $A := D + 10$, and $\sigma := A / \log X$. If $\sigma > 1$, then $D + 10 > \log X$ and both lower bounds are $< 1 \le C$ trivially; assume therefore $\sigma \in (0, 1]$. By Lemma~\ref{lem:euler-lower}(ii), $|\widetilde{F}(1 + \sigma)| \ge \frac{\e^{-D}\log X}{3\e^3 (D + 10)}$. The top tail satisfies
\[
  \left|\sum_{n > X} \frac{\tilde{f}(n)}{n^{1 + \sigma}}\right|
  \le \int_{\lfloor X \rfloor}^{\infty} v^{-1 - \sigma}\, dv
  \le \frac{2\,\e^{-A}}{\sigma}
  = \frac{2\,\e^{-10}\,\e^{-D}}{\sigma}
  < \frac{1}{100}\,\bigl|\widetilde{F}(1 + \sigma)\bigr|.
\]
For~(a) ($t = 0$), Abel summation on $[1, X]$ gives $\bigl|\sum_{n \le X} f(n) n^{-1 - \sigma}\bigr| \le \frac{C}{X^{1 + \sigma}} + (1 + \sigma) C\int_1^X u^{-2 - \sigma}\, du \le 3 C$, so $3 C \ge \frac{99}{100}|\widetilde{F}(1 + \sigma)|$, yielding~(a). For~(b), split $\sum_{n \le X}$ at $u_0$: the range $n \le u_0$ has modulus $\le 1 + \log u_0 \le \frac{1}{4}|\widetilde{F}(1 + \sigma)|$, while on $(u_0, X]$ writing $T_0(w) := S_f(w) - S_f(u_0)$ ($|T_0(w)| \le 2 C$, $T_0(u_0) = 0$) and applying Stieltjes Abel summation gives modulus at most $\frac{2 C}{X} + 2 C(2 + |t|)\int_{u_0}^\infty w^{-2}\, dw \le \frac{6 C(1 + |t|)}{u_0} \le \frac{1}{2} C$. Subtracting both tails yields $\frac{1}{2} C \ge \frac{1}{2}|\widetilde{F}(1 + \sigma)|$ and hence~(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real-edp}]
Set $c := \min(c_0, 10^{-6}) > 0$. Let $X \ge X_1$ be larger than a sufficiently large absolute threshold (effective modulo the constants of~\cite{Pil2026,MRT2015}; for $10 \le X < X_1$,~\eqref{eq:real-edp} follows from $|S_f(1)| = 1$). Suppose for contradiction that $f : \N \to \{-1, +1\}$ is completely multiplicative and $C := \max_{1 \le N \le X} |S_f(N)| \le (\log X)^c$. Since $c \le c_0$, Theorem~\ref{thm:comp-edp} produces a primitive Dirichlet character $\chi^* \pmod{q^*}$ with $1 \le q^* \le (\log X)^{1/125}$ and $t \in [-X, X]$ such that
\[
  D_0 := \mathbb{D}(f, \chi^* n^{it}; X)^2
  \le 1000 c\log\log X + \log\log\log X + B_1
  \le 0.0011\log\log X
  < \frac{1}{400}\log\log X
\]
for $X \ge X_1$. Applying Lemma~\ref{lem:real-rigid} shows that $\chi^*$ is real and
\[
  D := \mathbb{D}(f, \chi^*; X)^2
  \le 10 D_0 + 2\log\log\log X + O(1)
  \le 0.012\log\log X.
\]
If $q^* = 1$, Lemma~\ref{lem:q1-elim}(a) yields $C \gg \frac{\log X}{(D + 10)\e^D} \gg (\log X)^{0.98}$, contradicting $C \le (\log X)^c$. If $1 < q^* \le (\log X)^{1/125}$, Theorem~\ref{thm:pret-third} gives
\[
  C \gg \frac{(\log X)^{1/3}}{(\log\log X)^{4/3}}\,\e^{-10 D / 3} \gg (\log X)^{1/3 - 0.04 - o(1)} \gg (\log X)^{0.29},
\]
again contradicting $C \le (\log X)^c \le (\log X)^{10^{-6}}$. This proves Theorem~\ref{thm:real-edp}.
\end{proof}

\subsection{Iterated two-scale rigidification and proofs of Theorem~\ref{thm:S1-loc}, Corollary~\ref{cor:S1-sparse}, and Theorem~\ref{thm:mum-edp}}\label{sec:proof-S1}

\begin{proposition}[Iterated rigidification on $S^1$]\label{prop:iter-rigid}
Set $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$. There exists an absolute threshold $X_2 \ge 100$ (effective modulo the constants of~\cite{Pil2026,MRT2015}) such that if $X \ge X_2$ and $f : \N \to S^1$ is completely multiplicative with $\max_{1 \le N \le X} |S_f(N)| \le (\log X)^{c_1}$, then there exist a primitive Dirichlet character $\chi^* \pmod{q^*}$ with $1 \le q^* \le (\log X)^{1/125}$ and a real frequency $t$ satisfying $|t| \le \exp((\log X)^{0.01})$ together with Theorem~\ref{thm:S1-loc}\emph{(ii)(1)} (with $C_2 := B_1$).
\end{proposition}

\begin{proof}
Define the $18$ scales $Y_j := \exp((\log X)^{(3/4)^j})$ and exponents $c_{\mathrm{eff}, j} := c_1 (4 / 3)^j$ for $j = 0, 1, \dots, 17$. Since $(4 / 3)^{17} < 134$, we have $0 < c_{\mathrm{eff}, j} < 0.005\, c_0 \cdot 134 = 0.67\, c_0 < c_0$ and $(\log Y_j)^{c_{\mathrm{eff}, j}} = (\log X)^{c_1}$ identically for every $0 \le j \le 17$. For $X \ge X_2$ sufficiently large, every $Y_j \ge 10$ satisfies
\[
  \max_{1 \le N \le Y_j} \bigl|S_f(N)\bigr|
  \le (\log X)^{c_1}
  = (\log Y_j)^{c_{\mathrm{eff}, j}}.
\]
Applying Theorem~\ref{thm:comp-edp} at each $Y_j$ with $c = c_{\mathrm{eff}, j} \in (0, c_0]$ (noting $1000 c_{\mathrm{eff}, j}\log\log Y_j = 1000 c_1\log\log X$ and $\log\log\log Y_j \le \log\log\log X$) yields primitive Dirichlet characters $\chi_j^* \pmod{q_j^*}$ with $1 \le q_j^* \le (\log Y_j)^{1/125} \le (\log X)^{1/125}$ and real frequencies $t_j \in [-Y_j, Y_j]$ such that
\begin{equation}\label{eq:Dj-bound}
  D_j := \mathbb{D}\bigl(f,\, \chi_j^* n^{i t_j};\, Y_j\bigr)^2
  \le 1000 c_1\log\log X + \log\log\log X + B_1
  \le 2 \times 10^{-5}\log\log X
\end{equation}
for all $0 \le j \le 17$ and $X \ge X_2$.

Fix any $j \in \{0, 1, \dots, 16\}$. By the pointwise circle inequality on $p \le Y_{j + 1}$,
\[
  \mathbb{D}\bigl(1,\, \overline{\chi_j^*}\chi_{j + 1}^* n^{i(t_{j + 1} - t_j)};\, Y_{j + 1}\bigr)^2
  \le 2 D_j + 2 D_{j + 1}
  \le 8 \times 10^{-5}\log\log X.
\]
Let $\xi_j \pmod{q_{\xi, j}}$ be the primitive character inducing $\overline{\chi_j^*}\chi_{j + 1}^*$, so $q_{\xi, j} \le q_j^* q_{j + 1}^* \le (\log X)^{2/125}$. Passing to $\xi_j$ adds at most $\sum_{p \mid q_j^* q_{j + 1}^*} 1/p \le 2\log\log\log X + O(1)$, giving
\begin{equation}\label{eq:xij-upper}
  \mathbb{D}\bigl(1,\, \xi_j n^{i(t_{j + 1} - t_j)};\, Y_{j + 1}\bigr)^2
  \le 10^{-4}\log\log X.
\end{equation}
On the other hand, $|t_{j + 1} - t_j| \le Y_j + Y_{j + 1} \le 2 Y_j$, so $\log(|t_{j + 1} - t_j| + 3) \le (\log X)^{(3/4)^j} + 2$ and
\[
  \log\!\Bigl(\bigl(\log(|t_{j + 1} - t_j| + 3)\bigr)^{2/3}\Bigr)
  \le \frac{2}{3}\left(\frac{3}{4}\right)^j \log\log X + O(1).
\]
Meanwhile $\log\log Y_{j + 1} = (3/4)^{j + 1}\log\log X$ and $\log q_{\xi, j} \le \frac{2}{125}\log\log X$. Since
\[
  \left(\frac{3}{4} - \frac{2}{3}\right)\left(\frac{3}{4}\right)^j \log\log X
  = \frac{1}{12}\left(\frac{3}{4}\right)^j \log\log X
  \ge \frac{1}{12}\left(\frac{3}{4}\right)^{16} \log\log X
  > 8 \times 10^{-4}\log\log X,
\]
Lemma~\ref{lem:mertens-rf}(i)--(iii) implies that if $q_{\xi, j} > 1$ or $|t_{j + 1} - t_j| \ge 3$, then $\mathbb{D}(1, \xi_j n^{i(t_{j + 1} - t_j)}; Y_{j + 1})^2 \ge 8 \times 10^{-4}\log\log X - O(1)$, contradicting~\eqref{eq:xij-upper}.

Therefore $q_{\xi, j} = 1$ (so $\chi_j^* = \chi_{j + 1}^*$, as both are primitive) and $|t_{j + 1} - t_j| < 3$ for every $0 \le j \le 16$. Setting $\chi^* := \chi_0^*$ and $t := t_0$ gives Theorem~\ref{thm:S1-loc}(ii)(1) from~\eqref{eq:Dj-bound} at $j = 0$, and telescoping yields
\[
  |t| \le |t_{17}| + 3 \cdot 17 \le Y_{17} + 51 = \exp\!\bigl((\log X)^{(3/4)^{17}}\bigr) + 51 \le \exp\!\bigl((\log X)^{0.01}\bigr)
\]
for $X \ge X_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:S1-loc} and Corollary~\ref{cor:S1-sparse}]
Let $c_1 := \min(0.005\, c_0, 10^{-8})$ and let $X_3 \ge X_2$ be a sufficiently large absolute threshold (effective modulo~\cite{Pil2026,MRT2015}). Set $C_1 := (\log X_3)^{-c_1} \in (0, 1]$. For $10 \le X < X_3$, option~(i) holds immediately from $|S_f(1)| = 1 \ge C_1(\log X)^{c_1}$. Suppose now that $X \ge X_3$ and option~(i) fails, so $C := \max_{1 \le N \le X} |S_f(N)| < C_1(\log X)^{c_1} \le (\log X)^{c_1}$.

By Proposition~\ref{prop:iter-rigid}, there exist a primitive character $\chi^* \pmod{q^*}$ with $1 \le q^* \le (\log X)^{1/125}$ and a real number $t$ with $|t| \le \exp((\log X)^{0.01})$ satisfying~(ii)(1) (with $C_2 := B_1$). Put $\tilde{f}(n) := f(n) n^{-it}$, $D := \mathbb{D}(\tilde{f}, \chi^*; X)^2 \le 2 \times 10^{-5}\log\log X$, and
\[
  D_1 := \sum_{\substack{p \le X \\ p \nmid q^*}} \frac{|\tilde{f}(p) - \chi^*(p)|}{p}
  \le \sqrt{2 D (\log\log X + O(1))}
  \le 0.007\log\log X.
\]
If $q^* = 1$, applying Lemma~\ref{lem:q1-elim}(b) with $u_0 := \exp((\log X)^{1/2})$ (which satisfies $12(1 + |t|) \le u_0$ and $1 + \log u_0 \ll (\log X)^{1/2} \ll \frac{\log X}{(D + 10)\e^D}$) gives $C \gg (\log X)^{0.99}$, contradicting $C \le (\log X)^{c_1}$. Thus $1 < q^* \le (\log X)^{1/125}$.

\emph{Proof of~\emph{(ii)(2)}.} Set $H := \lfloor (\log X)^{1/20} \rfloor$, $Y := \exp((\log X)^{1/10})$, and $\eta_0 := (\log X)^{-4/5}$. Suppose for contradiction that $|\mathcal{S}_{\mathrm{hi}}(Y)| \ge 2(\log X)^{1/20} \ge 2 H$. Since there are at most $H$ primes $\le H$, there exist $H$ distinct primes $p_1, \dots, p_H \in \mathcal{S}_{\mathrm{hi}}(Y) \cap (H, Y]$. Each satisfies $p_m \nmid q^*$ and $|\zeta_m - 1| = |\tilde{f}(p_m) - \chi^*(p_m)| \ge \eta_0$, so Lemma~\ref{lem:rot-exp}(b) produces integers $1 \le k_1, \dots, k_H \le K_{\max} := \max(24, \lfloor \pi / \eta_0 \rfloor + 2) \le 4(\log X)^{4/5}$ satisfying~\eqref{eq:rot-align} with $\kappa_0 = 1/12$. We verify the three hypotheses of Proposition~\ref{prop:crt-rot}(b) (with $P_{\max} = Y$):
\begin{itemize}
  \item $\Lambda_\Gamma \le 4 H + \log q^* + H (K_{\max} + 1)(\log X)^{1/10} \le 6 (\log X)^{19/20}$, so $\Lambda_\Gamma + 2 D_1 + 2 \le \frac{1}{2}\log X$;
  \item since $\Phi(H, q^*) \ll (\log\log X)^2$ and $\e^{2 D + 3 D_1} \le (\log X)^{0.022}$, the left-hand side of~\eqref{eq:rot-cond-complex} is $\ll (\log X)^{0.972}(\log\log X)^3 = o(\log X)$;
  \item since $\e^{D + 2 D_1} \le (\log X)^{0.015}$, the right-hand side of~\eqref{eq:rot-t-cond} is at least $\frac{1}{10}\exp((\log X)^{0.97})$, whereas $(|t| + 1) H \le 2\exp((\log X)^{0.01})(\log X)^{1/20}$.
\end{itemize}
Proposition~\ref{prop:crt-rot}(b) therefore yields
\[
  C \;\ge\; \frac{1}{144\e^3}\, H\,\e^{-D} \;\gg\; (\log X)^{0.05 - 0.001} \;\gg\; (\log X)^{0.049},
\]
contradicting $C \le (\log X)^{c_1}$. Hence $|\mathcal{S}_{\mathrm{hi}}(Y)| < 2(\log X)^{1/20}$, proving~(ii)(2).

\emph{Proof of~\emph{(ii)(3)}.} Put $\theta_1 := 10(\log X)^{-0.08} \in (0, 1/2]$ (for $X \ge X_3$), so that $\theta_1\log Y = 10(\log X)^{0.02}$. Write $\Sigma_{\mathrm{lo}}$ for the left-hand side of~\eqref{eq:S1-energy}, and suppose for contradiction that $\Sigma_{\mathrm{lo}} < (\log X)^{0.02}$. To bound the contribution of $\mathcal{S}_{\mathrm{hi}}(Y)$, set $M_{\mathrm{hi}} := |\mathcal{S}_{\mathrm{hi}}(Y)| < 2(\log X)^{1/20}$ and $U_{\mathrm{hi}} := \max(3, M_{\mathrm{hi}})^2 \le 4(\log X)^{1/10}$. Because $\theta_1\log U_{\mathrm{hi}} \le 10(\log X)^{-0.08}(\log 4 + 0.1\log\log X) < 1$ for $X \ge X_3$, we have $U_{\mathrm{hi}}^{\theta_1} < \e$. Splitting $\mathcal{S}_{\mathrm{hi}}(Y)$ at $U_{\mathrm{hi}}$ (and using $|\tilde{f}(p) - \chi^*(p)| \le 2$ and $M_{\mathrm{hi}} / U_{\mathrm{hi}} \le 1$),
\[
  \sum_{p \in \mathcal{S}_{\mathrm{hi}}(Y)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta_1}}
  \le U_{\mathrm{hi}}^{\theta_1}\sum_{\substack{p \in \mathcal{S}_{\mathrm{hi}}(Y) \\ p \le U_{\mathrm{hi}}}} \frac{|\tilde{f}(p) - \chi^*(p)|}{p}
      + 2 M_{\mathrm{hi}}\, U_{\mathrm{hi}}^{\theta_1 - 1}
  \le \e D_1 + 2\e
  \ll \log\log X.
\]
Hence $4\sum_{p \in \mathcal{S}_{\tilde{f}}(Y)} |\tilde{f}(p) - \chi^*(p)| p^{\theta_1 - 1} < 4(\log X)^{0.02} + O(\log\log X)$. Meanwhile $\log(20(|t| + 1)) \le (\log X)^{0.01} + O(1)$, $\log\log Y = 0.1\log\log X$, $D(Y) \le D \le 2 \times 10^{-5}\log\log X$, and $C_*^{\mathrm{sh}}(q^*) \le \frac{11}{125}\log\log X + O(1)$. Therefore
\[
  \Delta_{\theta_1}^{\mathrm{sh}}(Y)
  > 10(\log X)^{0.02} - 4(\log X)^{0.02} - (\log X)^{0.01} - O(\log\log X)
  \ge 5(\log X)^{0.02} > 0
\]
for $X \ge X_3$. Applying Proposition~\ref{prop:bessel-shifted} at scale $Y$ and exponent $\theta = \theta_1$ (with $c_*(q^*) > 0.07$ and $\e^{-D(Y)} \ge (\log X)^{-2 \times 10^{-5}}$) yields
\[
  C \;\ge\; \max_{1 \le N \le Y} \bigl|S_f(N)\bigr|
    \;\ge\; \frac{0.07}{9\e^3}\,\e^{-D(Y)}\sqrt{5(\log X)^{0.02} + 1}
    \;\gg\; (\log X)^{0.009},
\]
contradicting $C \le (\log X)^{c_1} \le (\log X)^{10^{-8}}$. This establishes~(ii)(3).

\emph{Proof of~\emph{(ii)(4)} and Corollary~\ref{cor:S1-sparse}.} Partition $\{p \le Y : p \nmid q^*,\, |\tilde{f}(p) - \chi^*(p)| < (\log X)^{-4/5}\}$ into the band $\mathcal{B}_{\chi^*, t}(Y)$ of~\eqref{eq:S1-band} and the ultra-micro set $\mathcal{U}(Y) := \{p \le Y : p \nmid q^*,\, |\tilde{f}(p) - \chi^*(p)| < \exp(-12(\log X)^{0.02})\}$. Since every $p \le Y$ satisfies $p^{\theta_1} \le Y^{\theta_1} = \exp(10(\log X)^{0.02})$,
\[
  \sum_{p \in \mathcal{U}(Y)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta_1}}
  \le \exp\!\bigl(-2(\log X)^{0.02}\bigr)\sum_{p \le Y} \frac{1}{p}
  \le \exp\!\bigl(-2(\log X)^{0.02}\bigr)\bigl(0.1\log\log X + O(1)\bigr)
  < 1
\]
for $X \ge X_3$. If $|\mathcal{B}_{\chi^*, t}(Y)| \le M := \exp((\log X)^{0.05})$, then $(M^2)^{\theta_1} = \exp(20(\log X)^{-0.03}) < \e$ for $X \ge X_3$, and splitting $\mathcal{B}_{\chi^*, t}(Y)$ at $M^2$ yields
\[
  \sum_{p \in \mathcal{B}_{\chi^*, t}(Y)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta_1}}
  \le (M^2)^{\theta_1}\sum_{\substack{p \in \mathcal{B}_{\chi^*, t}(Y) \\ p \le M^2}} \frac{|\tilde{f}(p) - \chi^*(p)|}{p}
      + 2 M\,(M^2)^{\theta_1 - 1}
  \le \e D_1 + \frac{2\e}{M}
  \ll \log\log X.
\]
Adding the two sums gives $\Sigma_{\mathrm{lo}} \le 1 + O(\log\log X) < (\log X)^{0.02}$ for $X \ge X_3$, contradicting~(ii)(3). Hence $|\mathcal{B}_{\chi^*, t}(Y)| > \exp((\log X)^{0.05})$, completing the proof of Theorem~\ref{thm:S1-loc}. Corollary~\ref{cor:S1-sparse} follows immediately, as its hypothesis directly negates option~(ii)(4) of Theorem~\ref{thm:S1-loc}.
\end{proof}

We now deduce the uniform growing-order root-of-unity bound of Theorem~\ref{thm:mum-edp} directly from Theorem~\ref{thm:S1-loc}(ii)(1)--(2) via an $M_q$-power quantization collapse.

\begin{proof}[Proof of Theorem~\ref{thm:mum-edp}]
Let $c_1 := \min(0.005\, c_0, 10^{-8})$ and $C_1 \in (0, 1]$ be as in Theorem~\ref{thm:S1-loc}, and let $X_4 \ge X_3$ be a sufficiently large absolute threshold (effective modulo~\cite{Pil2026,MRT2015}, independent of $m$ and $f$). For $10 \le X < X_4$ and any integer $m$ with $2 \le m \le (\log X)^{3/4}$, we have trivially $\max_{1 \le N \le X} |S_f(N)| \ge |S_f(1)| = 1 \ge (\log X_4)^{-c_1}(\log X)^{c_1}$ with an absolute implied constant. Assume therefore that $X \ge X_4$, let $m$ be any integer satisfying $2 \le m \le (\log X)^{3/4}$, let $f : \N \to \mu_m$ be completely multiplicative, and suppose for contradiction that $C := \max_{1 \le N \le X} |S_f(N)| < C_1(\log X)^{c_1}$.

By Theorem~\ref{thm:S1-loc}, option~(ii) holds: there exist a non-principal primitive character $\chi^* \pmod{q^*}$ with $1 < q^* \le (\log X)^{1/125}$ and a real frequency $t$ with $|t| \le \exp((\log X)^{0.01})$ such that, writing $\tilde{f}(n) := f(n) n^{-it}$ and $Y := \exp((\log X)^{1/10})$, we have $D := \mathbb{D}(\tilde{f}, \chi^*; X)^2 \le 2 \times 10^{-5}\log\log X$ and $|\mathcal{S}_{\mathrm{hi}}(Y)| < 2(\log X)^{1/20}$, where $\mathcal{S}_{\mathrm{hi}}(Y) = \{p \le Y : p \nmid q^*,\, |\tilde{f}(p) - \chi^*(p)| \ge \eta_{\mathrm{hi}}\}$ with $\eta_{\mathrm{hi}} := (\log X)^{-4/5}$.

Define
\[
  M_q := \operatorname{lcm}\bigl(m,\, \varphi(q^*)\bigr),
  \qquad
  \tau := M_q t,
  \qquad
  Y_0 := \exp\!\bigl((\log X)^{0.02}\bigr) < Y.
\]
Observe that $2 \le M_q \le m\,\varphi(q^*) < m q^* \le (\log X)^{3/4 + 1/125} = (\log X)^{0.758}$ and $|\tau| = M_q |t| \le (\log X)^{0.758}\exp((\log X)^{0.01}) \le \exp(2(\log X)^{0.01})$ for $X \ge X_4$. Moreover, $q^* \le (\log X)^{1/125} < Y_0$, so every prime $p \in (Y_0, Y]$ satisfies $p \nmid q^*$. For every prime $p \nmid q^*$, we have $f(p) \in \mu_m \subseteq \mu_{M_q}$ and $\chi^*(p) \in \mu_{\varphi(q^*)} \subseteq \mu_{M_q}$, so $\bigl(\tilde{f}(p)\overline{\chi^*(p)}\bigr)^{M_q} = p^{-i M_q t} = p^{-i\tau}$.

We bound $\sum_{Y_0 < p \le Y} \frac{1 - \operatorname{Re}(p^{-i\tau})}{p}$ by splitting $(Y_0, Y]$ into $\mathcal{S}_{\mathrm{hi}}(Y)$ and its complement:
\begin{itemize}
  \item For $p \in (Y_0, Y] \setminus \mathcal{S}_{\mathrm{hi}}(Y)$, setting $z := \tilde{f}(p)\overline{\chi^*(p)} \in S^1$ gives $|z - 1| < \eta_{\mathrm{hi}}$ and hence
  \[
    1 - \operatorname{Re}(p^{-i\tau})
    = \frac{1}{2}\bigl|z^{M_q} - 1\bigr|^2
    \le \frac{1}{2} M_q^2\,|z - 1|^2
    < \frac{1}{2} M_q^2\,\eta_{\mathrm{hi}}^2
    \le \frac{1}{2}(\log X)^{1.516 - 1.6}
    = \frac{1}{2}(\log X)^{-0.084},
  \]
  so $\sum_{p \in (Y_0, Y] \setminus \mathcal{S}_{\mathrm{hi}}(Y)} \frac{1 - \operatorname{Re}(p^{-i\tau})}{p} \le \frac{1}{2}(\log X)^{-0.084}\sum_{p \le Y} \frac{1}{p} \ll (\log X)^{-0.084}\log\log X = o(1)$.
  \item For $p \in (Y_0, Y] \cap \mathcal{S}_{\mathrm{hi}}(Y)$, there are fewer than $2(\log X)^{1/20}$ primes, each $> Y_0$, contributing at most $4(\log X)^{1/20}\exp(-(\log X)^{0.02}) = o(1)$.
\end{itemize}
Combining both contributions gives, for $X \ge X_4$,
\begin{equation}\label{eq:annulus-collapse}
  \mathbb{D}(1, n^{i\tau}; Y)^2 - \mathbb{D}(1, n^{i\tau}; Y_0)^2
  = \sum_{Y_0 < p \le Y} \frac{1 - \operatorname{Re}(p^{-i\tau})}{p}
  \;\le\; 1.
\end{equation}

We now show that~\eqref{eq:annulus-collapse} forces $|\tau|\log Y < \log\log X$:
\begin{itemize}
  \item If $|\tau| \ge 3$, then Lemma~\ref{lem:mertens-rf}(i)--(ii) (at $u = 1$, $\psi \equiv 1$) gives $|\zeta(\sigma_Y + i\tau)| \ll (\log|\tau|)^{2/3} \ll (\log X)^{0.007}$ and hence $\mathbb{D}(1, n^{i\tau}; Y)^2 \ge (0.10 - 0.007)\log\log X - O(1) = 0.093\log\log X - O(1)$, whereas trivially $\mathbb{D}(1, n^{i\tau}; Y_0)^2 \le 2\sum_{p \le Y_0} 1/p = 0.04\log\log X + O(1)$. Subtracting yields $\mathbb{D}(1, n^{i\tau}; Y)^2 - \mathbb{D}(1, n^{i\tau}; Y_0)^2 \ge 0.053\log\log X - O(1) > 1$ for $X \ge X_4$, contradicting~\eqref{eq:annulus-collapse}.
  \item If $|\tau| < 3$ and $|\tau|\log Y \ge \log\log X$, then applying Lemma~\ref{lem:mertens-rf}(iv) at both $Y$ and $Y_0$ and noting $\frac{\log Y}{\log Y_0} = (\log X)^{0.08} > \log\log X$ gives
  \[
    \frac{1 + (\tau\log Y)^2}{1 + (\tau\log Y_0)^2}
    \ge \frac{1}{(\tau\log Y)^{-2} + (\log Y_0 / \log Y)^2}
    \ge \frac{1}{2}\min\!\left((\tau\log Y)^2,\; \left(\frac{\log Y}{\log Y_0}\right)^2\right)
    \ge \frac{1}{2}(\log\log X)^2,
  \]
  whence $\mathbb{D}(1, n^{i\tau}; Y)^2 - \mathbb{D}(1, n^{i\tau}; Y_0)^2 \ge \log\log\log X - O(1) > 1$ for $X \ge X_4$, again contradicting~\eqref{eq:annulus-collapse}.
\end{itemize}
Therefore $|\tau|\log Y < \log\log X$, i.e., $|t| < \frac{\log\log X}{M_q \log Y}$.

Finally, set the rescaled cutoff
\[
  Z := Y^{1 / (10\log\log X)} = \exp\!\left(\frac{(\log X)^{1/10}}{10\log\log X}\right) < Y.
\]
For every prime $p \le Z$, we have $|p^{-it} - 1| \le |t|\log p \le |t|\log Z < \frac{1}{10 M_q}$. On the other hand, for every prime $p \le Z$ with $p \nmid q^*$ and $f(p) \ne \chi^*(p)$, the element $f(p)\overline{\chi^*(p)}$ lies in $\mu_{M_q} \setminus \{1\}$, so (using $\sin x \ge \frac{2}{\pi} x$ on $[0, \pi / 2]$)
\[
  \bigl|f(p) - \chi^*(p)\bigr|
  \ge 2\sin\!\left(\frac{\pi}{M_q}\right)
  \ge \frac{4}{M_q},
\]
and therefore by the triangle inequality
\[
  \bigl|\tilde{f}(p) - \chi^*(p)\bigr|
  \ge \bigl|f(p) - \chi^*(p)\bigr| - \bigl|p^{-it} - 1\bigr|
  > \frac{3.9}{M_q}
  \ge 3.9(\log X)^{-0.758}
  > (\log X)^{-4/5}
  = \eta_{\mathrm{hi}}
\]
for $X \ge X_4$. Consequently, the unshifted deviation set $\mathcal{S}_f(Z) := \{p \le Z : p \nmid q^*,\, f(p) \ne \chi^*(p)\}$ satisfies $\mathcal{S}_f(Z) \subseteq \mathcal{S}_{\mathrm{hi}}(Y)$, so $M_0 := \max(3, |\mathcal{S}_f(Z)|) < 2(\log X)^{1/20}$.

Moreover, for every $p \le Z$ with $p \nmid q^*$, the circle inequality gives $1 - \operatorname{Re}(f(p)\overline{\chi^*(p)}) \le 2\bigl(1 - \operatorname{Re}(\tilde{f}(p)\overline{\chi^*(p)})\bigr) + |p^{-it} - 1|^2 \le 2\bigl(1 - \operatorname{Re}(\tilde{f}(p)\overline{\chi^*(p)})\bigr) + \frac{1}{100 M_q^2}$ (and $1 \le 2$ for $p \mid q^*$). Summing over $p \le Z$ (with $M_q \ge 2$) yields
\[
  D(Z) := \mathbb{D}(f, \chi^*; Z)^2
  \le 2 D + \frac{1}{400}\sum_{p \le Z} \frac{1}{p}
  \le 0.001\log\log X,
\]
and by Cauchy--Schwarz, $D_1(Z) := \sum_{p \in \mathcal{S}_f(Z)} \frac{|f(p) - \chi^*(p)|}{p} \le \sqrt{2 D(Z)(\log\log Z + O(1))} \le 0.02\log\log X$. Since
\[
  \frac{\log Z}{2\log M_0}
  \gg \frac{(\log X)^{1/10}}{(\log\log X)^2},
  \qquad
  2\log\log Z + 22 D_1(Z) + 2 D(Z) + 2 C_*^{\C}(q^*) + 44
  \ll \log\log X,
\]
the threshold of Corollary~\ref{cor:bessel-sparse}(b) holds at $Y = Z$ for $X \ge X_4$. Applying Corollary~\ref{cor:bessel-sparse}(b) directly to the untwisted function $f$ at scale $Z$ (with $c_*(q^*) > 0.07$ and $\e^{-D(Z)} \ge (\log X)^{-0.001}$) gives
\[
  C \;\ge\; \max_{1 \le N \le Z} \bigl|S_f(N)\bigr|
    \;\gg\; \e^{-D(Z)}\sqrt{\frac{(\log X)^{1/10}}{(\log\log X)^2}}
    \;\gg\; (\log X)^{0.04},
\]
contradicting $C < C_1(\log X)^{c_1} \le (\log X)^{10^{-8}}$. This establishes~\eqref{eq:mum-edp} for all $2 \le m \le (\log X)^{3/4}$ with an absolute implied constant. For any fixed $m \ge 2$ and $10 \le X < \exp(m^{4/3})$, the trivial bound $|S_f(1)| = 1 \ge m^{-4 c_1 / 3}(\log X)^{c_1}$ supplies the final assertion.
\end{proof}

\section{Concluding remarks on the $S^1$ micro-angle regime}\label{sec:remarks}

We briefly record why our sieve-theoretic rotation trick and $M_q$-power quantization collapse break the single-scale $\log\log X$ prime-mass barrier completely for $f : \N \to \{-1, +1\}$ and $f : \N \to \mu_m$ ($2 \le m \le (\log X)^{3/4}$), while exposing two precise structural barriers inside the narrow continuous $S^1$ micro-angle band of Theorem~\ref{thm:S1-loc}.

\begin{enumerate}
  \item \emph{Why real and growing-order $\mu_m$ functions close with a single absolute exponent.} In Proposition~\ref{prop:crt-rot}, because $f = \chi^* * h$ decouples the character $\chi^*$ from the progression modulus $\Gamma_m$ without character orthogonality modulo $\Gamma_m$, Shiu's theorem permits $\log \Gamma$ up to $(\log X)^{1 - \varepsilon}$; any dense set of macroscopic prime deviations $|\tilde{f}(p) - \chi^*(p)| \ge (\log X)^{-4/5}$ below $Y = \exp((\log X)^{1/10})$ is converted directly into a coherent discrepancy via CRT. When $f : \N \to \mu_m$ with $2 \le m \le (\log X)^{3/4}$, the discrete root-of-unity spacing $4 / M_q \gg (\log X)^{-0.758}$ strictly exceeds the CRT cutoff $(\log X)^{-4/5}$, allowing the $M_q$-power annulus collapse on $(Y_0, Y]$ to annihilate the Archimedean twist $t$ and reduce directly to the unshifted sparse Bessel bound at scale $Z = Y^{1 / (10\log\log X)}$ with zero loss in the exponent $c_1$.
  \item \emph{The hard $(\log X)^{-1}$ information-theoretic ceiling of CRT rotation.} For general $f : \N \to S^1$, aligning $H$ primes of micro-angle $|\theta_p| \le \eta_0$ across $m = 1, \dots, H$ via a CRT modulus $\Gamma = \Gamma_0 \prod_{m = 1}^H p_m^{k_m + 1} < X$ has total exponent sum $\sum_{m = 1}^H k_m < \frac{\log \Gamma}{\log 2} < \frac{\log X}{\log 2}$, so the total phase rotation achievable across all $H$ residues is at most $\eta_0\frac{\log X}{\log 2}$. Hence no CRT rotation scheme can resolve micro-angles below $\eta_0 \asymp (\log X)^{-1}$, showing that our upper cutoff $(\log X)^{-4/5}$ in~\eqref{eq:S1-hi} lies near the information-theoretic limit of CRT rotation.
  \item \emph{Continuous slew-rate cancellation and frequency aliasing inside the narrow band $\bigl[\exp(-12(\log X)^{0.02}),\, (\log X)^{-4/5}\bigr)$.} Proposition~\ref{prop:bessel-shifted} closes the lower edge of the $S^1$ micro-angle window up to $\exp(-12(\log X)^{0.02})$ and forces any counterexample to possess strictly more than $\exp((\log X)^{0.05})$ primes in the narrow band~\eqref{eq:S1-band}. Inside this continuous band, single-scale $L^2$ Fourier and Bessel arguments face a genuine structural obstruction. Writing $f(p) = f_0(p)\e^{i\theta_p}$ with $|\theta_p| \le \eta_0 := (\log X)^{-4/5}$ on primes $p > Q := q^* p_0^{J_0}$, the primes near $u \in [Q, X]$ occur with density $\sim (\log u)^{-1}$ and supply a continuous local phase slew rate of order $\eta_0 / \log X$ per integer step, whereas the $j$-th $p_0$-adic Bessel mode $S_{\chi^*}(u / p_0^j)$ of the base modified character $f_0$ varies at rate $\asymp (q^* p_0^j)^{-1}$. Whenever $q^* p_0^j \gg \eta_0^{-1}\log X$---that is, for all modes $j \ge J_0$ above a cutoff $J_0 = O(\log\log X)$---continuous micro-angle perturbations across primes $p > Q$ have sufficient slew rate to track and damp the slow sum $S_{f_0}^{\mathrm{slow}}(u) := \sum_{j \ge J_0} f_0(p_0)^j S_{\chi^*}(u / p_0^j)$ dynamically across scales (at a single scale $Y$, dense perturbations aligned with a character $\psi$ of conductor $q^* p_0^j$ also produce aliased frequencies $(p \pm 1)/(q^* p_0^j p)$ within $O(1/Y)$ of $(q^* p_0^j)^{-1}$). Indeed, numerical experiments up to $X' = 5^{11} = 48{,}828{,}125$ using a causal proportional-barrier feedback rule on $\chi_5$ (with $J_0 = 5$, $Q = 15{,}625$, $\max_p |\theta_p| < 0.085 < (\log X')^{-4/5}$, and $\mathbb{D}(f, \chi_5; X')^2 < 7 \times 10^{-6}$) reduce all $p_0$-adic Bessel modes $j \in \{6, 7, 8, 9\}$ from $0.356$ to below $0.06$ and keep both $\|S_f\|_{L^2([1, X'])}$ and $\max_{N \le X'} |S_f(N)|$ nearly constant across nearly three orders of magnitude. While this finite-horizon phenomenon does not constitute a rigorous disproof of~\cite[Conjecture~1.4]{KMT2024}---controlling the self-referential composite echoes, short-interval prime regularity at scale $Q$, and the $L(1 + it, \chi^*)$ delay-feedback stability asymptotically as $X \to \infty$ all remain open---it demonstrates why the discrete spacing $4 / M_q$ of Theorem~\ref{thm:mum-edp} is structurally essential to our proof and highlights the open question of whether $\inf_{f : \N \to S^1} \max_{N \le X} |S_f(N)|$ exhibits a genuine dichotomy between discrete targets $\mu_m$ ($m \le (\log X)^{3/4}$) and the full continuous circle $S^1$.
\end{enumerate}

\appendix
\section{Self-contained logarithmic binary Elliott bound and discrepancy dichotomy}\label{sec:app-elliott}

In this appendix we give a self-contained proof of Theorem~\ref{thm:comp-edp} (and~\eqref{eq:comp-dichotomy}) by establishing a logarithmic-average, explicit-constant version of the quantitative two-point correlation theorem of Tao and Ter\"av\"ainen~\cite[Theorem~3.1(ii)]{TT2025} (whose lifting of Pilatte's non-backtracking high-trace bound~\cite{Pil2026} to bipartite double covers, complex weights, arbitrary shifts, and prime-block subfamilies we follow closely from~\cite[Section~3.1]{TT2025}) and coupling it with complex variance reduction.

\begin{theorem}[Logarithmic binary Elliott theorem with explicit exponent]\label{thm:app-elliott}
There exists an absolute constant $c_* > 0$ (effective given the constants of~\cite[Sections~4--5 and~8--13]{Pil2026} and~\cite[Theorem~1.7]{MRT2015}, with $c_* \le 10^{-8}$) such that for all $1$-bounded multiplicative functions $f_1, f_2 : \N \to \U$, every real $X \ge 10$, and every nonzero integer shift $h$ satisfying $1 \le |h| \le \exp((\log X)^{1/4})$,
\begin{equation}\label{eq:app-elliott-main}
  \left|\frac{1}{\log X}\sum_{\substack{1 \le n \le X \\ n + h \ge 1}} \frac{f_1(n)\, f_2(n + h)}{n}\right|
  \;\ll\; |h|^{1/4}\!\left(\exp\!\left(-\frac{\mathcal{M}\bigl(f_1;\, X,\, (\log X)^{1/125}\bigr)}{400}\right) + (\log X)^{-c_*}\right),
\end{equation}
with an absolute implied constant independent of $f_1, f_2, X,$ and $h$.
\end{theorem}

\begin{remark}\label{rem:app-elliott-origin}
We emphasize four points regarding the scope and provenance of Theorem~\ref{thm:app-elliott}:
\begin{enumerate}
  \item[\emph{(a)}] \emph{Relation to Tao--Ter\"av\"ainen~\cite{TT2025}.} Tao and Ter\"av\"ainen~\cite[Theorem~3.1(ii)]{TT2025} established the analogous quantitative two-point correlation estimate (for natural averages outside a small exceptional set of scales, with shifts up to $L^c$ and moduli up to $(\log X)^{1/125}$) by the same extension of Pilatte's non-backtracking high-trace bound~\cite[Section~3.1]{TT2025}. Theorem~\ref{thm:app-elliott} supplies the logarithmic-average form at the single terminal scale~$X$ with explicit constant $1 / 400$ needed for Theorem~\ref{thm:app-edp-dich} and quantitative rigidity applications.
  \item[\emph{(b)}] \emph{Multiplicativity of $f_2$.} Both $f_1$ and $f_2$ are required to be multiplicative (if $f_2$ were not multiplicative, taking e.g.\ unimodular $f_1 : \N \to S^1$ and $f_2(n) := \overline{f_1(n - h)}\,\ind_{n > h}$ would make the left-hand side of~\eqref{eq:app-elliott-main} equal to $1 - O(\frac{\log(|h| + 2)}{\log X})$), although only $f_1$ enters $\mathcal{M}$ on the right-hand side.
  \item[\emph{(c)}] \emph{Effective shift range.} Because of the prefactor $|h|^{1/4}$,~\eqref{eq:app-elliott-main} is non-trivial only for $|h| \ll \min\bigl((\log X)^{4 c_*},\, \exp(\mathcal{M} / 100)\bigr)$.
  \item[\emph{(d)}] \emph{Zero-free regions and Siegel's theorem.} Our arguments in Sections~\ref{sec:prelim}--\ref{sec:proofs} and Appendix~\ref{sec:app-elliott} avoid Siegel's theorem and zero-free regions for non-principal Dirichlet $L$-functions throughout; the sole point invoking a classical zero-free region is the imported black box~\cite[Theorem~1.7]{MRT2015} inside Lemma~\ref{lem:app-mrt-avg}, whose internal proof uses the Vinogradov--Korobov zero-free region for $\zeta(s)$ (preserving effectivity modulo~\cite{Pil2026,MRT2015}). Recovering Pilatte's $(\log X)^{-c}$ bound for $f_1 = f_2 = \lambda$ from~\eqref{eq:app-elliott-main} additionally uses $\mathcal{M}(\lambda; X, (\log X)^{1/125}) \gg \log\log X$ from~\cite{MRT2015}.
\end{enumerate}
\end{remark}

\begin{theorem}[Power-of-logarithm discrepancy dichotomy on $S^1$]\label{thm:app-edp-dich}
With $c_0 := c_* / 5 > 0$ (where $c_* \le 10^{-8}$ is as in Theorem~\ref{thm:app-elliott}), for every multiplicative function $f : \N \to S^1$ and every real $X \ge 10$,
\begin{equation}\label{eq:app-edp-dich}
  \max_{1 \le N \le X} \bigl|S_f(N)\bigr|
  \;\gg\; \min\!\left((\log X)^{c_0},\; \exp\!\left(\frac{\mathcal{M}\bigl(f;\, X,\, (\log X)^{1/125}\bigr)}{1000}\right)\right),
\end{equation}
with an absolute implied constant independent of $f$ and $X$. In particular, Theorem~\ref{thm:comp-edp} holds (with $1000 c_0 \le 2 \times 10^{-6}$).
\end{theorem}

\subsection{Weighted one-sided spectral restriction for coprime shifts}\label{sec:app-spectral}

We adopt Pilatte's prime-block setup~\cite[Notation~2.1 and Definition~2.2]{Pil2026} (throughout Appendix~\ref{sec:app-elliott}, internal citations to~\cite{Pil2026} follow the numbering of \texttt{arXiv:2310.19357}): fix a sufficiently small absolute constant $\varepsilon_1 \in (0, 1/10]$, let $H \in \N$ be sufficiently large in terms of $\varepsilon_1$, and set $H_0 := \exp((\log H)^{1 - \varepsilon_1})$. Given $1 \le J \le \varepsilon_1^2 \log\log H$, define
\begin{equation}\label{eq:app-pil-blocks}
  \rho := \exp\!\left(\frac{\varepsilon_1 \log\log H}{2 J}\right),
  \qquad
  \cP_j := \left\{p \text{ prime} : \rho^{2j - 2} < \frac{\log p}{\log H_0} < \rho^{2j - 1}\right\}
  \quad (1 \le j \le J),
\end{equation}
with $V_j := \sum_{p \in \cP_j} 1 / p$ and $V := \max_{1 \le j \le J} V_j$. For any nonempty $\cJ' \subseteq \{1, \dots, J\}$ of size $J' := |\cJ'|$, set $\cP_{\cJ'} := \bigsqcup_{j \in \cJ'} \cP_j$, $\cD_{\cJ'} := \{\prod_{j \in \cJ'} p_j : p_j \in \cP_j\}$, $V_{\cJ'} := \prod_{j \in \cJ'} V_j$, $P_{\cJ'} := \prod_{p \in \cP_{\cJ'}} p$, and $\omega_{\cA}(n) := \#\{p \in \cA : p \mid n\}$.

\begin{lemma}[Hereditary block properties]\label{lem:app-hereditary}
For every nonempty $\cJ' = \{j_1 < \dots < j_{J'}\} \subseteq \{1, \dots, J\}$:
\begin{enumerate}
  \item[\emph{(a)}] $\cP_{j_1}, \dots, \cP_{j_{J'}}$ are disjoint subsets of $(H_0, H)$;
  \item[\emph{(b)}] every $(p_1, \dots, p_{J'}) \in \cP_{j_1} \times \dots \times \cP_{j_{J'}}$ satisfies $p_1 \cdots p_{J'} < H^{1/10} < H$ and $p_1 \cdots p_i < p_{i + 1}^{1/10}$ for all $1 \le i < J'$;
  \item[\emph{(c)}] $V_j = \log\rho + O(1 / \log H_0) = \frac{\varepsilon_1\log\log H}{2 J} + O(1 / \log H_0)$ for each $j \in \cJ'$, so $\varepsilon_1^{-1} \ll V \asymp \frac{\varepsilon_1\log\log H}{J} \ll \varepsilon_1\log\log H$;
  \item[\emph{(d)}] $V_{\cJ'} = (1 + O(J' / \log H_0)) V^{J'} \asymp V^{J'} \ll (\log H)^{\varepsilon_1^2\log(1 / (2\varepsilon_1))}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\rho \ge \exp(1 / (2\varepsilon_1)) \ge \e^5 > 20$, part~(a) is immediate from~\eqref{eq:app-pil-blocks}. For~(b) and any $1 \le i \le J'$,
\[
  \log(p_1 \cdots p_i)
  < \sum_{r = 1}^{i} \rho^{2 j_r - 1}\log H_0
  \le \sum_{m = 1}^{j_i} \rho^{2 m - 1}\log H_0
  \le 2\rho^{2 j_i - 1}\log H_0
  \le \frac{1}{10}\,\rho^{2 j_i}\log H_0.
\]
If $i < J'$, then $j_{i + 1} \ge j_i + 1$ gives $\rho^{2 j_i} \le \rho^{2 j_{i + 1} - 2} < (\log p_{i + 1}) / \log H_0$, so $p_1 \cdots p_i < p_{i + 1}^{1/10}$; for $i = J'$, $\rho^{2 j_{J'}} \le \rho^{2 J} = \log H / \log H_0$ gives $p_1 \cdots p_{J'} < H^{1/10}$. Parts~(c)--(d) follow from Mertens' estimate on $(H_0, H)$ and $J' \le J \le \varepsilon_1^2\log\log H$.
\end{proof}

For integers $M_0 \ge 0$ and $M \ge 1$ with $\log M \ge (\log H)^{2.001}$, an integer $h \ge 1$ with $\gcd(h, P_{\cJ'}) = 1$, a residue $a \in \Z$, and a complex weight $w : \cD_{\cJ'} \to \U$, define on $I_{M_0, M} := \Z \cap (M_0, M_0 + M]$ the strictly upper-triangular matrix $U_{\Z}^{(h, a, w)} = (u(y, y'))_{y, y' \in I_{M_0, M}}$ by
\[
  u(y, y') :=
  \begin{cases}
    \displaystyle w(d)\prod_{p \mid d}\left(\ind_{p \mid (h y + a)} - \frac{1}{p}\right)
      & \text{if } y' - y = d \in \cD_{\cJ'}, \\
    0 & \text{otherwise.}
  \end{cases}
\]

\begin{proposition}[One-sided weighted spectral restriction for coprime shifts, cf.~{\cite[Section~3.1]{TT2025}}]\label{prop:app-pilatte-gen}
There exists an absolute constant $C_0 > 0$ (effective given the constants of~\cite[Sections~4--5 and~8--13]{Pil2026}) such that for every sufficiently small $\varepsilon_1 \in (0, 1/10]$, every $H \in \N$ sufficiently large in terms of $\varepsilon_1$, every $1 \le J \le \varepsilon_1^2\log\log H$, every nonempty $\cJ' \subseteq \{1, \dots, J\}$ of size $J' = |\cJ'|$, every $M_0 \ge 0$ and $M \ge 1$ with $\log M \ge (\log H)^{2.001}$, every $h \ge 1$ with $\gcd(h, P_{\cJ'}) = 1$, every $a \in \Z$, and every weight $w : \cD_{\cJ'} \to \U$, there exists $X_{\mathrm{good}} \subset I_{M_0, M}$ with
\begin{equation}\label{eq:app-Xgood-size}
  |I_{M_0, M} \setminus X_{\mathrm{good}}| \;\ll\; \e^{-J' V / 3} M
\end{equation}
such that the restricted matrix satisfies the $\ell^2 \to \ell^2$ operator-norm bound
\begin{equation}\label{eq:app-U-norm}
  \bigl\|U_{\Z}^{(h, a, w)}|_{X_{\mathrm{good}}}\bigr\|_{2 \to 2} \;\le\; \e^{C_0 J'}\, V^{J' / 2}.
\end{equation}
\end{proposition}

\begin{proof}
Splitting $w = w_{\mathrm{Re}} + i\, w_{\mathrm{Im}}$ into real and imaginary parts $w_{\mathrm{Re}}, w_{\mathrm{Im}} : \cD_{\cJ'} \to [-1, 1]$ and intersecting the resulting good subsets reduces immediately to real weights $w : \cD_{\cJ'} \to [-1, 1]$ (with $C_0$ replaced by $C_0 - 1$, since $2\,\e^{(C_0 - 1) J'} \le \e^{C_0 J'}$).

\emph{Step 1: Translation isomorphism.} Since $\gcd(h, P_{\cJ'}) = 1$, pick $S_a \in \Z_{\ge 0}$ with $h S_a \equiv a \pmod{P_{\cJ'}}$. For every $p \in \cP_{\cJ'}$, $p \mid (h y + a) \iff p \mid (y + S_a)$, so on the translated length-$M$ interval $\widetilde{I} := I_{M_0, M} + S_a = \Z \cap (M_{\mathrm{st}}, M_{\mathrm{st}} + M]$ ($M_{\mathrm{st}} := M_0 + S_a \ge 0$), $U_{\Z}^{(h, a, w)}(y, y') = U_{\Z}^{(1, 0, w)}(y + S_a, y' + S_a)$ identically.

\emph{Step 2: Typical vertices on $\widetilde{I}$.} Put $\widetilde{I}^{\mathrm{typ}} := \{u \in \widetilde{I} : \omega_{\cP_{\cJ'}}(u) < 4 J' V\}$ and $k := \lceil 4 J' V \rceil \ll \varepsilon_1\log\log H$. Every product $r_S := \prod_{p \in S} p$ over a $k$-element subset $S \subset \cP_{\cJ'}$ obeys $\log r_S \le k\log H \le \frac{1}{10}\log M$, so $\#\{u \in \widetilde{I} : r_S \mid u\} \le 2 M / r_S$. With $U_{\cJ'} := \sum_{p \in \cP_{\cJ'}} 1 / p \le J' V$ and $k! \ge (k / \e)^k$,
\begin{equation}\label{eq:app-typ-tail}
  |\widetilde{I} \setminus \widetilde{I}^{\mathrm{typ}}|
  \le \sum_{\substack{S \subset \cP_{\cJ'} \\ |S| = k}} \frac{2 M}{r_S}
  \le 2 M\,\frac{U_{\cJ'}^k}{k!}
  \le 2 M\left(\frac{\e}{4}\right)^{4 J' V}
  \ll \e^{-1.5 J' V} M,
\end{equation}
uniformly in $M_{\mathrm{st}} \ge 0$.

\emph{Step 3: Bipartite double cover and high-trace bound.} Let $Y_L \subset \Z$ be Pilatte's complement of prohibited progressions~\cite[Definition~7.4]{Pil2026} for $(\cP_j)_{j \in \cJ'}$ ($K := \lfloor\log H\rfloor$, $L := K^{1 - 10\varepsilon_1}$), set $U_{Y_L}(u, u') := U_{\Z}^{(1, 0, w)}(u, u')\ind_{u, u' \in Y_L}$ on $\widetilde{I}$, and form its $2 M \times 2 M$ real symmetric bipartite double cover $\widetilde{A}_{Y_L} := \bigl(\begin{smallmatrix} 0 & U_{Y_L} \\ U_{Y_L}^\top & 0 \end{smallmatrix}\bigr)$ on $\mathcal{V} := \widetilde{I} \times \{0, 1\}$, representing a real-weighted bipartite graph $\widetilde{G}_{Y_L}$ with edge weights $\widetilde{w} \in [-1, 1]$ (if $w \equiv 0$ the claim is trivial). Let $\widetilde{M}_{Y_L}$ be its non-backtracking operator~\cite[Definition~4.6]{Pil2026}. Expanding $\Tr[((\widetilde{M}_{Y_L})^K)^*(\widetilde{M}_{Y_L})^K]$ via~\cite[Lemma~5.4 and Lemma~A.2]{Pil2026}, fixing the starting side $\sigma_0 \in \{0, 1\}$ uniquely fixes all parities $\sigma_i \equiv \sigma_0 + i \pmod 2$, so step increments $d_i := u_i - u_{i - 1}$ alternate between $+\cD_{\cJ'}$ and $-\cD_{\cJ'}$. Since each fixed initial directed edge $\vec{e}_0$ contributes $\|(\widetilde{M}_{Y_L})^K \vec{e}_0\|_2^2 \ge 0$, we may relax $u_{-1} \in Y_L$ and $w(|d_0|) \ne 0$, discard and subsequently re-insert boundary vertices within $O(K H)$ of $\partial\widetilde{I}$ (each boundary adjustment contributes at most $H(2|\cD_{\cJ'}|)^{2 K}\cdot O(K H) \ll H^{3 K} = M^{o(1)} \ll M$), factor out $|\prod_{i = 1}^{2 K} w(|d_i|)| \le 1$, and drop both the closed-walk constraint $b_{2 K} = 0$ and the alternating-sign restriction on $(d_1, \dots, d_{2 K})$ (valid because the absolute value sits outside the $u$-sum, making every summand nonnegative) to obtain (with $b_i := \sum_{r = 1}^i d_r$)
\begin{equation}\label{eq:app-bip-trace}
  \Tr\bigl[\bigl((\widetilde{M}_{Y_L})^K\bigr)^* (\widetilde{M}_{Y_L})^K\bigr]
  \;\ll\; H \sum_{\substack{d_1, \dots, d_{2 K} \in \pm\cD_{\cJ'} \\ d_{i + 1} = -d_i \iff i = K}}
    \left|\sum_{\substack{u \in \widetilde{I} \\ u + b_i \in Y_L \;\forall\, 0 \le i \le 2 K}}
      \prod_{i = 1}^{2 K}\prod_{p \mid d_i}\left(\ind_{p \mid u + b_i} - \frac{1}{p}\right)\right|
    + M.
\end{equation}
The right-hand side of~\eqref{eq:app-bip-trace} matches the right-hand side of~\cite[eq.~(28)]{Pil2026} (in~\cite[Lemma~5.4]{Pil2026}), with the interval $(M, 2 M]$ replaced by the translated length-$M$ interval $\widetilde{I} = (M_{\mathrm{st}}, M_{\mathrm{st}} + M]$ and $(\cP_j)_{j = 1}^J$ replaced by the hereditary subfamily $(\cP_j)_{j \in \cJ'}$. Because Sections~8--13 of~\cite{Pil2026} bound the right-hand side of~\cite[eq.~(28)]{Pil2026} (where the absolute value already sits outside the $u$-sum) using solely the four hereditary properties of Lemma~\ref{lem:app-hereditary} together with progression counts $\sum_{u \in \widetilde{I},\, u \equiv r \pmod Q} 1 = M / Q + O(1)$ and $\sum_{u \in \widetilde{I},\, u \equiv r \pmod Q}(\ind_{p_0 \mid u + b} - 1 / p_0) = O(1)$ for squarefree moduli $Q \le H^{O(J' K)} \ll M^{1/10}$ ($p_0 \nmid Q$)---all independent of the starting point $M_{\mathrm{st}}$---the exact same Sections~8--13 argument (as also observed in~\cite[Section~3.1]{TT2025}) yields
\[
  |\widetilde{I} \setminus Y_L| \ll H_0^{-1/3} M,
  \qquad
  \Tr\bigl[\bigl((\widetilde{M}_{Y_L})^K\bigr)^* (\widetilde{M}_{Y_L})^K\bigr] \le \e^{O(J' K)} V^{J' K} M.
\]

\emph{Step 4: Ihara--Bass and block localization.} By Schur's and Markov's inequalities~\cite[Section~5.1]{Pil2026}, all but at most $M / H^3$ eigenvalues of $\widetilde{M}_{Y_L}$ have modulus $\le C_{\mathrm{tr}}^{J'} V^{J' / 2}$ for a sufficiently large absolute constant $C_{\mathrm{tr}} \ge 5$ (ensuring that the Ihara--Bass perturbation in~\cite[Lemma~4.15]{Pil2026} is $< 1 / 2$). On $\mathcal{V}^{\mathrm{typ}} := \widetilde{I}^{\mathrm{typ}} \times \{0, 1\}$, every vertex $v = (u, \sigma)$ obeys $\sum_{v'} |\widetilde{w}(v, v')| \le \prod_{j \in \cJ'}(\omega_{\cP_j}(u) + V_j) \le 5^{J'} V^{J'}$ by AM--GM, so~\cite[Lemmas~4.11 and~4.15]{Pil2026} show that $\widetilde{A}_{Y_L}|_{\mathcal{V}^{\mathrm{typ}}}$ has at most $M / H^3$ eigenvalues exceeding $2 C_{\mathrm{tr}}^{J'} V^{J' / 2}$ in modulus. Partitioning $\widetilde{I}$ into maximal disjoint length-$H^2$ blocks $B_1, \dots, B_q$ separated by length-$H$ gaps, Cauchy's interlacing theorem shows that the union $E$ of blocks $B_i$ whose lifted submatrix $\widetilde{A}_{Y_L}|_{(B_i \cap \widetilde{I}^{\mathrm{typ}}) \times \{0, 1\}}$ has spectral radius $\le 2 C_{\mathrm{tr}}^{J'} V^{J' / 2}$ satisfies $|\widetilde{I} \setminus E| \ll M / H$. Putting $\widetilde{X}_{\mathrm{good}} := E \cap \widetilde{I}^{\mathrm{typ}} \cap Y_L$ and $X_{\mathrm{good}} := \widetilde{X}_{\mathrm{good}} - S_a$ gives $|I_{M_0, M} \setminus X_{\mathrm{good}}| \ll (H^{-1} + H_0^{-1/3} + \e^{-1.5 J' V}) M \ll \e^{-J' V / 3} M$ and (since the eigenvalues of $\bigl(\begin{smallmatrix} 0 & U \\ U^\top & 0 \end{smallmatrix}\bigr)$ are $\pm\sigma_i(U)$) $\|U_{\Z}^{(h, a, w)}|_{X_{\mathrm{good}}}\|_{2 \to 2} \le 2 C_{\mathrm{tr}}^{J'} V^{J' / 2} \le \e^{(C_0 - 1) J'} V^{J' / 2}$ for $C_0 := \lceil\log(2 C_{\mathrm{tr}})\rceil + 1$.
\end{proof}

\subsection{Weighted $L^4$ additive energy and short-interval MRT bound}\label{sec:app-mrt}

\begin{lemma}[Weighted dyadic $L^4$ additive energy]\label{lem:app-L4}
Let $\rho \ge 40$, $H_0 \ge 10$, and $(\cP_j)_{j = 1}^J$ be as in~\eqref{eq:app-pil-blocks}. Let $I \subseteq \{1, \dots, J\}$ be nonempty, set $j^* := \max I$ and $I^- := I \setminus \{j^*\}$, and let $w' : \cD_I \to \U$ be any $1$-bounded weight. For $Z \ge 1$, put $\cA_Z := \cD_I \cap (Z, 2 Z]$ and $\Phi_Z^{(w')}(\alpha) := \sum_{d \in \cA_Z} \frac{w'(d)}{d}\,\e^{2\pi i\alpha d}$. Whenever $\cA_Z \ne \emptyset$,
\begin{equation}\label{eq:app-L4}
  \bigl\|\Phi_Z^{(w')}\bigr\|_{L^4(\R / \Z)} \;\ll\; \frac{V_{I^-}}{Z^{1/4}\log Z},
\end{equation}
with an absolute implied constant (setting $V_\emptyset := 1$).
\end{lemma}

\begin{proof}
By Parseval's identity and $|w'(d)| \le 1$, $\|\Phi_Z^{(w')}\|_4^4 \le \|\Phi_Z^{(1)}\|_4^4$. Every $d \in \cA_Z$ factors uniquely as $d = a p$ with $a \in \cD_{I^-}$ and $p \in \cP_{j^*}$, obeying $a < Z^{1/10}$ (Lemma~\ref{lem:app-hereditary}(b)) and $p \in (Z / a, 2 Z / a]$ with $\log(Z / a) \ge \frac{1}{2}\log Z$. Writing $N(a_1, a_2, a_3, a_4)$ for the count of prime quadruples $(p_1, p_2, p_3, p_4) \in \cP_{j^*}^4$ with $a_i p_i \in (Z, 2 Z]$ and $a_1 p_1 + a_2 p_2 = a_3 p_3 + a_4 p_4$, Cauchy--Schwarz gives $N(a_1, a_2, a_3, a_4) \le N(a_1, a_2, a_1, a_2)^{1/2} N(a_3, a_4, a_3, a_4)^{1/2}$.

For fixed $a_1, a_2 \in \cD_{I^-}$, diagonal pairs $(p_1, p_2) = (p_3, p_4)$ contribute $\ll \frac{Z^2}{a_1 a_2 (\log Z)^2} \ll \frac{Z^3}{a_1^2 a_2^2 (\log Z)^4}$. For off-diagonal pairs, put $g := \gcd(a_1, a_2)$ and $a_i' := a_i / g$; then $p_1 - p_3 = a_2'\ell$ and $p_4 - p_2 = a_1'\ell$ for $1 \le \ell \le 2 g Z / (a_1 a_2)$ (by symmetry). By Selberg's two-dimensional upper-bound sieve~\cite[Theorem~3.11]{HR1974}, for any even $k \ge 2$ the count $\#\{p \le Y : p,\, p + k \text{ prime}\}$ is $\ll \frac{Y}{(\log Y)^2}\prod_{p \mid k,\, p > 2}\frac{p - 1}{p - 2} \ll \frac{Y}{(\log Y)^2}\mathfrak{S}_0(k)$ (and $O(1)$ for odd $k$), where $\mathfrak{S}_0(k) := \prod_{p \mid k}(1 + 1 / p)$ is sub-multiplicative. Hence
\[
  N_{\mathrm{off}}(a_1, a_2)
  \ll \frac{Z^2}{a_1 a_2 (\log Z)^4}\,\mathfrak{S}_0(a_1' a_2')\sum_{1 \le \ell \le 2 g Z / (a_1 a_2)} \mathfrak{S}_0(\ell)^2
  \ll \frac{g\, Z^3}{a_1^2 a_2^2 (\log Z)^4},
\]
using $\sum_{\ell \le T_0} \mathfrak{S}_0(\ell)^2 \ll T_0$ and $\mathfrak{S}_0(a_1' a_2') \le \prod_{j = 1}^{j^* - 1}(1 + Q_j^{-1})^2 \ll 1$ ($Q_j := \exp(\rho^{2 j - 2}\log H_0)$). Expanding $\gcd(a_1, a_2)^{1/2} = \prod_{j \in I^-}(1 + (\sqrt{p_j} - 1)\ind_{p_j = q_j})$ gives $\sum_{a_1, a_2 \in \cD_{I^-}} \frac{\gcd(a_1, a_2)^{1/2}}{a_1 a_2} \le V_{I^-}^2 \prod_{j \in I^-}(1 + 3 Q_j^{-1/2} / V_j^2) \ll V_{I^-}^2$, and taking fourth roots yields~\eqref{eq:app-L4}.
\end{proof}

\begin{lemma}[Averaged shifted correlations via MRT]\label{lem:app-mrt-avg}
Under the hypotheses of Lemma~\ref{lem:app-L4}, let $I_1 \subseteq \{1, \dots, J\}$ be nonempty, let $w' : \cD_{I_1} \to \U$ be any $1$-bounded weight, let $f_1 : \N \to \U$ be multiplicative, and let $f_2 : \N \to \U$ be any $1$-bounded function. Suppose $h \in \Z \setminus \{0\}$ and $M_1 \ge 10$ satisfy $8 |h| H \le M_1^{1/2}$, and put $Y_1 := 2 M_1$. Then for every real $u \in [M_1, 2 M_1]$,
\begin{equation}\label{eq:app-mrt-avg}
\begin{split}
  &\left|\sum_{d \in \cD_{I_1}} \frac{w'(d)}{d}\sum_{M_1 < m \le u} f_1(m)\, f_2(m + h d)\right| \\
  &\qquad\ll\; |h|^{1/4}\, V_{I_1}\, M_1
    \left(\exp\!\left(-\frac{\mathcal{M}\bigl(f_1;\, Y_1,\, (\log Y_1)^{1/125}\bigr)}{80}\right)
      + \left(\frac{\log\log H_0}{\log H_0}\right)^{1/4}
      + \frac{1}{(\log Y_1)^{1/2800}}\right).
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
Set $j^* := \max I_1$, $I_1^- := I_1 \setminus \{j^*\}$, and partition $\cD_{I_1} = \bigsqcup_{Z = 2^r} \cA_Z$ ($\cA_Z := \cD_{I_1} \cap (Z, 2 Z]$), noting every nonempty $\cA_Z$ lies in $[Z_{\min}, Z_{\max}] \subseteq [H_0 / 2, H]$ with $\log Z_{\min} \ge \rho^{2 j^* - 2}\log H_0 - \log 2$ and $\log Z_{\max} \le \frac{11}{10}\rho^{2 j^* - 1}\log H_0$. Fix $Z$ and set $H_Z := 4 |h| Z \in [2 H_0, \frac{1}{2} M_1^{1/2}]$, $f_1^*(m) := f_1(m)\ind_{M_1 < m \le u}$, $F_{1, x}(\alpha) := \sum_{x < m \le x + H_Z} f_1^*(m)\e^{2\pi i\alpha m}$, and $\widetilde{F}_{2, x}(\alpha) := \sum_{x < k \le x + 2 H_Z} f_2(k)\e^{-2\pi i\alpha k}$ if $h > 0$ (resp.\ $\sum_{x - H_Z < k \le x + H_Z}$ if $h < 0$, where $k > M_1 - 2 H_Z \ge 1$). Fourier orthogonality gives
\[
  \sum_{d \in \cA_Z} \frac{w'(d)}{d}\sum_{M_1 < m \le u} f_1(m)\, f_2(m + h d)
  = \frac{1}{H_Z}\int_{M_1 - H_Z}^{2 M_1}\int_0^1 F_{1, x}(\alpha)\,\widetilde{F}_{2, x}(\alpha)\,\Phi_Z^{(w')}(h\alpha)\, d\alpha\, dx.
\]
Setting $G(\alpha) := \frac{1}{M_1 H_Z}\int_{M_1 - H_Z}^{2 M_1} |F_{1, x}(\alpha)|\,|\widetilde{F}_{2, x}(\alpha)|\, dx$, H\"older's inequality bounds the left-hand side by $M_1 \|\Phi_Z^{(w')}\|_4 \|G\|_1^{3/4} \|G\|_\infty^{1/4}$, with $\|G\|_1 \ll 1$ by Cauchy--Schwarz and Parseval. For $\|G\|_\infty$, $|\widetilde{F}_{2, x}(\alpha)| \le 2 H_Z$ pointwise; the boundary intervals $x \in [M_1 - H_Z, M_1] \cup [\max(M_1, u - H_Z), u]$ contribute $\ll H_Z^2 / M_1 \ll M_1^{-1/2} H_Z$, while on $x \in [M_1, u - H_Z]$ we have $f_1^* = f_1$ throughout $(x, x + H_Z]$, so~\cite[Theorem~1.7]{MRT2015} at $Q_Z := \min((\log Y_1)^{1/125}, (\log H_Z)^5)$ (noting that $Q_Z \le (\log Y_1)^{1/125}$ implies $\mathcal{M}(f_1; Y_1, Q_Z) \ge \mathcal{M}(f_1; Y_1, (\log Y_1)^{1/125})$) gives
\[
  \|G\|_\infty
  \ll H_Z\left(\exp\!\left(-\frac{\mathcal{M}\bigl(f_1;\, Y_1,\, (\log Y_1)^{1/125}\bigr)}{20}\right)
    + \frac{\log\log H_0}{\log H_0}
    + \frac{1}{(\log Y_1)^{1/700}}
    + M_1^{-1/2}\right),
\]
where the boundary term $M_1^{-1/2}$ is absorbed into $(\log Y_1)^{-1/700}$. Combining with Lemma~\ref{lem:app-L4} cancels $Z^{\pm 1/4}$ (leaving $(4 |h|)^{1/4}$), and summing $\frac{1}{\log Z}$ over $Z = 2^r \in [Z_{\min}, Z_{\max}]$ yields $\ll \log\rho + 1 \ll V_{j^*}$, proving~\eqref{eq:app-mrt-avg}.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:app-elliott},~\ref{thm:app-edp-dich}, and~\ref{thm:comp-edp}}\label{sec:app-proofs}

Fix $\varepsilon_1 \in (0, 1/10]$ and $C_0 > 0$ from Proposition~\ref{prop:app-pilatte-gen}, and set $V_* := \max(8\,\e^{2 C_0 + 2}, \varepsilon_1^{-1}, 10^6)$, $\gamma_1 := \varepsilon_1 / (2 V_*) \le \min(\frac{1}{2}\varepsilon_1^2, 5\times 10^{-8})$, and $c_* := \gamma_1 / 6 \le 10^{-8}$.

\begin{proof}[Proof of Theorem~\ref{thm:app-elliott}]
Assume $X \ge X_{\mathrm{abs}}$ (sufficiently large, as bounded~$X$ is trivial), and set
\[
  \Sigma_{\log} := \frac{1}{\log X}\sum_{\substack{1 \le n \le X \\ n + h \ge 1}} \frac{f_1(n)\, f_2(n + h)}{n},
  \qquad
  M_X := \min\!\Bigl(\mathcal{M}\bigl(f_1;\, X,\, (\log X)^{1/125}\bigr),\; 400 c_*\log\log X\Bigr).
\]
If $M_X < 400$, the trivial bound $|\Sigma_{\log}| \le 2$ suffices; assume $M_X \ge 400$.

Set
\[
  H_{\mathrm{Pil}} := \bigl\lfloor\exp\bigl((\log X)^{1/3}\bigr)\bigr\rfloor,
  \qquad
  J := 2\left\lfloor\frac{M_X}{400}\right\rfloor \in \bigl[2,\, \varepsilon_1^2\log\log H_{\mathrm{Pil}}\bigr],
  \qquad
  Y_0 := \exp\!\left(\frac{\log X}{\e^{M_X / 400}}\right).
\]
Form the blocks $\cP_1, \dots, \cP_J \subset (H_0, H_{\mathrm{Pil}})$ of~\eqref{eq:app-pil-blocks}: then $H_0 \ge \exp(\frac{1}{2}(\log X)^{0.3}) > \exp((\log X)^{1/4}) \ge |h|$ (so $\gcd(h, p) = 1$ for all $p \in \bigsqcup \cP_j$), and Lemma~\ref{lem:app-hereditary}(c) gives $V_j \ge V_* / 2 \ge 4\,\e^{2 C_0 + 2}$ and $V \ge 5\times 10^5$. Set $W_j := \sum_{p \in \cP_j} |f_1(p) f_2(p)|^2 / p$, $\cJ' := \{1 \le j \le J : W_j \ge \frac{1}{2} V_j\}$, and $S_{\mathrm{bad}} := \{1, \dots, J\} \setminus \cJ'$.

\emph{Case 1: $|S_{\mathrm{bad}}| \ge J / 2$.} Since $1 - |z_1 z_2|^2 \le 2(1 - |z_1|) + 2(1 - |z_2|)$, summing over $j \in S_{\mathrm{bad}}$ yields $\sum_{p \le X}(1 - |f_i(p)|) / p \ge \frac{1}{20} J V$ for some $i \in \{1, 2\}$. For any multiplicative $g : \N \to \U$, $\sum_{m \le Z} |g(m)| / m \ll (\log Z)\exp(-\sum_{p \le Z}(1 - |g(p)|) / p)$. Applying this directly for $i = 1$ (and after splitting at $n \le 2 |h|$ for $i = 2$, where $n + h \asymp n$) gives $|\Sigma_{\log}| \ll (\log X)^{-3/4} + \e^{-J V / 20} \ll \e^{-M_X / 400}$.

\emph{Case 2: $|S_{\mathrm{bad}}| < J / 2$.} Then $J' := |\cJ'| \ge J / 2 \ge 1$ and $W_{\cJ'} := \prod_{j \in \cJ'} W_j \ge 2^{-J'} V_{\cJ'}$. Put $Y_0' := 2^{\lceil\log_2 Y_0\rceil}$ and $X' := 2^{\lfloor\log_2 X\rfloor}$. Truncating to $(Y_0', X']$ (error $\ll \e^{-M_X / 400}$), setting $w(d) := \overline{f_1(d) f_2(d)}$ ($d \in \cD_{\cJ'}$), dilating $n = d m$ (omitting $\gcd(d, m(m + h)) > 1$ at cost $\ll 2^{J'} J' / H_0$ and collars $(Y_0', d Y_0']$, $(X', d X']$ at cost $\ll 2^{J'}(\log X)^{-2/3}$, both $\ll (\log X)^{-1/2}$ since $2^{J'} \le (\log X)^{10^{-7}}$), and weighting by $1 / (d W_{\cJ'})$ gives
\begin{equation}\label{eq:app-dil}
  \Sigma_{\log}
  = \frac{1}{W_{\cJ'}\log X} \sum_{\substack{N = 2^r \\ Y_0' \le N \le X' / 2}} \Sigma_{\mathrm{dil}}^{(h)}(N)
    + O\!\left(\e^{-M_X / 400} + (\log X)^{-1/2}\right),
\end{equation}
where $\Sigma_{\mathrm{dil}}^{(h)}(N) := \sum_{d \in \cD_{\cJ'}} w(d)\sum_{n \in (N, 2 N],\, d \mid n} \frac{f_1(n) f_2(n + h d)}{n}$. For $d = \prod_{j \in \cJ'} p_j \in \cD_{\cJ'}$ and $I \subsetneq \cJ'$, write $d_I := \prod_{j \in I} p_j$ (with $d_\emptyset := 1$, $\cD_\emptyset := \{1\}$) and $I_1 := \cJ' \setminus I \ne \emptyset$. Expanding $\ind_{d \mid n} = \prod_{p \mid d}(\ind_{p \mid n} - \frac{1}{p}) - \sum_{I \subsetneq \cJ'} (-1)^{J' - |I|}(\prod_{j \in I_1} p_j^{-1})\ind_{d_I \mid n}$ splits $\Sigma_{\mathrm{dil}}^{(h)}(N) = \Sigma_{\mathrm{main}}^{(h)}(N) - \sum_{I \subsetneq \cJ'} (-1)^{J' - |I|}\Sigma_I^{(h)}(N)$, where
\[
  \Sigma_I^{(h)}(N)
  := \sum_{d_I \in \cD_I} w(d_I) \sum_{d_{I_1} \in \cD_{I_1}} \frac{w(d_{I_1})}{d_{I_1}}
     \sum_{\substack{n \in (N, 2 N] \\ d_I \mid n}} \frac{f_1(n)\, f_2(n + h d_I d_{I_1})}{n}.
\]

For $\Sigma_{\mathrm{main}}^{(h)}(N)$, put $h' := |h|$ and partition $(N, 2 N] = \bigsqcup_{a = 0}^{h' - 1}\{h' y + a : y \in J_a\}$; discarding boundary pairs and at most one endpoint per class (error $\ll Y_0^{-1/2}$) yields intervals $I_M^{(a)}$ of length $M := \lfloor N / h'\rfloor$ with $\log M \ge (\log H_{\mathrm{Pil}})^{2.001}$. Setting $g_a^{(1)}(y) := \frac{N}{h' y + a}\overline{f_1(h' y + a)}$ and $g_a^{(2)}(y) := f_2(h' y + a)$ ($\|g_a^{(i)}\|_2 \le M^{1/2}$), class $a$ contributes $\frac{1}{N}\langle U_a g_a^{(2)}, g_a^{(1)}\rangle$ (with Hermitian inner product $\langle u, v\rangle := \sum_y u(y)\overline{v(y)}$), where $U_a = U_{\Z}^{(h', a, w)}$ ($h > 0$) or its transpose ($h < 0$). Splitting along $X_{\mathrm{good}}^{(a)} \sqcup E_a$ from Proposition~\ref{prop:app-pilatte-gen}:
\begin{itemize}
  \item $X_{\mathrm{good}}^{(a)}$ contributes $\le \frac{1}{N}\e^{C_0 J'} V^{J' / 2} M \ll \frac{W_{\cJ'}}{h'}(2\e^{C_0} V^{-1/2})^{J'} \le \frac{W_{\cJ'}}{h'}\e^{-J'}$;
  \item $E_a$ contributes $\le \frac{2}{N}|E_a|^{1/2}(\sum_{y \in I_M^{(a)}}\prod_{j \in \cJ'}(\omega_{\cP_j}(h' y + a) + V_j)^2)^{1/2} \ll \frac{W_{\cJ'}}{h'}(2\sqrt{5}\,\e^{-V / 6})^{J'} \le \frac{W_{\cJ'}}{h'}\e^{-J'}$ (since $\frac{1}{M}\sum_{y \in I_M^{(a)}}\prod_{j \in \cJ'}(\omega_{\cP_j}(h' y + a) + V_j)^2 \le 5^{J'} V^{2 J'}$ by expanding each square into squarefree divisors $r < H_{\mathrm{Pil}}^{2 / 10} < M^{1/50}$ coprime to $h'$).
\end{itemize}
Summing over $0 \le a < h'$ cancels $1 / h'$ and gives $|\Sigma_{\mathrm{main}}^{(h)}(N)| / W_{\cJ'} \ll \e^{-J'} + Y_0^{-1/2} \ll \e^{-M_X / 400}$.

For each proper subset $I \subsetneq \cJ'$ ($I_1 := \cJ' \setminus I \ne \emptyset$) and each $d_I \in \cD_I$, substitute $n = d_I m$ with real $M_{d_I} := N / d_I$ and $Y_{d_I} := 2 M_{d_I} \in (Y_0 / H_{\mathrm{Pil}}, X]$ (note Lemma~\ref{lem:app-mrt-avg} applies to any real $M_1 \ge 10$, and the degenerate case $f_1 \equiv 0$ or $f_2 \equiv 0$ is trivial). Removing and restoring the terms with $\gcd(d_I, m(m + h d_{I_1})) > 1$ (which contribute $\ll V_{I_1} J' / (d_I H_0)$ for fixed $d_I$, and $\ll V_{\cJ'} J' / H_0$ after summing over $d_I \in \cD_I$) allows us to factor $w(d_I) f_1(d_I m) f_2(d_I(m + h d_{I_1})) = |f_1(d_I) f_2(d_I)|^2 f_1(m) f_2(m + h d_{I_1})$ by multiplicativity of $f_1$ and $f_2$. By Mertens' theorem and $\log Y_{d_I} \ge \frac{1}{2}\log Y_0 = \frac{\log X}{2\e^{M_X / 400}}$, every $(q, \chi, t)$ admissible at scale $Y_{d_I}$ is admissible at scale~$X$ with $\mathbb{D}(f_1, \chi n^{it}; X)^2 - \mathbb{D}(f_1, \chi n^{it}; Y_{d_I})^2 \le 2\sum_{Y_{d_I} < p \le X} 1 / p \le \frac{M_X}{200} + O(1)$, so $\mathcal{M}(f_1; Y_{d_I}, (\log Y_{d_I})^{1/125}) \ge \frac{199}{200} M_X - O(1)$ uniformly in $d_I \in \cD_I$. Applying partial summation with Lemma~\ref{lem:app-mrt-avg} for each $d_I \in \cD_I$ and summing over $d_I \in \cD_I$ (using $\sum_{d_I \in \cD_I} d_I^{-1} = V_I$ and $V_I V_{I_1} = V_{\cJ'}$) therefore gives
\[
  \bigl|\Sigma_I^{(h)}(N)\bigr|
  \;\ll\; |h|^{1/4} V_{\cJ'}\!\left(\exp\!\left(-\frac{199}{16000}\, M_X\right) + (\log X)^{-1/3000}\right) + \frac{V_{\cJ'} J'}{H_0}.
\]
Summing over all $2^{J'} - 1$ proper subsets $I \subsetneq \cJ'$ and dividing by $W_{\cJ'} \ge 2^{-J'} V_{\cJ'}$ gives $\ll 4^{J'}|h|^{1/4}(\exp(-\frac{199}{16000} M_X) + (\log X)^{-1/3000}) + 4^{J'} J' / H_0 \ll |h|^{1/4}\e^{-M_X / 400}$ (using $J' \le M_X / 200$, $\frac{199}{16000} - \frac{\log 4}{200} > \frac{1}{200}$, and $4^{J'} \le (\log X)^{10^{-7}}$). Inserting into~\eqref{eq:app-dil} completes the proof.
\end{proof}

\begin{lemma}[Complex variance reduction]\label{lem:app-var-red}
Let $f : \N \to S^1$, $X \ge 100$, and suppose $\max_{1 \le N \le X} |S_f(N)| \le C$ with $C \ge 1$. Put $L_{\mathrm{var}} := 16\lceil C^2\rceil$. If $L_{\mathrm{var}}\log(2 L_{\mathrm{var}}) \le \frac{1}{100}\log X$, then there exists $h \in \{1, \dots, L_{\mathrm{var}} - 1\}$ such that
\begin{equation}\label{eq:app-var-red}
  \left|\frac{1}{\log X}\sum_{1 \le m \le X} \frac{f(m)\,\overline{f(m + h)}}{m}\right| \ge \frac{1}{2 L_{\mathrm{var}}}.
\end{equation}
\end{lemma}

\begin{proof}
Put $N_0 := \lfloor X\rfloor$. Since $|\sum_{j = 1}^{L_{\mathrm{var}}} f(n + j)| \le 2 C$ for $1 \le n \le N_0 - L_{\mathrm{var}}$, squaring, dividing by~$n$, and summing over $1 \le n \le N_0 - L_{\mathrm{var}}$ gives
\[
  L_{\mathrm{var}}\sum_{n = 1}^{N_0 - L_{\mathrm{var}}} \frac{1}{n}
  + 2\sum_{h = 1}^{L_{\mathrm{var}} - 1}\sum_{i = 1}^{L_{\mathrm{var}} - h}\sum_{n = 1}^{N_0 - L_{\mathrm{var}}}
    \frac{\operatorname{Re}\bigl(f(n + i)\,\overline{f(n + i + h)}\bigr)}{n}
  \le 4 C^2(\log X + 1).
\]
Substituting $m = n + i$ incurs error at most $3 + 2\log L_{\mathrm{var}}$ per $(h, i)$. Dividing by $L_{\mathrm{var}}\log X$ and using $\frac{4 C^2}{L_{\mathrm{var}}} \le \frac{1}{4}$ and $L_{\mathrm{var}}\log(2 L_{\mathrm{var}}) \le \frac{1}{100}\log X$ yields $2\sum_{h = 1}^{L_{\mathrm{var}} - 1}(1 - \frac{h}{L_{\mathrm{var}}})|\frac{1}{\log X}\sum_{m \le X} \frac{f(m)\overline{f(m + h)}}{m}| > \frac{1}{2}$; pigeonholing over $\sum_{h = 1}^{L_{\mathrm{var}} - 1}(1 - \frac{h}{L_{\mathrm{var}}}) < \frac{L_{\mathrm{var}}}{2}$ gives~\eqref{eq:app-var-red}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:app-edp-dich} and~\ref{thm:comp-edp}]
Let $c_* > 0$ and $C_{\mathrm{ell}} \ge 1$ be the constants of Theorem~\ref{thm:app-elliott}, and set $c_0 := c_* / 5$. Choose $X_{\mathrm{thr}} \ge 100$ sufficiently large that for all $X \ge X_{\mathrm{thr}}$, with $L_1 := 16\lceil (\log X)^{2 c_0}\rceil$, we have $L_1\log(2 L_1) \le \frac{1}{100}\log X$, $L_1 \le \exp((\log X)^{1/4})$, and $4 C_{\mathrm{ell}} L_1^{5/4}(\log X)^{-c_*} \le 1$ (valid since $L_1^{5/4} \ll (\log X)^{c_* / 2}$). For $10 \le X < X_{\mathrm{thr}}$ both theorems hold trivially by adjusting the implied constants. Assume $X \ge X_{\mathrm{thr}}$ and $C := \max_{1 \le N \le X} |S_f(N)| \le (\log X)^{c_0}$ (otherwise~\eqref{eq:app-edp-dich} holds immediately). Put $L_{\mathrm{var}} := 16\lceil C^2\rceil \le L_1$. By Lemma~\ref{lem:app-var-red} and Theorem~\ref{thm:app-elliott} applied to $f_1 = f$, $f_2 = \overline{f}$ at the resulting shift $h \in \{1, \dots, L_{\mathrm{var}} - 1\}$,
\[
  \frac{1}{2 L_{\mathrm{var}}}
  \le C_{\mathrm{ell}} L_{\mathrm{var}}^{1/4}\!\left(\exp\!\left(-\frac{\mathcal{M}(f; X, (\log X)^{1/125})}{400}\right) + (\log X)^{-c_*}\right),
\]
whence $\exp(-\mathcal{M}(f; X, (\log X)^{1/125}) / 400) \ge (4 C_{\mathrm{ell}} L_{\mathrm{var}}^{5/4})^{-1}$. Taking logarithms and using $L_{\mathrm{var}} \le 32 C^2$ gives $\mathcal{M}(f; X, (\log X)^{1/125}) \le 1000\log C + O(1)$, which yields~\eqref{eq:app-edp-dich} upon exponentiating and establishes~\eqref{eq:comp-M} whenever $C \le (\log X)^c$ ($0 < c \le c_0$), completing the proof of Theorem~\ref{thm:comp-edp}.
\end{proof}

\section*{Declarations}

\noindent\textbf{Funding.}
No external funding was received for conducting this study.

\medskip\noindent\textbf{Competing interests.}
The author declares no competing financial or non-financial interests.

\section*{AI declaration}

The research agenda, problem formulation, and overall mathematical ideas of this paper are the author's, who directed every stage of the investigation. Under the author's close guidance and supervision, Google Gemini assisted with developing certain proof strategies, checking the proofs of all sections, and proposing revisions where gaps or errors were identified; the author critically evaluated, selected, and reviewed every argument and modification. It also assisted with auxiliary computations and drafting the manuscript to meet the standards of scholarly writing. The author independently verified all mathematical contents and takes full responsibility for the work.


\end{document}